\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1.09in,right=1.09in,top=1.02in,bottom=1.08in,headheight=22pt,headsep=20pt,footskip=33pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,fancyhdr,xcolor,enumitem,titlesec}
\usepackage[scaled=.91]{helvet}
\usepackage{courier,needspace}
\microtypesetup{expansion=false}
\definecolor{navy}{HTML}{17232C}
\definecolor{jade}{HTML}{20485A}
\definecolor{grayink}{HTML}{465D6D}
\usepackage[colorlinks=true,linkcolor=jade,urlcolor=jade,citecolor=jade,hyperfootnotes=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\hypersetup{pdfauthor={Thomas Coverdale},pdftitle={A global criterion for joint ergodicity},pdfsubject={Fourier cancellation, weighted averages and joint ergodicity},pdfkeywords={global joint ergodicity, joint ergodicity, equidistribution, Fourier cancellation, ergodic averages, commuting transformations, Kuca, Frantzikinakis, zero entropy, Lean 4, Conjecture 1.7, spectral theory}}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{jade}\leaders\hrule height\headrulewidth\hfill}}
\fancypagestyle{front}{\fancyhead[L]{}\fancyhead[R]{}\renewcommand{\headrulewidth}{0pt}}
\titleformat{\section}{\large\color{navy}\bfseries}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{jade}}{\thesubsection.}{.4em}{}
\titlespacing*{\section}{0pt}{14pt plus 4pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 3pt}{3pt}
\setlist{leftmargin=1.65em,topsep=3pt,itemsep=1pt,parsep=1pt}

\newtheoremstyle{main}{7pt}{6pt}{\itshape}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{primary}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newcommand{\tagline}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}\newcommand{\Q}{\mathbb Q}
\newcommand{\fl}[1]{\lfloor #1\rfloor}\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\calP}{\mathcal P}
\newcommand{\calO}{\mathcal O}
\newcommand{\calG}{\mathcal G}

\newcommand{\inv}{\mathcal I}
\newcommand{\EE}{\mathbb E}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ac}{\textup{(AC)}}
\newcommand{\HK}{\mathcal K}
\newcommand{\tref}[1]{Theorem~\ref{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\pref}[1]{Proposition~\ref{#1}}
\newcommand{\lref}[1]{Lemma~\ref{#1}}

\newcommand{\papertitle}[1]{%
\thispagestyle{front}
\begin{center}
{\fontsize{19.5}{23.8}\selectfont\bfseries\color{navy}#1\par}
\vspace{7pt}
{\large Thomas Coverdale\par}
\end{center}\vspace{2pt}}
\newcommand{\disclosure}[1]{%
\begingroup\renewcommand{\thefootnote}{}\footnotetext{%
\noindent\textsc{AI use declaration.} #1}\endgroup}
\newenvironment{synopsis}{\begin{list}{}{\leftmargin=1.55em\rightmargin=1.55em}\item\small\textsc{Abstract.}\enspace}{\end{list}}
\newcommand{\guide}[3]{\par\addvspace{11pt}\noindent
  \hyperref[#1]{\textbf{#2}}\hfill{\sffamily\small\color{grayink}p.~\pageref{#1}}\par
  \nobreak\noindent#3\par}
\newcommand{\lid}[1]{{\small\ttfamily\detokenize{#1}}}
\begin{document}
\lefthyphenmin=2\righthyphenmin=3\hyphenpenalty=130

\papertitle{A global criterion for joint ergodicity}
\begin{synopsis}
We prove a Fourier criterion for global joint ergodicity of arbitrary integer sequences, resolving Problem~1 of Kuca and Problem~1 of Frantzikinakis. Cancellation of every nontrivial lattice character is necessary and sufficient for joint ergodicity in $L^2$ for every commuting family of individually ergodic invertible probability-preserving transformations. The same criterion applies to powers of a single ergodic transformation.

We prove the criterion for arbitrary sampling laws. Under a weaker absolute continuity condition, the common Kronecker factor controls the averages uniformly over complex weights of modulus at most one. If the pair and Kronecker tests hold but the averaged graph laws fail to converge to product, we find a fixed additive relation on an auxiliary lattice of rounded rotation coordinates. It holds with positive upper sampling probability and has Haar-null closure in the profinite completion of that lattice.

We extend the weighted estimate to a class of nonergodic systems and give a three-dot counterexample to a proposed weak joint ergodicity criterion. We also resolve Conjecture~1.7 of Ferr\'e Moragues and Koutsogiannis on mixed ergodic averages and recurrence when the first map has zero entropy. The two maps need not commute.

We have formally verified in Lean~4 all four principal theorems, including the global joint ergodicity criterion (Theorem~A), and the affirmative answers to both sequence problems. The formalization also verifies the three-dot counterexample and the general mixed-averages theorem. The formal deduction of Conjecture~1.7 uses a published exponential-sum estimate.
\end{synopsis}

\guide{intro}{The global criterion and the sequence questions}{Theorem~A reduces joint ergodicity to a test on rotations. Theorem~B separates uniform approximation from convergence.}

\guide{arith}{Finite quotients and graph laws}{Theorem~C gives a Haar-null relation between finite blocks. Section~\ref{reduction} states Theorem~D and deduces Theorems~A and~B.}

\guide{arrays}{From a joining to one fixed relation}{Sections~\ref{arrays}--\ref{transport} retain the distribution of sampled graphs through an extension and recover the relation at the original times.}

\guide{applications}{Applications and numerical estimates}{Sections~\ref{applications}--\ref{mixed} treat components, recurrence, the three-dot system, exponential sums and a mixed ergodic average.}

\guide{leanapp}{Lean formalization}{Appendix~\ref{leanapp} compares the formal statements with the paper and gives instructions for reproducing the verification.}

\disclosure{Thomas Coverdale directed the project through prompts. OpenAI's ChatGPT and Codex developed the mathematics, wrote the proofs and manuscript, produced the Lean formalization and reviewed the arguments and references. Coverdale has not independently checked the proofs or citations. Appendix~\ref{leanapp} specifies which results have been verified in Lean.}
\clearpage

\section{Testing joint ergodicity on rotations}\label{intro}
Suppose that integer sequences give the product of the means whenever we sample powers of one ergodic rotation. Must they do the same for powers of an arbitrary ergodic transformation? Frantzikinakis asked this in \cite[Problem~1]{F}. Kuca \cite[Problem~1]{K} asked for the corresponding criterion when a different transformation may act in each slot. We give an affirmative answer to both questions. For a single sequence the spectral theorem suffices. With several sequences the difficulty is to exclude correlations invisible to every pair test.

Fix $s\ge1$. Let $U_1,\ldots,U_s$ be commuting invertible probability-preserving transformations of $(X,\mu)$, with measurable inverses. Each map is assumed ergodic unless specified otherwise. Maps may repeat. Write $U^m f=f\circ U^m$, $e(t)=\exp(2\pi i t)$ and $\T=\R/\Z$. For a sequence of probability laws $\rho_N$ on $\Z^s$ and bounded complex measurable inputs set
\[
 A_N(f_1,\ldots,f_s)=\sum_{n\in\Z^s}\rho_N(n)\prod_{j=1}^s U_j^{n_j} f_j,
 \qquad \widehat\rho_N(\theta)=\sum_n\rho_N(n)e(\theta\cdot n).
\]
The laws may have infinite support. The first sum converges absolutely in $L^2(\mu)$, and all statements are unchanged by modifying a representative on a null set.

\Needspace{10\baselineskip}
\begin{primary}[Global criterion]\label{global}
The following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every nonzero $\theta\in\T^s$,
\[
                         \widehat\rho_N(\theta)\longrightarrow0.         \tag{1}
\]
\item For every system as above and every bounded tuple,
\[
           A_N(f_1,\ldots,f_s)\longrightarrow\prod_{j=1}^s\int_X f_j\,d\mu
                               \quad\text{in }L^2(\mu).                \tag{2}
\]
\end{enumerate}
\end{primary}

\begin{proof}[Necessity in \tref{global}]
Let $K$ be the closed subgroup generated by $\theta$ in $\T^s$. Use translation by $\theta$ on $(K,m_K)$ in all slots and take the coordinate characters. The rotation is ergodic for Haar probability $m_K$. If $\theta\ne0$, at least one character has zero integral. The norm of the average is $|\widehat\rho_N(\theta)|$, so (2) gives (1).
\end{proof}

\Needspace{8\baselineskip}
\begin{corollary}[The global sequence questions]\label{sequences}
Let $a_1,\ldots,a_s\colon\mathbb N\to\Z$ be arbitrary, with indices starting at one. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $t\in[0,1)^s\setminus\{0\}$,
\[
      \frac1N\sum_{r=1}^N e\Big(\sum_j t_j a_j(r)\Big)\longrightarrow0 .
\]
\item For every commuting family of individually ergodic invertible probability-preserving transformations and every $f_j\in L^\infty(\mu)$,
\[
    \frac1N\sum_{r=1}^N\prod_{j=1}^s U_j^{a_j(r)} f_j
       \longrightarrow\prod_{j=1}^s\int f_j\,d\mu
       \qquad\text{in }L^2(\mu).
\]
\item The conclusion in \textup{(ii)} holds for every single ergodic transformation $U$ with $U_j=U$ for all $j$.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply \tref{global} to $\rho_N=N^{-1}\sum_{r=1}^N\delta_{(a_1(r),\ldots,a_s(r))}$, counting every occurrence. This gives \textup{(i)}$\Rightarrow$\textup{(ii)}. Repetition gives \textup{(iii)}, and the rotation used in the necessity proof already has all maps equal.
\end{proof}

\tagline{The equidistribution test}
Condition \textup{(ii)} is global joint ergodicity in \cite[Definition~1.10(ii)]{K}. It requires each map to be ergodic. The equidistribution test in \cite[Definition~2.3]{K} ranges over all commuting systems, including nonergodic ones. In each slot it uses an eigenfunction in the sense of \cite[Definition~B.1]{K}, with a multiplier that may vary from point to point. Thus $U_j\chi_j=z_j\chi_j$, $U_jz_j=z_j$, $|\chi_j|\in\{0,1\}$ and $z_j=0$ where $\chi_j=0$. The required limit for these inputs is $\prod_j\EE(\chi_j\mid\inv(U_j))$, where $\inv(U_j)$ denotes the invariant field. For completeness, on the support of $\chi_j$ the multiplier is unimodular and the orbit identity holds for all integer powers on a common conull set. Off that support the orbit vanishes. The mean ergodic theorem gives
$\EE(\chi_j\mid\inv(U_j))=1_{\{z_j=1\}}\chi_j$.
Applying \textup{(i)} to the tuple of phases at each point where the product is nonzero and then using bounded convergence gives the claimed limit. Conversely the coordinate characters in the necessity proof recover \textup{(i)}. This also gives the equivalence in \cite[Lemma~2.4(i)]{K}.

This answers \cite[Problem~1]{K} and \cite[Problem~1]{F}. The phase test includes rational frequencies. Testing only the spectrum of a fixed system can fail even for $s=1$ \cite[Example~2.13]{K}. A nonconstant invariant input with the other inputs equal to one shows why \textup{(ii)} requires individual ergodicity.

\subsection{A stronger conclusion for weighted averages}
For countable products of circles we use the following condition on the sampling laws.
\begin{quote}\small
\noindent\textbf{\ac.} For every homomorphism $\psi:\Z^s\to\T^{\mathbb N}$, each weak subsequential limit of $\psi_*\rho_N$ is absolutely continuous with respect to Haar probability on $K_\psi=\overline{\psi(\Z^s)}$.
\end{quote}
Condition (1) gives Haar limits by character approximation. Condition \ac\ persists if we restrict $\rho_N$ to sets of mass at least $c>0$ and renormalize. Indeed, along a subsequence on which the restricted images converge, pass to a further limit of the unrestricted images. The former limit is dominated by $1/c$ times the latter. The countable product allows us to test infinitely many frequencies at once. Absolute continuity on each finite quotient separately would impose no restriction.

The Kronecker factor $\HK$, generated by eigenfunctions, is common to the maps. Indeed each eigenspace of one ergodic map is one-dimensional and is preserved by every commuting map. Write $P f=\EE(f\mid\HK)$ and $\Sigma_j=\{\theta\in\T:e(\theta)\text{ is an eigenvalue of }U_j\}$. For a finite complex measure $\lambda$ on $\Z^s$ let $A_\lambda$ be the preceding sum with $\rho_N$ replaced by $\lambda$. Inequalities on $|\lambda|$ refer to its total variation.

\Needspace{10\baselineskip}
\begin{primary}[Uniform reduction to eigenfunctions]\label{weighted}
Under \ac, for each fixed system and all bounded $f_j$,
\[
 \sup_{|\lambda|\le\rho_N}
 \big\| A_\lambda(f_1,\ldots,f_s)-A_\lambda(Pf_1,\ldots,Pf_s)\big\|_2\longrightarrow0. \tag{3}
\]
Let $|\lambda_N|\le C\rho_N$ with $C$ fixed. The following three conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_{\lambda_N}$ converges weakly in $L^2$ for every bounded tuple.
\item $A_{\lambda_N}$ converges in $L^2$ norm for every bounded tuple.
\item $\widehat\lambda_N(\theta)$ converges for every $\theta\in\prod_j\Sigma_j$.
\end{enumerate}
\end{primary}

The supremum is outside the norm. Each weight is a scalar independent of $x$. For eigenfunctions, $A_\lambda$ is their product times $\widehat\lambda(\theta)$. Consequently (1) and \tref{weighted} give sufficiency in \tref{global}.

For example, for $N\ge2$ take the uniform law on the even integers in $[1,N]$. It satisfies \ac\ by domination by a bounded multiple of the uniform law on $[1,N]$. Its Fourier coefficient at $1/2$ equals one. In this case (3) retains the contribution of the eigenvalue $-1$.
\subsection{Relation to earlier criteria}
Frantzikinakis \cite[Theorem~1.1]{F} and Frantzikinakis and Kuca \cite[Theorems~2.1 and 2.5]{FK} combine equidistribution with control by Host--Kra seminorms. See also \cite[Corollaries~2.11 and 2.14]{K} for the global formulation and the case of nilsystems. For individually ergodic transformations, the implication from (1) to (2) removes the need to establish seminorm control separately. Whether (1) gives convergence to the product of the individual invariant projections for arbitrary commuting maps remains a separate question. The affine and distal results below give partial answers. The weighted result in \cite[Theorem~2.19 and Section~1.5]{FK} uses a fixed bounded nonnegative weight along a F{\o}lner sequence with seminorm and equidistribution hypotheses. In (3) the weights can be complex and can change with $N$. Equation (3) gives an approximation, and convergence of the remaining spectral terms is a separate test.

Our construction adapts three parts of the proof of multiple mixing in \cite[Sections~3--5]{R}. These are the ordered arrays of joinings, the operator argument on a square and the counting of compatible labels. That paper treats separated times for one mixing transformation. Lupini \cite{L} treats deterministic tuples of times for one weakly mixing transformation under a pairwise mixing hypothesis. We explain the resulting overlap for powers of one weakly mixing map in \secref{singleweak}. 
Here the pairwise hypothesis concerns an \emph{average} of graph laws. For an irrational circle rotation by $\alpha$, consider the graphs $(x,x+k\alpha)$ with $x$ Haar and $1\le k\le N$. Their average tends to product by equidistribution. On each graph the offset is fixed, and the correlation of the first character with the conjugate of the second has modulus one. There is no sequence of these graphs along which even this one correlation tends to zero. The extension in Sections~\ref{arrays}--\ref{square} therefore keeps both a graph law and its sampling distribution. This lets us use independence after averaging while retaining enough information to return to the original times.

\tagline{Probability laws and sequences}
The law formulation of \tref{global} is convenient for restrictions and independent copies. In fact the global assertion for empirical laws implies the one for all laws. To see this, suppose (1) holds but (2) fails for a fixed system and tuple. Pass to a subsequence along which the error is bounded below. Approximate its $k$th law within $1/k$ in total variation by the empirical law of a finite word $W_k$ of length $L_k$ in $\Z^s$. Prepare all the words before concatenating them.

At stage $k$, repeat $W_k$ until the total length $M_k$ at a word boundary satisfies $M_k\ge k(M_{k-1}+L_{k+1})$, with $M_0=0$. At these endpoints the empirical laws differ from the chosen subsequence by $o(1)$ in total variation, so the norm conclusion still fails. At an intermediate prefix in stage $k\ge2$ the last incomplete word accounts for at most $L_k/M_{k-1}\le1/(k-1)$ of the mass. For each fixed nonzero frequency the previous endpoint and the complete words in this stage both give cancellation as $k\to\infty$. Hence (1) holds along every prefix of a single sequence, as required.

\subsection{Structure of the argument}
The key distinction is between finding a relation at each sampled time and finding \emph{one fixed relation} that holds on a set of positive upper probability. \tref{obstruction} asserts the latter when independence fails. \tref{separation} gives the algebraic contradiction. The relation has Haar-null closure in a profinite completion because one of its terms ranges over an infinite orbit. The rounded coordinates in \lref{rounded} connect this conclusion to \ac. Section~\ref{reduction} gives the deductions of Theorems~\ref{global} and~\ref{weighted} before the proof of \tref{obstruction}.

The proof of \tref{obstruction} has three stages.
\begin{enumerate}
\item Sections~\ref{arrays} and~\ref{square} keep the distribution of the graph laws throughout the extension argument. Identity (11) compares two copies of a conditional law through their shared entry. Appendix~\ref{squareapp} gives the operator argument adapted from \cite{R}.
\item Sections~\ref{lines} and~\ref{names} identify unimodular functions whose product is constant. The transitions between the resulting one-dimensional spaces identify finite sets of indistinguishable labels. The action on those sets is commutative even when the maps on their elements need not commute.
\item Section~\ref{transport} fixes a rotation coordinate, produces an infinite orbit and extends the return maps to a lattice. The relation is then fixed on a set of positive upper sampling probability. Appendix~\ref{splitapp} supplies the finite-index lifting argument used in \tref{separation}.
\end{enumerate}

\tagline{Independent arguments}The separation theorem and the affine case in \secref{arith}, the tensor estimate in \pref{sharp}, the distal case in \pref{distalcase} and the example in \secref{weaktests} do not use \tref{obstruction}.

\tagline{Conventions}We work on standard probability spaces for disintegration and ergodic decomposition. Theorems~\ref{global} and~\ref{weighted} extend to arbitrary probability spaces by coding the countably many translates of the given inputs into a compact metrizable shift. The resulting factor preserves ergodicity and the norms of the averages. Its $L^2$ space reduces each Koopman operator, so conditional expectation onto it commutes with every spectral projection. Thus projection onto the pure point subspace gives the same result for a coded input in either system. The same coding gives \tref{obstruction} on arbitrary probability spaces. Code the full orbit of each input witnessing failure, including the anchor if present. Pair tests descend to the factor, and its eigenfunctions pull back to eigenfunctions. The Kronecker test therefore descends as well, while the failed correlation and the sampling laws are unchanged.

\tagline{Formal verification}Appendix~\ref{leanapp} records the scope of the Lean proofs. For \cite{F,Fa,FH,FK,FMK,H,K,P} we use the numbering of the arXiv versions listed in the references.

\subsection{Three families of times}\label{families}
For empirical laws we distinguish the following families, in the order used in \cite[Theorem~3.50 and Problem~16]{K}. Here $1\le j\le s$, $\log$ is natural and angles are in radians.
\[
\begin{array}{rll}
 \mathrm{I}   & a_j(n)=\lfloor n^{(\log n)^{b_j}}\rfloor, &0<b_1<\cdots<b_s<1/2,\\[3pt]
 \mathrm{II}  & a_j(n)=\lfloor p_j(n)\sin n\rfloor, &
      1,p_1,\ldots,p_s\in\Z[X]\ \text{linearly independent},\\[3pt]
 \mathrm{III} & a_j(n)=\lfloor n^k\sin(jn)\rfloor, & k\in\Z_{>0}.
\end{array}
\]
Write $\inv_j=\inv(U_j)$ for the invariant field and $P_j$ for projection onto the closed span of the eigenfunctions of $U_j$ on the whole space. When individual ergodicity is dropped these projections may differ.

\Needspace{8\baselineskip}
\begin{corollary}[Three families under a common component hypothesis]\label{three}
Suppose that on almost every ergodic component of the joint action each individual invariant field is generated by a finite partition, as in \pref{components}. This includes all individually ergodic maps and a single, possibly nonergodic, map repeated in all slots. For each of Families I--III and bounded inputs we have
\[
 \frac1N\sum_{n=1}^N\prod_j U_j^{a_j(n)} f_j
       \longrightarrow \prod_j\EE(f_j\mid\inv_j) \quad\text{in }L^2.
\]
For arbitrary scalar weights of modulus at most one, replacing all $f_j$ by $P_jf_j$ gives an error tending to zero in $L^2$, uniformly over the weights. In particular, if any one input has zero Host--Kra seminorm of order two for its map, the weighted averages tend to zero uniformly.
\end{corollary}

\begin{proof}
Section~\ref{numerical} proves (1) for each family directly. One can also apply \cite[Theorem~1.10]{F} to the ergodic rotation in the necessity proof of \tref{global}. The closed subgroup generated by the frequency vector is a compact abelian Lie group. Its rotation is a one-step nilsystem, and the coordinate characters give the Fourier test. See also \cite[Theorem~3.50]{K}. Apply \pref{components} to obtain the ordinary limit and the weighted replacement, then \pref{sharp} for the vanishing assertion. For the weighted estimate the mass assigned to a time tuple is $1/N$ times the sum of the weights of its occurrences. Its modulus is bounded by the empirical mass. For individually ergodic maps Theorems~\ref{global} and~\ref{weighted} give the first two conclusions directly.
\end{proof}

The unweighted conclusion gives order-one control since $\|f\|_{U^1(U)}=\|\EE(f\mid\inv(U))\|_2$. In particular this answers \cite[Problem~2]{F} for all three families. For one ergodic map, the other inputs can be arbitrary bounded functions, even in the later slots where the definition in \cite[Section~1.3(i)]{F} allows a restriction to eigenfunctions. The general commuting-system question in \cite[Problem~16]{K} goes beyond the component hypothesis.

For distinct shifts of a single exponent in Family~I, Ferr\'e Moragues and Koutsogiannis \cite[Theorems~1.4--1.5 and Proposition~4.1]{FMK} prove equidistribution and study a composition of operators acting on one input. Applying \pref{components} to their shifts gives a limit for a product of separately translated inputs. Section~\ref{mixed} uses these block limits to prove the mixed average and recurrence assertions of \cite[Conjecture~1.7]{FMK}.

\subsection{A counterexample for weak convergence}
\begin{proposition}[Weak product and difference tests do not suffice]\label{negative}
There exist commuting mixing automorphisms $U,V$ such that, for $k_n=\lfloor\log_2 n\rfloor$, the Ces\`aro averages of
\[
 (U\times V)^{k_n},\qquad (UV^{-1})^{k_n},\qquad(VU^{-1})^{k_n}
\]
converge in the weak operator topology to projection onto constants on the respective $L^2$ spaces. Yet for a bounded real $f$ the averages of $(U^{k_n}f)(V^{k_n}f)$ have no weak limit in $L^2$.
\end{proposition}
\begin{proof}
Example~\ref{weak-example} gives the construction and two different subsequential limits for one scalar test.
\end{proof}
This answers the all-weak question of \cite[Question~8.3]{P} and \cite[Problem~20]{K} negatively. The product averages in the example fail to converge strongly, leaving the mixed question in \cite[Question~8.4]{P} unaffected.

\section{Separation in finite quotients}\label{arith}
The simplest case is a relation between translates of single elements. Fix all variables except one. If the remaining element is uniform on a finite orbit of size $H$, the relation holds with probability at most $1/H$. Two issues arise in applying this count. One must find finite quotients in which the orbit is large, and one must allow the action to permute finite sets without a prescribed action on their members.
\subsection{Separation of relations between finite sets}
Let $\Lambda=\bigoplus_{j=1}^s\Lambda_j$, where each $\Lambda_j$ is a free abelian group of finite rank. Its profinite completion $\widehat\Lambda$ records the compatible residues modulo $Q\Lambda$ for all $Q\ge1$. Normalized Haar measure gives uniform residues at each $Q$. Write $\mathcal B$ for a family of disjoint, finite, nonempty subsets of an abelian group $L$, called blocks. An action $\Phi$ of $\Lambda$ on $\mathcal B$ is by permutations of the blocks. In general it specifies no preferred map between their elements.

\Needspace{10\baselineskip}
\begin{primary}[Finite-quotient separation]\label{separation}
Suppose the permutation of blocks for each vector of a fixed basis of $\Lambda$ is induced by some automorphism of $L$. Fix $B_j\in\mathcal B$ and a finite set $F_0\subset L$. If $\Phi(\Lambda_i)B_i$ is infinite for one $i$, then
\[
 \mathcal R=\{v=(v_1,\ldots,v_s):0\in F_0+\Phi(v_1)B_1+\cdots+\Phi(v_s)B_s\}
                                                                    \tag{4}
\]
has Haar-null closure in $\widehat\Lambda$. Here addition is addition of sets and each $v_j$ is included in its own summand of $\Lambda$.
\end{primary}

The infinite orbit is required in the $i$th variable itself. Commutation of the inducing automorphisms on individual elements is not assumed. This is important when several characters have identical transition data.

\begin{proof}
Restrict $L$ to the subgroup generated by the blocks in the finitely many $\Lambda$-orbits of the $B_j$. The lifts preserve this subgroup. Discard elements of $F_0$ outside it. By \lref{lem:split} in Appendix~\ref{splitapp} there are $D\ge1$ and an action $A$ of $\Lambda$ by automorphisms inducing $\Phi(Dv)$ on these blocks. Fix residues $v_j=a_j\bmod D\Lambda_j$ and set $w_j=(v_j-a_j)/D$. Each possible relation now has the form
\[
                z_0+\sum_j A^{w_j}z_j=0,\qquad
                   z_0\in F_0,\quad z_j\in\Phi(a_j)B_j .              \tag{5}
\]
There are finitely many choices of these $z_j$. For each, the orbit of $z_i$ under $A^{\Lambda_i}$ is infinite, since its block still has infinite orbit under the finite-index subgroup $D\Lambda_i$ and the blocks are disjoint.

Fix the choices in (5). Let $M$ be the subgroup generated by all $A$-translates of $z_0,\ldots,z_s$. With the basis elements acting through $A$, this is a finitely generated module over the Noetherian ring $R=\Z[t_1^{\pm1},\ldots,t_b^{\pm1}]$, where $b=\operatorname{rank}\Lambda$. Given $0\ne x\in M$, choose a maximal ideal $\mathfrak m$ containing $\operatorname{Ann}_R(x)$. Then $x/1\ne0$ in $M_{\mathfrak m}$. By Krull's intersection theorem $x/1\notin\mathfrak m^k M_{\mathfrak m}$ for some $k$, so $x$ survives in $M/\mathfrak m^k M$. Each layer of this quotient is finite dimensional over $R/\mathfrak m$. This residue field is finite. Indeed it is of finite type over the image of $\Z$, a Jacobson ring, so this image is itself a field and the extension is finite \cite[Tags 00IP and 0CY7]{Stacks}.

Choose any $H$ distinct points of the marked orbit and separate them simultaneously using the image in a finite product of these quotients. The action on the finite image factors through $\Lambda/Q\Lambda$ for some $Q$, since the automorphisms induced by the generators have finite orders. Reduction of (5) in this module thus gives a clopen condition on $\widehat\Lambda$. Fix the variables other than $w_i$. The marked term is uniform on an orbit with at least $H$ elements under Haar sampling. Indeed the finite image of $\Lambda_i$ acts transitively on this orbit. Every fiber of the orbit map is a coset of the stabilizer, so the conditional probability of the required value is at most $1/H$. The closure of the solution set is contained in this clopen condition for every $H$, so it is null. Normalized Haar measure on each residue cylinder is carried to Haar measure by subtraction and division. Take the finite union over the residues and the choices in (5).
\end{proof}

\tagline{A finite test}
The proof gives a useful version before taking limits. For every integer $H\ge1$ there is a modulus $Q$ such that, for any probability law $\rho$ on $\Lambda$,
\[
 \rho(\mathcal R)\le \frac{|F_0|\prod_j|B_j|}{H}
         +\big\|\rho\bmod Q\Lambda-\mathrm{Unif}(\Lambda/Q\Lambda)\big\|_{\rm TV}.
\]
Here the distance is the supremum over events. Indeed, take one common multiple of the moduli of the clopen tests pulled back to the residue cylinders. Within each cylinder there are at most $|F_0|\prod_j|B_j|$ choices in (5). Averaging over cylinders gives the displayed bound without a factor for their number. Applications requiring a rate also need control of $Q$ in terms of $H$.

\subsection{A direct application to affine transformations}\label{affine}
The singleton case of \tref{separation} gives a direct proof of the weighted reduction for affine maps. In that case the lifts already commute, so Appendix~\ref{splitapp} is unnecessary.

\Needspace{7\baselineskip}
\begin{proposition}[Affine maps on compact abelian groups]\label{affinecase}
Let $U_jx=A_jx+b_j$ on a compact metrizable abelian group $K$ with Haar probability, where the $A_j$ are commuting continuous automorphisms. We allow the affine maps themselves to be noncommuting or nonergodic. Suppose every weak subsequential limit of $\rho_N$ on $\widehat{\Z^s}$ is absolutely continuous with respect to Haar probability. Then (3) holds with the individual projections $P_j$.
In particular, (1) is necessary and sufficient for
\[
 A_N(f_1,\ldots,f_s)\longrightarrow
 \prod_j\EE(f_j\mid\inv_j)\quad\text{in }L^2
\]
for every such affine system and every bounded tuple.
\end{proposition}

\begin{proof}
On the character group, written additively, let $u_j\chi=\chi\circ A_j$. The iterate $U_j^m\chi$ is $u_j^m\chi$ times a scalar of modulus one. A character with finite $u_j$-orbit belongs to a finite-dimensional invariant space. If the orbit is infinite, its iterates are pairwise orthogonal and Bessel's inequality gives $P_j\chi=0$. Thus $P_j$ retains precisely the finite-orbit characters. These form a subgroup of the dual, so $P_j$ is conditional expectation onto the factor they generate.

Take characters $\chi_1,\ldots,\chi_s$. If all the respective orbits are finite, the difference in (3) vanishes identically. Otherwise, expanding the squared norm and using character orthogonality gives, for every $|\lambda|\le\rho_N$,
\[
 \|A_\lambda(\chi_1,\ldots,\chi_s)\|_2^2
 \le (\rho_N\otimes\rho_N)
 \left\{(n,n'):\sum_j u_j^{n_j}\chi_j-\sum_j u_j^{n'_j}\chi_j=0\right\}.
\]
Apply \tref{separation} to the singleton blocks in the dual with $2s$ summands, the second list of characters negated and $F_0=\{0\}$. The event has Haar-null closure in $\widehat{\Z^{2s}}$. Along any subsequence for which the profinite laws tend to $\nu$, their independent doubles tend to $\nu\otimes\nu$, which gives this closure zero mass. The closed-set bound for weak convergence and compactness now give uniform decay along the full sequence.

Under (1) the profinite laws tend to Haar. Diagonalizing the finite-orbit spaces then leaves precisely the invariant projections. Both conclusions extend to bounded inputs by approximating one input at a time by character sums in $L^2$, keeping the others bounded and using $|\lambda|(\Z^s)\le1$. The rotations in the necessity proof of \tref{global} have identity linear parts, proving the converse.
\end{proof}

\tagline{The profinite hypothesis can hold without \ac}
Take $s=1$. Fix an irrational $\alpha$ and, in each residue class modulo $N!$, choose an integer $n$ with $\|n\alpha\|_{\T}<1/N$. This is possible by density of the rotation by $N!\alpha$. Give these representatives equal mass. Every fixed finite quotient is eventually uniform, yet the images under $n\mapsto n\alpha$ tend to a point mass on the circle. On the rotation by $\alpha$ the averages of $e(x)$ tend to $e(x)$ even though its invariant projection is zero.

\section{From a graph obstruction to the global criterion}\label{reduction}
Let $\Gamma=\Z^d$ act on $(X,\mu)$ by measure-preserving transformations $T^g$ and let $U_j=T^{h_j}$ for $h_j\in\Gamma$. One may take the action generated by the given maps. By a \emph{layout} we mean a tuple of integer times $n=(n_1,\ldots,n_s)$. Its graph law is the distribution, for $x$ of law $\mu$, of
\[
                     \big(T^{n_1h_1}x,\ldots,T^{n_sh_s}x\big),
\]
optionally including $x$ as an additional coordinate called the anchor. When present, the anchor participates in the pair and Kronecker tests. Equivalently, one may repeat a moving map in an extra slot with time identically zero. Each law is invariant under the diagonal $\Gamma$-action. We average these laws with $\rho_N$. Convergence is tested on products of bounded measurable functions of the separate coordinates.

\subsection{The obstruction theorem}
The passage from a rotation to a lattice requires rounded coordinates. For each retained moving slot $j$, choose $q_j\ge1$, $d_j\in\Z$, and a vector $\theta_j\in\R^{a_j}$ such that $1,\theta_{j,1},\ldots,\theta_{j,a_j}$ are linearly independent over $\Q$. Allow $a_j=0$. On the residue class $n_j\equiv d_j\bmod q_j$ write
\[
 m_j=(n_j-d_j)/q_j,\qquad v_j=(m_j,\lfloor m_j\theta_j+1/2\rfloor)
                    \in\Lambda_j=\Z^{1+a_j}.                            \tag{6}
\]
Rounding is componentwise. Data for different slots need satisfy no joint independence assumption.

\Needspace{10\baselineskip}
\begin{primary}[An obstruction to independence]\label{obstruction}
Let the moving maps be individually ergodic. Suppose the averaged graph laws converge to product on every pair and on the full product of the common Kronecker factor. If the laws fail to converge to product, there are a nonempty subset of moving slots, data as in (6) for those slots and blocks as in \tref{separation}, with an infinite orbit in a marked slot's own summand, such that
\[
 \limsup_N\rho_N\{n:\ n_j\equiv d_j\bmod q_j\text{ for all retained }j,
                                \ (v_j)_j\in\mathcal R\}>0.            \tag{7}
\]
All data in this assertion are fixed before taking the upper limit.
\end{primary}
This theorem requires no further assumption on the sampling laws. We prove it in Sections~\ref{arrays}--\ref{transport}. In the rest of this section we deduce Theorems~\ref{global} and~\ref{weighted}.

\tagline{Why the upper limit in (7) matters}
At a fixed layout each of the data in (6) might be chosen to fit that layout. Our use of (7) instead requires one choice of the lattices, the rounding maps, the blocks and their action for infinitely many $N$. This permits testing all finite reductions in one compact group.
\Needspace{5\baselineskip}
\begin{lemma}[Rounded coordinates]\label{rounded}
Under \ac, the upper limit in (7) is zero for any data of the stated kind.
\end{lemma}
\begin{proof}
In a single homomorphism $\psi$ keep the coordinates
\[
                 \frac{n_j}{q_j Q}\pmod1\quad(j,Q),\qquad
                 \frac{n_j\theta_{j,l}}{q_j Q}
                \pmod1\quad(j,1\le l\le a_j,Q).
\]
Here $Q$ ranges over all positive integers. Retain the first coordinate even for $a_j=0$. Pass to any limit of the laws on $K_\psi$. For fixed $Q$, Haar probability on this group gives independent uniform residues modulo $q_jQ$ and independent uniform circles for the irrational coordinates at this $Q$. This follows by taking the free integer variables separately and using Kronecker equidistribution on each residue class. In particular the required residues modulo $q_j$ specify a clopen cylinder.

To see the rounding map explicitly, let $x$ represent $n_j\theta_{j,l}/(q_j Q)$ modulo one. The corresponding rounded entry of $v_j$ modulo $Q$ is
\[
 \left\lfloor Qx-d_j\theta_{j,l}/q_j+1/2\right\rfloor \pmod Q.
\]
Changing the representative of $x$ changes the integer by a multiple of $Q$. Each of the $Q$ possible outputs has a preimage of length $1/Q$. The residue of $m_j$ is already fixed by $n_j\bmod q_jQ$. The only possible discontinuities for each $Q$ occur when a scaled irrational coordinate hits a rounding boundary. Their countable union has measure zero for Haar and hence for the limit law. Off this union the reductions are compatible by density of the integer image and local constancy of every fixed reduction. Under Haar probability conditional on the cylinder they are uniform modulo each $Q$, giving Haar probability on $\widehat\Lambda$.

For each fixed $Q$ use the displayed formula on the entire congruence cylinder, including at boundary points. Its reduction modulo $Q$ is continuous outside a finite union of boundary sets of limit measure zero. Thus each residue test on the integer images converges in integral to the corresponding test on the compatible system defined almost everywhere above. Since these tests determine weak convergence on $\widehat\Lambda$, the subprobability laws of $v$ on the congruences converge to a measure absolutely continuous with respect to Haar probability. The closed-set bound applied to the closure in \tref{separation} gives zero upper mass. Every subsequence admits such a further subsequence, proving the lemma.
\end{proof}

\subsection{How the pair conditions follow from the spectrum}
Condition \ac\ passes to coordinate projections and to independent doubling $\rho_N\otimes\rho_N$. For the latter, write any homomorphism on the doubled lattice as the sum of its restrictions. Pass to a common subsequence of limits for the two restrictions and use that addition pushes product Haar to Haar on the sum of the compact image closures.

\Needspace{5\baselineskip}
\begin{lemma}[Continuous spectrum]\label{diffuse}
If \ac\ holds and $\sigma$ is a finite atomless positive measure on $\T^s$, then
\[
               \sup_{|\lambda|\le\rho_N}\int|\widehat\lambda|^2\,d\sigma
                        \longrightarrow0 .
\]
\end{lemma}
\begin{proof}
Otherwise choose dominated measures along a subsequence for which $E_N=\{|\widehat\lambda_N|>c\}$ has $\sigma$-mass at least $c$ for some fixed $c>0$. The limsup of these sets has mass at least $c$. Choose a point in it and restrict to indices at which the point belongs to $E_N$. Repeat, always choosing a new point by nonatomicity. A diagonal subsequence is eventually large at each of the resulting distinct frequencies $\xi_r$.

Use $\psi(n)=(\xi_r\cdot n)_{r\ge1}$ and take simultaneous weak limits on $K_\psi$ of the projected probabilities and of the complex measures. The complex limit is dominated by the probability limit, hence has an $L^1$ density. Its Fourier coefficients have modulus at least $c$ on infinitely many distinct characters, since the coordinate characters are already distinct on the dense integer image. This contradicts the Riemann--Lebesgue lemma.
\end{proof}

Realize the common Kronecker factor as a compact metrizable abelian group $K$ with Haar probability. Every $U_j$ acts there by a rotation $\alpha_j$ with dense cyclic orbit. Indeed the common eigenfunctions transform by scalar multiplication under each map. Put
\[
                       \pi(n)=(n_1\alpha_1,\ldots,n_s\alpha_s).
\]
This map has dense image in $K^s$. Statements about maps into $K^s$ are covered by \ac\ via its countable character embedding.

\Needspace{7\baselineskip}
\begin{proposition}[Haar offsets]\label{haar}
Suppose \ac\ holds and $\pi_*\rho_N$ tends to Haar probability on $K^s$. The averaged graph law, with or without anchor, tends to product.
\end{proposition}
\begin{proof}
The projected anchored tuple is $(z,z+y_1,\ldots,z+y_s)$, with $z$ Haar and independent of the offset vector $y=\pi(n)$. The limiting input law is product Haar, preserved by this triangular change of variables. For bounded measurable Kronecker tests, approximate each factor in $L^1$ by continuous functions with the same bound. The fixed Haar marginals bound the telescoping error uniformly in the offset law. Dropping the anchor gives the unanchored assertion. For a pair of moving slots, test the averages of $U_i^{n_i}U_j^{-n_j}$ on a function orthogonal to $\HK$. Its joint spectral measure for $U_i,U_j$ is atomless, since any atom would give a simultaneous eigenvector. The signed coordinate embedding into $\T^s$ preserves nonatomicity. By \lref{diffuse} and the spectral theorem the averages converge to zero in norm. With the anchor use the corresponding one-coordinate embedding. The pure point contribution is given by the Kronecker assertion. Thus all pair tests hold. Theorem~\ref{obstruction} and Lemma~\ref{rounded} exclude failure.
\end{proof}

\subsection{Completing an offset law to Haar}
\begin{proof}[Proof of Theorem~\ref{weighted} assuming Theorem~\ref{obstruction}]
First assume the offset hypothesis of \pref{haar}. Suppose $f_i\perp\HK$ and put $u_n=\prod_j U_j^{n_j}f_j$. By independence the doubled law has Haar offset limit as well. Apply \pref{haar} to the two lists without anchor. Let $F$ be the tensor of the $f_j$ and then their conjugates on $X^{2s}$, and $M_H F$ its average over the first $H$ powers of diagonal $U_i$. Each individual doubled graph is invariant under this action. Let $\gamma_{n,n'}$ denote this graph law. Invariance gives
\[
 |\langle u_n,u_{n'}\rangle|^2
 =\left|\int M_H F\,d\gamma_{n,n'}\right|^2
 \le \int |M_H F|^2\,d\gamma_{n,n'} .
\]
The integrand on the right is a finite sum of bounded tensors for fixed $H$. Averaging first in the two layouts and then passing to the limit gives
\[
 \limsup_N\EE_{n,n'\sim\rho_N}|\langle u_n,u_{n'}\rangle|^2
               \le\|M_H F\|_{L^2(\mu^{2s})}^2 .
\]
The right side tends to zero as $H\to\infty$ by the mean ergodic theorem. The tensor has continuous spectral measure since one convolution factor has no atoms. For every $|\lambda|\le\rho_N$,
\[
       \Big\|\sum_n\lambda(n)u_n\Big\|_2^2
                  \le\big(\EE_{n,n'\sim\rho_N}|\langle u_n,u_{n'}\rangle|^2\big)^{1/2}.
\]
This proves the required uniform estimate for a marked input under the offset hypothesis.

In general, pass along any proposed counterexample subsequence to an offset limit $h\,dm$, where $m$ is Haar probability on $K^s$. Fix $M\ge1$ and write $h_M=\min(h,M)$. Let $\upsilon_N$ be uniform on $[1,N]^s\cap\Z^s$, so its offsets tend to $m$ and it satisfies (1). Choose $0\le a_N\le1$ and $0\le b_N\le M$ on the offset group so that
\[
 \pi_*((a_N\circ\pi)\rho_N)\ \longrightarrow\ h_M\,dm,\qquad
 \pi_*((b_N\circ\pi)\upsilon_N)\ \longrightarrow\ (M-h_M)\,dm .
\]
For the first choice approximate $h_M/h$ (set to zero where $h=0$) in $L^1(h\,dm)$ by continuous functions in $[0,1]$ and diagonalize on a countable dense set of continuous tests including $1$. Use the same argument for the second density relative to $m$.

Denote the sum of the two measures on the lattice by $\eta_N$ and its mass by $c_N\to M$. For all sufficiently large $N$, the laws $\eta_N/c_N$ satisfy \ac\ by domination by a fixed multiple of $\rho_N+M\upsilon_N$. Their offsets tend to Haar. For $|\lambda|\le\rho_N$ we have
\[
 \big|c_N^{-1}(a_N\circ\pi)\lambda\big|\le\eta_N/c_N .
\]
Apply the Haar estimate at fixed $M$ and multiply by $c_N$. The mass omitted from $\rho_N$ tends to $1-\int h_M\,dm$. The resulting upper bound for the limiting error in norm is
\[
                    \prod_j\|f_j\|_\infty\,\int(h-M)_+\,dm .
\]
Let $M$ increase. This excludes a counterexample with any marked input. Telescoping gives (3).

For the equivalence of convergence tests, normalize eigenfunctions to have modulus one. Their nonzero product detects convergence of each indicated Fourier coefficient even under weak convergence. Conversely use (3) and approximate the projected inputs successively by finite sums of eigenfunctions. At each replacement the $L^2$ error is bounded by its one-coordinate error times the total mass bound and the other sup norms. This proves norm convergence.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{global}, assuming \tref{obstruction}]
Take $\lambda_N=\rho_N$. By (1), each tensor of eigenfunctions with a nonconstant entry has limit zero. The remaining constant term is the product of the integrals. The same approximation and (3) give (2). Necessity was proved in \secref{intro}.
\end{proof}

\subsection{What the tests say on a fixed system}\label{fixed}
For a fixed family of commuting, individually ergodic maps, let $B_N$ denote the average on the product space,
\[
 B_N=\sum_n\rho_N(n)(U_1^{n_1}\otimes\cdots\otimes U_s^{n_s})
 \quad\text{on } L^2(\mu^{\otimes s}).
\]
The following deduction uses \tref{weighted}. In particular, the difference tests that appear in the classification problem of \cite[Problem~17]{K} follow from the product test under the present hypotheses.

\Needspace{7\baselineskip}
\begin{proposition}[Fixed-system tests]\label{fixedtests}
Assume \ac. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\widehat\rho_N(\theta)\to0$ for all nonzero $\theta\in\prod_j\Sigma_j$.
\item $A_N$ converges weakly in $L^2$ to the product of the means for all bounded inputs.
\item The same conclusion holds in norm.
\item $B_N$ converges weakly to the projection onto constants.
\item $B_N$ converges strongly to the projection onto constants.
\end{enumerate}
Each implies strong convergence of $\sum_n\rho_N(n)U_i^{n_i}U_j^{-n_j}$ to the projection onto constants for every $i\ne j$.
\end{proposition}
\begin{proof}
Testing on normalized eigenfunctions gives (i) from either weak conclusion. Their pointwise product has modulus one, and so does their tensor product. Conversely, (i) gives (iii) by (3) and approximation on the Kronecker factor. For (v), use the joint spectral theorem on a simple tensor. Its spectral measure is the product of the individual spectral measures. If some entry has continuous spectrum, this measure is atomless and \lref{diffuse} applies. Tensors of eigenfunctions are handled by (i), and these two classes span a dense subspace. Both norm conclusions imply their weak counterparts.

For a difference, a common eigenfunction with frequencies $t_i,t_j$ gives the vector with entries $t_i,-t_j$ in the two indicated slots and zeros elsewhere. This lies in $\prod_l\Sigma_l$ by conjugation. It is nonzero for a nonconstant eigenfunction. On the orthogonal complement of the common Kronecker factor the joint spectral measure of the two maps is atomless. Apply \lref{diffuse} after the signed coordinate embedding.
\end{proof}

\tagline{A sufficient class for the classification problem}
Let $a_1,\ldots,a_s$ be integer sequences whose empirical laws satisfy \ac. On \emph{each} commuting system, the strong product test alone is equivalent to joint ergodicity with the product of the means as target. Either implies all the strong difference tests. Indeed, if one map is nonergodic, put a nonzero bounded centered invariant function in its slot and ones elsewhere. This rules out both product and joint ergodicity. In all other cases \pref{fixedtests} applies. Density and contractivity allow us to check the linear tests on bounded functions. The spectral test \textup{(i)} in that proposition retains its individual ergodicity hypothesis.

This gives a sufficient class in \cite[Definitions~4.1--4.2 and Problem~17]{K}. For common times $a_j(n)=n$, Berend and Bergelson \cite[Theorem~3.1]{BB} characterize joint ergodicity by the product and difference tests together. For $s>1$ any common times, including the sparse times studied in \cite{SC}, fall outside \ac, since their profinite images lie on the Haar-null diagonal. For Hardy sequences of polynomial growth, Donoso et al.\ prove sufficiency of the two tests in \cite[Theorem~1.5]{P} and the equivalence for pairwise independent families in \cite[Theorem~1.9]{H}.

\tagline{The graph formulation}For the individually ergodic maps above, under \ac, an averaged graph law, with or without anchor, converges to product exactly when its projection to the full product of Kronecker factors does. In fact, on a tensor test, (3) replaces the moving functions by their Kronecker projections with vanishing error. Against their product one may then project the anchor as well. The converse follows by restriction. Thus the separate pair tests in \tref{obstruction} are automatic in this formulation. This argument uses (3) only after the deduction of \tref{weighted} from \tref{obstruction}.

\subsection{Powers of one weakly mixing map}\label{singleweak}
Here is a case in which the graph argument can be replaced by the result of Lupini \cite{L}. Let $U_j=T^{d_j}$ with $d_j\ne0$ and $T$ weakly mixing. Assume \ac. For two distinct slots, the correlation of centered bounded tests at a layout is a matrix coefficient of $T^{d_in_i-d_jn_j}$. It has the form
\[
 c(n)=\int_{\T^s}e(n\cdot\theta)\,d\sigma(\theta)
\]
for an atomless complex measure $\sigma$. Indeed the cross spectral measure on the circle has atomless variation, and the map putting $d_i t$ and $-d_jt$ in the two slots has finite fibers. For an anchor there is just one nonzero multiplier. Choosing a phase at each layout and applying Cauchy--Schwarz gives
\[
 \sum_n\rho_N(n)|c(n)|\le
 |\sigma|(\T^s)^{1/2}
 \sup_{|\lambda|\le\rho_N}\left(\int|\widehat\lambda|^2\,d|\sigma|\right)^{1/2}
 \longrightarrow0
\]
by \lref{diffuse}.

By the coding argument of Section~\ref{intro} we may work on a standard space. If a bounded tensor test failed to approach its product value in probability over layouts, a subsequence would give positive mass bounded away from zero to a fixed deviation. Choose successively from those sets layouts on which the first $m$ pair tests from a countable dense family have errors below $1/m$, passing to a further index at each step. This is possible by the preceding estimate and a finite union bound. The resulting deterministic layouts have all pair marginals converging to product by approximation. The prescribed-layout result stated in \cite{L} then contradicts the deviation. The same reasoning applies to the independent double, which also satisfies \ac. Integrating the bounded tests gives the graph conclusion needed in the first paragraph of the proof of \tref{weighted}. This gives the special case of (3) for powers of one weakly mixing map independently of \tref{obstruction}. The argument does not identify the graph law for a family of different commuting maps.
\section{Ordered arrays and conditional laws}\label{arrays}
We begin the proof of \tref{obstruction}. Minimality will give a joining whose proper marginals are product. We need two different ways of sampling such marginals. At a fixed parameter we will use a square of states to find common one-dimensional spaces for the row and column operators. After integrating out some parameters we will need to compare two tuples at a shared state. The first calculation uses the second line of (9) below. The second calculation needs the first line of (9) and a separate projection identity.

The construction retains the original graph laws so that functions obtained on the enlarged space can be tested at actual layouts in \secref{lines}. Sections~\ref{names}--\ref{transport} then compare the resulting multiplicative identities at different times.

\tagline{Notation for the proof of \tref{obstruction}}
The following symbols distinguish the original system, the extension and its parameter spaces. A level counts the number of independent layouts used to form an array. In particular, level one is a tuple and level two is a square.
\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{.215\linewidth}p{.735\linewidth}@{}}
\hline
$I,\ i,\ D$ & Retained slots, marked moving slot and maximal distal factor of $U_i$ on $X$.\\
$A_n,\ \sigma_n$ & Space of global labels at level $n$ and its law. The action fixes each global label.\\
$Y,\ m_n$ & Local state space and the joint law of the global label and the $I^n$ array of states.\\
$\mathcal P_n,\ p_n$ & Parameter field and a measurable map generating it. These fields can carry a nontrivial action.\\
$u,\ \eta_u$ & Local parameter and the conditional state law given $u$.\\
$p,\ \lambda_p$ & Tuple parameter and the conditional tuple law given $p$. Its entry at $s$ has law $\eta_{p[s]}$.\\
$B,\ \pi$ & Laws of the level-one global label and tuple parameter after fixing a level-zero label.\\
$D(u),\ L_E(u)$ & List of lines at $u$ and the subgroup selected by an occurrence set $E$.\\
\hline
\end{tabular}
\end{center}
\subsection{Minimal failure and the marked slot}
Assume the hypotheses of \tref{obstruction}. We may truncate the laws to finite support with error tending to zero in total variation. This changes neither convergence nor the positive upper probability we seek. Choose a set of slots of least cardinality on which some bounded product test fails to converge to its product value. Relabel these slots as $I=[k]$. By the pair tests $k\ge3$. Keep the notation $\rho_N$ for the projected laws of the retained moving slots.

Realize each standard space in a compact metric model. Joinings with fixed marginals are compact metrizable in the weak topology. Integrals against arbitrary bounded measurable tensors are continuous there, by bounded continuous approximation in $L^1$ in each marginal and telescoping. This also gives closedness of diagonal invariance. One may equivalently use a compact shift model by coding a countable generating family along the action.

Take a subsequence on which the chosen test stays a positive distance from its product value, then a further subsequence on which the averaged graph laws on $I$ converge to a joining $\lambda_*$. By continuity the joining is nonproduct. All proper marginals are product by minimality. The projection onto $\HK^k$ is product by the full Kronecker test, using constant inputs in the discarded slots.

Fix a moving slot $i$. Use its transformation $U_i$ for the relative structure arguments and denote its maximal measure-distal factor by $D$. All powers of other maps preserve this factor by commutation. The extension $X\to D$ is relatively weakly mixing. We use \cite[Section~2.2, Proposition~2.2(1)--(4)]{D} for relative structure, including on the nonergodic auxiliary levels. Distality means a tower of relatively compact extensions and inverse limits over the trivial factor. For the application of \cite{M} to $D$, each stage of its tower is ergodic because it is a factor of $(X,U_i)$. The Mackey--Zimmer representation identifies each relatively compact successor with a homogeneous skew product \cite[Theorem~5.3 and corrigendum, Sections~1--2]{J}. For a fiber $H/M$ we may replace the compact group $H$ by its image on $L^2(H/M)$. This representation is strongly continuous and the Hilbert space is separable since the extension is standard. The image is therefore metrizable. The kernel fixes every point by continuity and full support of the invariant measure, so it lies in $M$ and the homogeneous space is unchanged. The skew product with fiber $H/M$ is a factor of the group extension with fiber $H$. There right translations commute with the dynamics and have the base as invariant factor. Thus $D$ is measurably distal in the sense of \cite[Sections~2.1 and~2.5]{M}. On the possibly nonergodic levels we use relative weak mixing in the conditional correlation sense. If $\EE(f\mid\mathcal B)=0$ then
\[
 \lim_{H\to\infty}\frac1H\sum_{r=1}^H
 \|\EE(\bar f\, U_i^r g\mid\mathcal B)\|_2^2=0
 \qquad(f,g\text{ bounded})
\]
for a relatively weakly mixing extension over $\mathcal B$. The same estimate with the centered input in the other position follows by invariance and the inverse action. Only the distal factor of $U_i$ is used.

The projection of $\lambda_*$ to $D$ in slot $i$ and to the full systems in every other slot is product. Indeed, under diagonal $U_i$ this is a joining between the ergodic distal system $D$ and the possibly nonergodic product system $X^{k-1}$. The first has Kronecker factor $\HK$ and the second has Kronecker factor $\HK^{k-1}$. For the second assertion tensors with a continuous-spectrum entry have atomless spectral measure by convolution, and the remaining eigenfunction tensors span $L^2(\HK^{k-1})$. A product joining on the two Kronecker factors follows from the hypothesis on $\HK^k$. In fact one may test this by a character in the marked slot and a product of characters in the remaining slots, since such products span both factor spaces. The quasi-disjointness theorem for distal systems \cite[Theorem~1.4 and Proposition~2.1]{M} therefore gives the claim.

Choose a bounded product test distinguishing $\lambda_*$ from $\mu^k$. Replacing its $i$th factor by its conditional expectation on $D$ makes the two integrals equal, by the preceding paragraph. Their difference is therefore unchanged on subtracting this conditional expectation. The residual product has zero integral for $\mu^k$. After rescaling the factors we obtain
\[
 \int\prod_{j\in I}f_j(x_j)\,d\lambda_*\ne0,\qquad
 \EE(f_i\mid D)=0,\qquad \|f_j\|_\infty\le1 .
\]
Write $\mu_d$ for the conditional law on $X$ over $d\in D$.

\tagline{Notation in the construction}Time invariance and equivariance of laws, parameter fields and maps refer to the full countable $\Gamma$-action. The relative structure and its mixing estimates use $U_i$. The displacement in slot $j$ of a layout $t$ is $g_j(t)=t_jh_j$, or zero at the anchor. Layouts are kept in their original order. No comparison of their sizes is used.

\tagline{Individual graph laws}The averaged law $\lambda_*$ has independent proper marginals. Individual limiting laws whose average is $\lambda_*$ can still specify a rotation offset between two slots. The conditional projection used later must retain such offsets. We therefore keep a distribution on joinings and an array of points sampled from the joinings.

\subsection{Keeping the distribution of the graph law}
At level $n$ take $n$ independent layouts $t^1,\ldots,t^n$ with separate indices $N_1,\ldots,N_n$. Record the entire probability law
\[
 a=\Law_\mu\left(\left(T^{\sum_{r=1}^n g_{w_r}(t^r)}x\right)_{w\in I^n}\right).
\]
This is a random point in the compact metric space of joinings with the given coordinate laws. Use a compact shift model. Restricting to any face retaining the axes $S\subset[n]$ gives the analogous law on the retained layouts, in their original order. The deleted slots contribute one common translate. Thus the marginal map $d_S$ depends only on $S$, is continuous on the subspace with these face equalities, and composes under further deletion.

Write $\sigma_n$ for the iterated weak limit of the distribution of $a$, using one fixed free ultrafilter along the chosen subsequence and taking $N_n$ first. Since discarded indices do not enter $d_S a$, the pushforward of $\sigma_n$ by $d_S$ is $\sigma_{|S|}$. Write $A_n$ for the resulting probability space, with $A_0$ trivial. Set $m_n^a=a$ and $m_n(da,dy)=\sigma_n(da)m_n^a(dy)$. In particular $\int a\,d\sigma_1(a)=\lambda_*$.

\Needspace{5\baselineskip}
\begin{lemma}[Independence on a proper set of planes]\label{planes}
For $n\ge1$ let $b=d_{[n-1]}a$ and let $C_j$ be the plane obtained by fixing the last slot at $j$. For $J\subsetneq I$ and bounded measurable tests,
\[
 \int \varphi(b)\prod_{j\in J}F_j(C_j)\,dm_n
 =\int\varphi(b)\prod_{j\in J}\left(\int F_j\,dm_{n-1}^{b}\right)d\sigma_{n-1}(b).
 \tag{8}
\]
\end{lemma}
\begin{proof}
Take continuous tests first. For fixed earlier layouts write
$G_w=\sum_{r<n}g_{w_r}(t^r)$ and
$H_j(x)=F_j((T^{G_w}x)_{w\in I^{n-1}})$.
The integrand contributed by the planes is then
$\prod_{j\in J}H_j(T^{g_j(t^n)}x)$.
The last layout has limiting averaged joining $\lambda_*$. Its marginal on $J$ is product, so after the innermost limit the integral of this expression is
$\prod_{j\in J}\int H_j\,d\mu=\prod_{j\in J}\int F_j\,db$.
The factor $\varphi(b)$ is fixed in this limit. Each sum over earlier layouts is finite, so this calculation needs no uniformity in those layouts.

For continuous tests the left side before passing to the limits is the expectation of a continuous function of $a$. After the inner limit the answer is the expectation of a continuous function of $b$. Taking the remaining limits proves (8). Uniqueness of the resulting joint measures gives the formula for bounded measurable tests. The distinction is useful because measurable plane tests need not integrate continuously against a moving graph law. For example, graphs of small nonzero translations of a circle miss the diagonal even as their limit is supported there.
\end{proof}

\subsection{The class of extensions}
We adapt the ordered arrays of \cite[Section~3]{R}. The global labels take values in standard probability spaces $(A_n,\sigma_n)$ with trivial time action. For $S=\{s_1<\dots<s_m\}\subset[n]$ require measure-preserving maps $d_S:A_n\to A_m$, with $d_{[n]}$ the identity and $d_H d_S=d_{\{s_h:h\in H\}}$ for $H\subset[m]$. We also require the state space $Y$ to be standard. A local system $Y$ has equivariant factors $X$ and $A_0$. Write $x$ for its $X$ coordinate. Give $A_n\times Y^{I^n}$ time-invariant laws $m_n=\sigma_n(da)m_n^a$, with $m_0$ the law of $Y$ paired with its $A_0$ coordinate. For each face retaining $S$, its conditional state law given the global label $a$ must equal $m_{|S|}^{d_S a}$. We use $I^0=\{\varnothing\}$, so the level-zero state is a single point of $Y$. All identities between conditional laws hold almost surely. We can impose the identities simultaneously by first using countable determining classes on the standard Borel spaces.

Each level has a time-stable parameter field $\calP_n$, represented by $p_n$, containing $A_n$ and all lower face parameters. The field admits a standard Borel model modulo null sets. Indeed, take a countable dense family of events in the measure metric and code their indicators and all their $\Gamma$-translates. This also realizes the induced action on the parameter. Write $Z_j=(b,C_j)$, $p_j^-=p_{n-1}(Z_j)$, and $m_{n-1}(\cdot\mid p_j^-)$ for the conditional full lower law. We require for $n\ge1$ and $J\subsetneq I$
\[
\begin{split}
 \Law((Z_j)_{j\in J}\mid b)
    &=\bigotimes_{j\in J}m_{n-1}(\cdot\mid A_{n-1}=b),\\
 \Law((Z_j)_{j\in J}\mid \calP_n)
    &=\bigotimes_{j\in J}m_{n-1}(\cdot\mid p_j^-).
\end{split}                                                           \tag{9}
\]
At zero we require $D(x)$ measurable in $\calP_0$ and $\Law(x\mid\calP_0)=\mu_{D(x)}$.

An extension projects to the old object by maps on the globals and one local state map, applied coordinatewise, commuting with time, face maps, the $A_0$ map and projection to $X$. They preserve integrated laws and pull old parameters into new parameters. These rules compose. We also impose the following conditions on the original coordinates.

\tagline{Two conditionings}The first line of (9) uses $b$, the earlier global, even when there is information in $A_n$ beyond $b$. For independent uniform times on an irrational rotation, the individual graph law specifies all relative offsets. Conditional on that entire law, pairs are translates of one another. This precludes replacing $b$ by $a$ in the first line. In the second line, the individual conditional laws can change with their own parameters.

\subsection{Retaining the original conditional laws}
To test functions constructed on an extension against actual layouts, we must retain the conditional laws on the original system.

Let $A_n^\circ$ denote the initial global space of graph laws with its ordered limiting distribution $\sigma_n^\circ$. Keep projections $r_n:A_n\to A_n^\circ$ commuting with every face map and respected by extensions. For $a\in A_{p+s}$ put
\[
 a^- = d_{[p]}a,\qquad b_s=r_s(d_{\{p+1,\ldots,p+s\}}a).
\]
Here $b_s$ is itself a probability measure on $X^{I^s}$. Include the following requirements in the class used for saturation.
\begin{enumerate}
\item The law of the full $X$ array given $a\in A_n$ is $r_n(a)$.
\item The variables $a^-$ and $b_s$ are independent for every $p,s\ge0$.
\item For $c\in I^p$, $J\subseteq I^s$ and bounded $F$ on $X^{I^s}$ require
\[
 \EE\big(F(x_{c,*})\mid a,(y_{i,w})_{i\in I^p,\ w\in J}\big)
     = K_F(b_s,x_{c,J}),                                                \tag{S}
\]
where $K_F(b,z)=\EE_b(F\mid X_J=z)$ is obtained by disintegrating the law $\sigma_s^\circ(db)b(dx)$. We include $p=0$, with its unique empty prefix.
\end{enumerate}
The three requirements concern the original coordinates. In particular, a refinement may change the conditional distribution of intermediate states at a finer global label. The first requirement specifies only the distribution of the $X$ coordinates at that label.

\Needspace{5\baselineskip}
\begin{lemma}[Preservation of the suffix laws]\label{suffixlaws}
The original arrays satisfy the three requirements with $r_n$ the identity. The requirements persist under countable inverse limits of extensions respecting the maps $r_n$.
\end{lemma}
\begin{proof}
The first requirement holds by construction. Hold the first $p$ layouts fixed and denote their prefix displacements by $G_i$ for $i\in I^p$. For the chosen prefix $c$ define
\[
 (\Delta z)_{i,w}=T^{G_i-G_c}z_w,\qquad w\in I^s.
\]
Before taking limits the full graph law is $\Delta_* b_s$, by invariance under a common translation. For these fixed earlier layouts the map $b\mapsto\Delta_* b$ is continuous on the space of joinings. Indeed composing a tensor test with $\Delta$ gives another bounded measurable tensor test, after grouping the factors having the same suffix index. The fixed coordinate marginals give the required continuity. In the inner $s$ limits we may therefore sample $b_s$ with law $\sigma_s^\circ$, then sample $z$ from $b_s$ and take the full array $\Delta z$.

The prefix label is fixed in this calculation. Testing the two labels against products of continuous functions and taking the outer $p$ limits gives the second requirement. At the same fixed prefix, the observed states in (S) generate exactly $\sigma(z_w:w\in J)$, since $Y=X$ and the row $c$ is retained. The full label is determined by $b_s$ and conversely determines $b_s$ by restriction. This proves (S) at this stage.

To pass (S) through the outer limits, test against a continuous function of the full label times a bounded tensor in the observed states. The law of $(b_s,z_J)$ is fixed independently of the earlier layouts. In $L^1$ of that law approximate $K_F$ by finite sums of continuous label functions times bounded coordinate tensors. Approximate $F$ by tensor sums in $L^1$ of the fixed integrated suffix law. The errors, multiplied by the sup norm of the testing function, are uniform in the earlier layouts. Each approximating integral passes to the limit by continuity of the face maps and continuity of tensor integrals on joinings. Taking the errors to zero and then using a monotone class argument proves (S) for arbitrary bounded tests.

Under a countable inverse limit the conditioning fields in requirements 1 and 3 increase to the limit fields, while the right sides evaluated on the original coordinates remain unchanged. Martingale convergence gives both requirements. The second follows by testing the prefix label on cylinder sets.
\end{proof}

\subsection{Initial parameters and saturation}
\Needspace{5\baselineskip}
\begin{lemma}[Initial parameter fields]\label{firstparameters}
With $Y=X$, let $\calP_n$ be the maximal distal factor for diagonal $U_i$ on the integrated level $m_n$. These fields give an object in the class above.
\end{lemma}
\begin{proof}
We use the structure and relative disjointness statements for possibly nonergodic systems in \cite[Proposition~2.2(1)--(4)]{D}. The fields are stable under $\Gamma$ by commutation. The global labels are invariant and each lower distal factor pulls back to a distal factor. Hence all these fields lie in $\calP_n$, with $\calP_0=D$. The original coordinate requirements follow from \lref{suffixlaws}.

The first line of (9) is (8). For a nonempty proper $J$, let $\mathcal B=\bigvee_{j\in J}\sigma(p_j^-)$. Each parameter contains $b$. Disintegrating the product in the first line of (9) separately over these parameters gives the product of the individual conditional laws over $\mathcal B$. Consider the extension generated by the $Z_j$, $j\in J$, over $\mathcal B$. For bounded tensors $F=\prod_j F_j(Z_j)$ and $H=\prod_j H_j(Z_j)$ the conditional correlation
\[
 \EE\big((U_i^r F)\overline H\mid\mathcal B\big)
   =\prod_{j\in J}\EE\big((U_i^r F_j)\overline{H_j}\mid p_j^-\big)
\]
uses the diagonal action at the appropriate levels. If $F_l$ is centered over $p_l^-$, the squared $L^2$ norm of this product is bounded by a fixed multiple of the squared norm of the $l$th conditional correlation at level $n-1$. Its Ces\`aro average tends to zero by relative weak mixing over the maximal distal factor. Subtracting the projection of a tensor onto $\mathcal B$ and telescoping gives a sum of tensors with one centered factor. Density now gives relative weak mixing over $\mathcal B$.

The two factors $\sigma(Z_j:j\in J)$ and $\calP_n$ of $m_n$ both contain $\mathcal B$. Their joint law identifies the base coordinates. The first extension of $\mathcal B$ is relatively weakly mixing by the preceding calculation, and the second is relatively distal by \cite[Proposition~2.2(2)]{D}. Relative disjointness \cite[Proposition~2.2(4)]{D} therefore gives
\[
  \EE(F\mid\calP_n)=\EE(F\mid\mathcal B)
       =\prod_{j\in J}\EE(F_j(Z_j)\mid p_j^-)
\]
for every bounded tensor $F$ as above. This is the second line of (9).
\end{proof}

For $n\ge1$ define three types of fields
\[
 \calP_n,\qquad \calO_{n,j}=\sigma(b,C_s:s\ne j),\qquad
 \calG_{n,j}=\calP_n\vee\calO_{n,j}.
\]
In particular $\calO_{n,j}$ records the earlier label $b$ without adjoining the entire label $a$. This choice determines what is observed in the calculation of (11).

\Needspace{5\baselineskip}
\begin{lemma}[Simultaneous saturation]\label{saturate}
There is an extension of the initial object such that for every further extension, every listed field $\mathcal H$ and every full level test $F\in L^2$ of the chosen object,
\[
       \EE(F\mid\mathcal H')=\EE(F\mid\mathcal H).                       \tag{10}
\]
Here $\mathcal H'$ denotes the corresponding field of the further extension and functions on the right are pulled back. Tests $F$ may use all global information.
\end{lemma}
\begin{proof}
First take a tower of countably many extensions. Use compatible paths for labels and states, the consistent integrated laws for the probability measures, and increasing joins for the parameters. At each level a test of a face from a finite stage has, given any later global label, the conditional expectation prescribed by restriction of that later label. Martingale convergence on the full level and on the face identifies the two limits. This proves the face property. For either line of (9) use products of bounded tests from a common finite stage. The left side tested on such a product converges by the same argument. The factors on the right converge separately by martingale convergence at the lower level, hence also in product by boundedness. Cylinder tests generate the limit spaces. The condition at level zero follows likewise, and \lref{suffixlaws} handles the original coordinates. Thus the limit lies in the class.

For a fixed test and field, the energy $\|\EE(F\mid\mathcal H)\|_2^2$ increases under extension and is at most $\|F\|_2^2$. At the start of each round list a countable dense family of bounded tests for each level, paired with all the listed fields at that level, in one sequence. In round $r$ process the first $r$ entries of each of the first $r$ sequences, one at a time. For each entry take an extension giving energy within $2^{-r}$ of the supremum over extensions of the current object. Use the inverse limit of these rounds.

Any further extension of the limit is an extension of every intermediate object by composition. For each listed pair its energy gain over the limit is therefore at most $2^{-r}$ for all sufficiently large $r$. The gain is the squared norm of the difference in (10), by nested orthogonal projection. This proves (10) for the listed tests and then for all tests by density of the finite-stage spaces and contractivity.
\end{proof}

\subsection{Moving the first axis into each state}
Fix an object satisfying (10). Choose parent rows $R\subset I$, $|R|\le k-2$, and a retained row $c\notin R$. We call the following regrouping a \emph{roll}. The first axis becomes part of each local state. More precisely, take
\[
 A'_n=A_{n+1},\qquad Y'=A_1\times Y^I\ \text{with law }m_1,\qquad
 \calP'_n=\calP_{n+1}\vee\sigma(y_{a,w}:a\in R,\ w\in I^n).
\]
For $a\in A_{n+1}$ the new state at $w$ is $(d_{\{1\}}a,(y_{l,w})_{l\in I})$. Let $m'_n$ be the law after this regrouping. A new face restriction keeps the first axis and the shifted indices of its retained axes. The projection to the old object sends the global label to $d_{\{2,\ldots,n+1\}}a$ and the local state to $y_{c,w}$. Set $r'_n=r_n\circ d_{\{2,\ldots,n+1\}}$.

\Needspace{5\baselineskip}
\begin{lemma}[Admissibility of rolls]\label{rolls}
For every such $R$ and $c$ the roll is an extension in the class used in \lref{saturate}.
\end{lemma}
\begin{proof}
The face and integrated projection properties follow by restriction, as does inclusion of the projected old parameters in the new fields. The first original-coordinate requirement follows by retaining row $c$. For the second apply the old requirement with prefix length $p+1$. For (S) a new prefix $v\in I^p$ corresponds to $(c,v)$. The observations over $J$ contain all first-axis entries at each observed position, together with a global label already determined by $a$. The conditioning field is therefore precisely the old one with prefix length $p+1$, and the original suffix label is unchanged.

The first line of (9) for the roll follows from the old first line at level $n+1$ by regrouping each last-axis plane. At zero the second line of (9) at level one applied to $R\cup\{c\}$ gives
\[
  \Law(x'\mid\calP'_0)=\Law(x(y_c)\mid p_0(y_c))=\mu_{D(x(y_c))}.
\]
Indeed the parent entries are independent of the retained entry given $\calP_1$. It remains to verify the second line of (9) at all positive levels. For $R=\varnothing$ this is the original second line after regrouping. We induct on $|R|$ simultaneously at all levels and for all choices of retained row.

Fix $n\ge1$, omit a last-axis slot $j_0$ at old level $n+1$, and write $J=I\setminus\{j_0\}$. Let $E=p_{n+1}$, $O=(C_j)_{j\in J}$, and let $E_j$ denote the individual parameter of plane $C_j$. Write $A_j$ for its slices in rows $R$, and $B_R$ for the slices of those rows in the missing plane. The new full parameter generates $\sigma(E,(A_j)_{j\in J},B_R)$. Given $E$, the outside planes have product law with the $j$th factor depending only on $E_j$.

We show that the conditional law of $B_R$ given $(E,O)$ depends only on $(E,(A_j)_{j\in J})$. Expose the missing slices one row at a time. Given the already exposed rows $R'\subsetneq R$, let $c'\in R\setminus R'$ be the next row. The roll with parents $R'$ retaining $c'$ is an extension by the induction hypothesis. Under regrouping its enlarged field $\calG'_{n,j_0}$ generates precisely $\sigma(E,O,B_{R'})$. The projected old field $\calG_{n,j_0}$ is generated by the parameter of row $c'$ and that row's outside slices. These are measurable in $E$ and the $A_j$, respectively. Let $B_c$ denote the missing slice of row $c$, and let $K_c$ be the kernel of that slice given the old $\calG_{n,j_0}$, pulled back by retaining row $c$. Identity (10) gives
\[
 \EE\big(f(B_{c'})\mid E,O,B_{R'}\big)
     =K_{c'}f
\]
for every bounded $f$. The right side is measurable in $E$ and the outside slices of row $c'$ alone. Applying this equality in reverse order of exposure gives
\[
 \EE\left(\prod_{c\in R} f_c(B_c)\,\middle|\,E,O\right)
       =\prod_{c\in R} K_c f_c .
\]
Every factor is measurable in $(E,(A_j)_{j\in J})$. The claim follows by a monotone class argument.

Finally disintegrate the product law of $O$ given $E$ separately over the $A_j$. This gives independent factors conditioned on $(E_j,A_j)$. The dependence just proved says that further conditioning on $B_R$ does not change this law. The pairs $(E_j,A_j)$ generate exactly the new individual plane parameters, so we have the second line of (9) for the rolled object. Projection gives every proper family. In this induction (10) has been applied only to rolls already known to be extensions.
\end{proof}

\section{Conditional independence on a square}\label{square}
\subsection{Two laws on the square}
At level two write $E_\square$ for the full level parameter, $p_a$ for the parameter of row $a$, $q_j$ for that of column $j$, and $u_{aj}=p_a[j]=q_j[a]$ for a cell parameter. Denote the conditional local and tuple laws given their own parameters by $\eta_u$ and $\lambda_p$.

In the following lemma all variables are sampled conditionally on $E_\square$. Let $Y_{A,t}$ denote the subarray with row indices in $A$ and column indices in $t$.

\Needspace{5\baselineskip}
\begin{lemma}[The grouped square]\label{groupedsquare}
For almost every full parameter, every proper family of rows is independent with laws $\lambda_{p_a}$, and every proper family of columns is independent with laws $\lambda_{q_j}$. Partition the rows into three nonempty groups $P,A,B$ and the columns into $r,s,t$, in any order. The resulting nine entries satisfy the following properties.
\begin{enumerate}
 \item Entries within every grouped row or grouped column are pairwise independent.
 \item Given $Y_{P,I}$, any two grouped columns are conditionally independent. The law of each uses only its intersection with $Y_{P,I}$.
 \item Given $Y_{P,I}$ and $Y_{I,r\cup s}$, the law of $Y_{A,t}$ is its law given only $Y_{A,r\cup s}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The column assertion is (9). For a row $a$ and a set of at most $k-2$ other rows, use \lref{rolls} with those rows as parents, retaining $a$. For $\calP_1$, identity (10) gives row $a$ its law $\lambda_{p_a}$ given the full parameter and all those parents. Successively exposing at most $k-1$ rows proves the row assertion. Within each individual row and column every proper marginal is product by the second line of (9) at level one. Taking products over the relevant rows or columns proves property 1.

Apply (9) in the roll with parent set $P$. Given $E_\square$ and $Y_{P,I}$, any proper set of columns has independent laws, each conditioned on its own parameter and parent entries. Any two grouped columns together omit at least one column, giving property 2.

For property 3 choose $j_0\in t$. First reveal $Y_{A,t\setminus\{j_0\}}$. Given $Y_{P,I}$ and $Y_{I,r\cup s}$ its law is a product of the individual cell laws, by the preceding rolled identity and the fact that $P\cup A$ is proper. To obtain the remaining entries, condition temporarily on every column except $j_0$. Reveal the entries in $Y_{A,\{j_0\}}$ in order. At each step include the previously exposed rows of $A$ among the parents. Their outside entries are already known, so this enlarges the information only by the revealed entries in column $j_0$. There are at most $|P|+|A|-1\le k-2$ parents. Apply (10) to $\calG_{1,j_0}$ in this roll. The kernel for an entry in row $a$ is its kernel in $\lambda_{p_a}$ given just $Y_{\{a\},I\setminus\{j_0\}}$. Multiplying these kernels leaves a function of the outside entries in $A$ alone. We may thus discard the extra columns' entries outside $A$ from the conditioning. Together with the first exposure this gives exactly the conditional law for the product of rows in $A$ given $Y_{A,r\cup s}$.
\end{proof}

\subsection{The parameter identity}
We now integrate over the full square parameter. This step will identify the joint law of a row parameter and the parameters of several columns meeting that row.

Fix a typical value $a_0$ of $A_0$. The first two requirements on the original laws, with $p=0$ in the second, give
\[
 \Law(X_I\mid a_0)=\int r_1(\beta)\,d\Law(\beta\mid a_0)
                =\int b\,d\sigma_1^\circ(b)=\lambda_*,
\]
where $\beta$ is the one-axis global label. The $X$ marginal remains $\mu$. We disintegrate the identities above over $a_0$, which belongs to the conditioning fields being used. Countably many determining tests, levels, rolls and group translates suffice. We need no separate saturation assertion on this fiber.

All laws in what follows are on the chosen fiber. Write $U$ for the local parameter system, $\nu$ for its law, $B$ for the one-axis global law and $\pi=\int\pi_b B(db)$ for the law of $p_1$ disintegrated over the global label $b$. Under $\pi_b$ each $p[s]$ has law $\nu$ by restriction. Under $\pi$ any two distinct such coordinates have law $\nu^2$ by (9).

\Needspace{5\baselineskip}
\begin{lemma}[Column parameters given a row]\label{parameteridentity}
Let $\beta$ be the common column label and $\gamma$ the common row label. Put $Z=(\gamma,Y_{a,I})$ for a fixed row $a$. For every $J\subsetneq I$,
\[
 \Law(\beta,(q_j)_{j\in J}\mid Z)
   =B(d\beta)\prod_{j\in J}\pi_\beta(dq_j\mid q_j[a]=p_a[j]).             \tag{11}
\]
The same identity holds with $p_a$ in place of $Z$ in the conditioning.
\end{lemma}
\begin{proof}
It suffices to take $J=I\setminus\{j_0\}$ and project. Put $O=(\beta,Y_{I,J})$ and $S_0=Y_{a,J}$. In the roll with no parents retaining row $a$, the enlarged field $\calO'_{1,j_0}$ is generated by $O$, whereas the projected old field is generated by $S_0$ on this fiber. Indeed the earlier global label of the roll at level one is $d_{\{1\}}a_\square=\beta$, where $a_\square$ is the level-two label. The global label of the projected row is $d_{\{2\}}a_\square=\gamma$. The enlarged outside field includes $\beta$ and the outside columns. It does not adjoin $\gamma$, even though tests of the projected row may use $\gamma$. Applying (10) gives
\[
 \EE(F(Z)\mid O)=\EE(F(Z)\mid S_0)
\]
for every bounded test, including those involving $\gamma$. Since $S_0$ is determined both by $O$ and by $Z$, multiplying by a bounded test of $O$ and conditioning on $S_0$ gives conditional independence. Thus $\Law(O\mid Z)=\Law(O\mid S_0)$.

The first line of (9) gives independence of the columns in $J$ at fixed $\beta$. In one such column the joint law of its parameter $q$ and shared state $y$ is $\pi_\beta(dq)\eta_{q[a]}(dy)$ by the second line of (9) at level one. Writing $u=q[a]$, this can be disintegrated as
\[
   \nu(du)\,\eta_u(dy)\,\pi_\beta(dq\mid q[a]=u).
\]
The state $y$ determines $u$ and its marginal $\int\eta_u\,\nu(du)$ is independent of $\beta$. Taking the product over $J$ shows that $S_0$ is independent of $\beta$. In fact, with $\bar\eta=\int\eta_u\,\nu(du)$, their joint law is $B(d\beta)\bar\eta^{\otimes J}(dS_0)$. Thus the conditional law of the common label remains $B$, and the conditional product of the column kernels is taken at that one label. Given $S_0$, each such $u$ is $p_a[j]$ in its column. The displayed disintegration therefore gives (11), since $(\beta,(q_j)_{j\in J})$ is a function of $O$. To see the scope of (11), test both kernels first on a countable generating algebra of rectangles in the label and the column parameters. Off one null set of rows they agree on that algebra, hence as probability measures. We may therefore integrate any bounded measurable $H(Z,\beta,(q_j)_{j\in J})$ against the right side with $Z$ fixed. In particular the test may match a line selected from the row to lines in several columns. Finally, the kernel in (11) is measurable in $p_a$, a function of $Z$, so the tower property gives the last assertion.
\end{proof}

In particular $\beta$ is independent of a full row, and $\beta,\gamma$ have law $B\otimes B$. At cell $(a,j)$, conditional on $u=u_{aj}$, the parameters $p_a,q_j$ are independent with respective laws $\pi(dp\mid p[j]=u)$ and $\pi(dq\mid q[a]=u)$. Indeed, for a single column the integral of its kernel in (11) against $B$ is the second of these laws because $q[a]$ has law $\nu$ at each typical $\beta$. On the diagonal the two laws coincide. For several columns the common $\beta$ is sampled once for the whole product in (11).

\subsection{Active projections and exact products}
For $\lambda_p$ the active subspace at $s$ is the closed span in $L^2(\eta_{p[s]})$ of conditional expectations of bounded functions of the other entries onto entry $s$. Write $\Pi_s(p)$ for its orthogonal projection. An exact tuple consists of unimodular functions $\chi_s$, considered up to separate constant phases, with $\prod_s\chi_s(y_s)$ constant under $\lambda_p$. Call a one-dimensional span of such a function a line. Exact lines are active because each function can be read from the other entries.

For two exact tuples, the absolute means $a_s$ of their coordinatewise quotients satisfy $a_s=\prod_{t\ne s}a_t$ by the proper product laws. Either all are zero or all are one, since $k\ge3$. Thus distinct tuples are orthogonal everywhere, a line uniquely determines its partners, and the countable exact lists are groups under multiplication. Every nonidentity line has mean zero.

\Needspace{5\baselineskip}
\begin{lemma}[Fixed-square lemma]\label{squarelemma}
Consider a fixed square law with proper product marginals within every row and column and the three grouped properties above for every ordered pair of partitions. At each cell the row and column active projections commute. Their common range is spanned by the lines exact in both tuples. For an exact row tuple the corresponding lines belong to the column active spaces either at every slot or at none. The same holds with the axes interchanged.

More precisely, let $L_{s\leftarrow t}(v)$ be the conditional expectation
operator from slot $t$ to slot $s$ in a row, given the remaining entries
$v$, and let $Q_j$ be the column-active projection at slot $j$ in this
row. Then $Q_s L_{s\leftarrow t}(v)=L_{s\leftarrow t}(v)Q_t$ for
almost every $v$. Column operators satisfy the corresponding identity.
\end{lemma}

Appendix~\ref{squareapp} gives the operator argument, adapted from \cite[Sections~4.2--4.5, proof of Proposition~4.8]{R}. It applies at a fixed full parameter. The next step uses the integrated identity (11) to compare two different tuple laws sharing a cell.

\section{Exact lines and their occurrence sets}\label{lines}
The construction below adapts the analysis of the active spaces and measurable lists in \cite[Section~5]{R}. The square compares two lists of exact lines at a common cell. We first show that almost every list comes from a single countable family on the local fiber. We then determine which lines from that family occur at a given global parameter. This second step is needed to keep the same lines when we return to the original graph laws.

\subsection{From the square to countable local lists}
Keep the conditional law over $a_0$ of \secref{square}. Write $\mathcal L_s(p)$ for the set of lines exact at slot $s$ under $\lambda_p$ and put
\[
 \pi^u_s(dp)=\pi(dp\mid p[s]=u).
\]
A line in $\mathcal L_s(p)$ determines its entire tuple of partners. We include the constant line in each list.

\tagline{Measurability}
Choose countable algebras generating the standard Borel spaces. Applying Gram--Schmidt to their indicators, omitting zero vectors, realizes the fiber spaces $L^2(\eta_u)$ as measurable subspaces of $\ell^2$. Conditional expectations of indicators from the algebra on the other entries span a dense subspace of the active space. Orthogonalizing these vectors gives measurable projections $\Pi_s(p)$.

Represent each line by its unit vector with first nonzero coefficient real and positive. The fiber test for unimodularity is $\||v|-1\|_2=0$. For such vectors $v_s$, the remaining test for exactness is
\[
             \left|\int\prod_s v_s(y_s)\,d\lambda_p(y)\right|=1.
\]
These tests are Borel. Indeed, approximate each vector in its fiber by the first rational simple function from a countable list within $2^{-n}$ in $L^2$, clipping to the unit disc for unimodular vectors. For the product test, telescoping uses the prescribed marginals and gives error at most $k2^{-n}$. The summable errors also give measurable pointwise representatives on the fibers by taking almost sure limits. Restrict to the conull Borel set where the proper marginals have product law. Each section over $p$ of the Borel relation of exact tuples is countable by orthogonality and separability. The Lusin--Novikov theorem \cite[Theorem~18.10]{Kec} writes this relation as a countable union of Borel graphs of partial functions. Deleting repetitions in order gives a measurable enumeration without multiplicity, with all partners included.

\Needspace{5\baselineskip}
\begin{lemma}[Local lists]\label{local-lists}
For $\pi$-almost every $p$, the range of $\Pi_s(p)$ is the closed span of $\mathcal L_s(p)$ for each $s$. For $\nu$-almost every $u$ there is a measurably enumerated countable orthogonal list $D(u)$ of lines in $L^2(\eta_u)$ such that
\[
   \mathcal L_s(p)\subseteq D(u)
   \quad\text{for }\pi_s^u\text{-almost every }p,\quad s\in I.
\]
Each line of $D(u)$ belongs to $\mathcal L_s(p)$ with positive $\pi_s^u$ probability for at least one $s$.
\end{lemma}

\begin{proof}
For a cell $(a,s)$ with parameter $u$, (11) gives the law $\pi_s^u\otimes\pi_a^u$ for the two parameters $p,q$ of its row and column. The commutation and common-range assertions at this cell depend only
on the two tuple laws. To pass them to the conditional pair law, first
intersect the conull sets on which the grouped hypotheses hold for the
finitely many partitions and countable determining tests. Disintegrating
over $(u,p,q)$ then gives, for almost every such triple, a square to
which \lref{squarelemma} applies. No measurable selection of square
diagonalizations is needed. In particular, the projection $\Pi_a(q)$ of a unit vector on a line of $\mathcal L_s(p)$ is either that vector or zero. Indeed, on the row-active space this projection equals projection onto the common range by commutation. Its spanning lines form a subset of the orthogonal row list. The first alternative therefore occurs exactly when the line is also exact in the column.

Take $a=s$. Fix a typical $u$ and form the positive contraction
\[
                 B_u=\int\Pi_s(q)\,\pi_s^u(dq)
          \quad\text{on } L^2(\eta_u).
\]
For $v\in\ker B_u$ we have
$\int\|\Pi_s(q)v\|^2\,\pi_s^u(dq)=0$. A countable dense set in the kernel shows that $\Pi_s(p)$ annihilates the whole kernel for almost every $p$. The kernel projection is measurable, being the strong limit of $(1-B_u)^n$.
Fix such a $p$ for which the common range assertion holds for almost every $q$. If $v$ is active for $p$ and orthogonal to all its exact lines, then $\Pi_s(q)v$ belongs to their closed span for almost every $q$. Hence
$\|\Pi_s(q)v\|^2=\langle v,\Pi_s(q)v\rangle=0$.
Thus $v\in\ker B_u$ and also $v=\Pi_s(p)v=0$.

For fixed $u$, choose $s$ uniformly, draw $p$ from $\pi_s^u$, and draw a line of $\mathcal L_s(p)$ with strictly positive weights proportional to $2^{-j}$ in the enumeration. The projection dichotomy above, for all pairs of slots, implies that two independent draws of lines coincide or are orthogonal almost surely. Identify a line with its rank-one orthogonal projection. In the separable space of Hilbert--Schmidt operators, projections onto orthogonal lines have distance $\sqrt 2$. Partition this space into countably many Borel sets of diameter less than $\sqrt 2$. Within each positive-mass piece, two independent conditional draws agree almost surely, so their law is a point mass. Its projection is the conditional mean on that piece, giving a measurable enumeration of the atoms as $u$ varies. These atoms form the required list $D(u)$, distinct in notation from the distal factor $D$. Strict positivity of all list weights gives both assertions about occurrence.
\end{proof}

\subsection{When a line occurs}
For $l\in D(u)$ set
\[
 \begin{aligned}
 r_a(b,u,l)&=\pi_b(l\in\mathcal L_a(p)\mid p[a]=u),\\
 \bar r_a(u,l)&=\int r_a(b,u,l)\,B(db).
 \end{aligned}
\]
The product marginal $B\otimes\nu$ of $(b,p[a])$ makes the latter the occurrence probability under $\pi_a^u$.

\Needspace{5\baselineskip}
\begin{lemma}[Occurrence sets]\label{occurrence-sets}
There is a countable family of measurable sets of positive $B$-measure, called profiles. Each $l\in D(u)$ has a measurably assigned profile $E(u,l)$ such that for $B$-almost every $b$ and $\pi_b$-almost every $p$,
\[
 \mathcal L_s(p)=\{l\in D(p[s]): b\in E(p[s],l)\}
 \qquad(s\in I).
\]
Matched partners have the same profile.
\end{lemma}
\begin{proof}
In row $a$ of parameter $p$ fix an exact tuple $(l_s)_{s\in I}$ from its enumeration. The events $l_s\in\mathcal L_a(q_s)$ coincide almost surely by \lref{squarelemma} and the projection dichotomy in the preceding proof. Given $(p,\beta)$, where $\beta$ is the column global, any two of these events are independent by (11), since two columns form a proper family. Their common conditional probability equals its square. Consequently
\[
             r_a(\beta,p[s],l_s)\in\{0,1\}
\]
with the same value at every $s$. This holds for all the enumerated tuples at once.

The law of $(p,\beta)$ is $\pi\otimes B$. At $p[s]=u$, the event that a particular listed $l$ occurs at $s$ has probability $\bar r_s(u,l)$ independently of $\beta$. Hence for almost every $u$ and every listed $l$,
\[
 \bar r_s(u,l)\,B\{b:0<r_a(b,u,l)<1\}=0.
\]
At least one $s$ has positive first factor by \lref{local-lists}. This proves the binary assertion for every $a$.

Let $h(u,l)$ be the vector of sets $\{b:r_a(b,u,l)=1\}$, one per $a$, taken modulo $B$-null sets. It is measurable as a vector of indicators in the separable space $L^1(B)^I$. Fubini and equality of the probabilities across the row show that matched partners have identical vectors. To see that only countably many vectors are needed, put
\[
 C_h=\{u:\text{some }l\in D(u)\text{ has }h(u,l)=h\}.
\]
For typical $u,l$ choose $s$ with $\bar r_s(u,l)>0$ and $t\ne s$. Under $\pi_s^u$ the parameter $p[t]$ has law $\nu$ by the integrated proper pair law. Whenever $l$ occurs at $s$, its partner at $t$ has the same vector. Thus
$\nu(C_{h(u,l)})\ge\bar r_s(u,l)>0$.
Each such vector is an atom of the law obtained by sampling $u$ from $\nu$ and a label from $D(u)$ with strictly positive summable weights normalized on each list.

For each of these countably many vectors choose representatives $E_a(h)$ of its coordinates. The binary assertion and countability of the lists imply, at almost every tuple of global $b$, that the indicator of the presence of a line of type $h$ at slot $a$ is
\[
                    1_{E_a(h)}(b)\,1_{C_h}(p[a]).
\]
These indicators agree across slots by matching. Integrating at fixed $b$ removes the second factor at the cost of the same positive multiplier $\nu(C_h)$ at every slot. Thus the sets $E_a(h)$ agree modulo null sets. Denote their common representative by $E(h)$ and set $E(u,l)=E(h(u,l))$. Its measure is positive by the choice of $s$. Applying the binary assertion to the individual labels now yields the stated lists.
\end{proof}

\subsection{Projection at one global value}
Keep the same $a_0$. The local law is $m_0^{a_0}$, and $u=p_0$ has law $\nu$. Under $\eta_u$ the $X$ marginal is $\mu_{D(x)}$, where $D(x)$ is determined by $u$. Recall that $(r_1)_*B=\sigma_1^\circ$.

For the fixed $a_0$, choose Borel representatives for the countably many profiles. Let $\mathcal E$ consist of their finite intersections, including the whole global space. Discard the union of all $E\in\mathcal E$ with $B(E)=0$. At every remaining global, \emph{any} finite selection of profiles containing that global has intersection of positive measure. In particular, the selection can depend on the approximation to the inputs made below.

Choose a typical $\beta$ for which $\lambda=r_1(\beta)$ lies in the support of $\sigma_1^\circ$ and the marked product test on $\lambda$ is nonzero. Such choices have positive $B$ measure since the integral of the test over the graph laws is nonzero. The conditional level-one state law $m_1^\beta$ has each marginal $m_0^{a_0}$ by face consistency and $X$ array law $\lambda$ by the first requirement of \secref{arrays}. Equation (S) at $p=0$, $s=1$, $J=\{j\}$ gives, for every slot and bounded test of the remaining $X$ entries,
\[
 \EE_{m_1^\beta}(F(x_{-j})\mid y_j)
      =\EE_\lambda(F(X_{-j})\mid X_j)(x_j).                            \tag{T}
\]
A countable generating algebra and the monotone class theorem make this simultaneous for all such tests at the selected global.

Write $L^\beta(u)=\{l\in D(u):\beta\in E(u,l)\}$. By \lref{occurrence-sets}, at the selected typical $\beta$ this is an actual exact list at almost every local parameter, so it is a group. Let $\mathcal H_\beta$ be the field on $(Y,m_0^{a_0})$ generated by $u$ and measurable unimodular representatives of these lines on their domains. Its $L^2$ space consists precisely of the sections in the fiberwise closed span of the lists. Indeed, orthogonal expansion, truncation and clipping the coefficients approximate any such section by finite sums with bounded measurable coefficients. Conversely, a product of finitely many representatives and their conjugates is a listed line times a phase on the common domain. Both the index and the phase are measurable by testing inner products against the enumeration. Truncating the index shows that the closed span contains the algebra generated by the representatives and bounded parameter functions. The monotone class theorem gives the claim.

\subsection{A factor on the original system}
Define $\mathcal F_\beta$ on $X$ by
$\mathcal F_\beta=\{A:x^{-1}(A)\in\mathcal H_\beta\}$ modulo null sets. It contains $D$ because $D(x)$ is determined by $u$.

To check invariance, impose equivariance of the conditional laws for every $g\in\Gamma$ on a common conull set. The action fixes the global label. Consequently, at the chosen typical $\beta$, translation takes the actual exact lists at $p$ to the lists at $gp$ by composition with $T^{-g}$. Their identification with $L^\beta$ passes this property to $\nu$-almost every local parameter. Thus $\mathcal H_\beta$ and its induced factor $\mathcal F_\beta$ are invariant.

\Needspace{5\baselineskip}
\begin{lemma}[Projection to the original space]\label{original-projection}
For every $j$ and bounded $F$, the right side of (T), as a function of $x_j$, is $\mathcal F_\beta$-measurable. Replacing every $f_j$ by $\EE(f_j\mid\mathcal F_\beta)$ leaves the product integral against $\lambda$ unchanged and preserves centering over $D$ at the marked slot.
\end{lemma}
\begin{proof}
Test the left side of (T) against a state function orthogonal to $L^2(\mathcal H_\beta)$. Its restrictions are orthogonal to all listed lines for almost every $u$, by localization against bounded functions of $u$. Given the full one-axis parameter $p$, the marginal of entry $j$ is $\eta_{p[j]}$ and the conditional expectation of $F$ onto that entry is active. Lemmas~\ref{local-lists} and~\ref{occurrence-sets} therefore give zero pairing for $\pi_\beta$-almost every $p$. Integrating gives membership in $L^2(\mathcal H_\beta)$, and (T) gives membership on $X$ in $L^2(\mathcal F_\beta)$. In the product integral take $F$ to be the product of the other inputs and project one slot at a time. Since $\mathcal F_\beta$ contains $D$, the tower property preserves the marked centering.
\end{proof}

\subsection{A common profile on actual layouts}
Denote the projected inputs again by $f_j$ and put $c=|\int\prod_j f_j(x_j)\,d\lambda|>0$. Approximate each $f_j\circ x$ on $(Y,m_0^{a_0})$ by a finite sum $F_j$ of its fiberwise orthogonal projections onto the lines of $L^\beta(u)$. Retain only finitely many indices and profile types. The truncations converge in $L^2$ by orthogonality and countability. Every retained term is
\[
    1_C(u)\chi_l^u(y)
    \int f_j(x(y'))\overline{\chi_l^u(y')}\,d\eta_u(y')
\]
on the domain $C$ of the indicated selection. In particular a nonzero marked coefficient is an actual coefficient of the projected centered input. The identity coefficient at that slot vanishes by the conditional $X$ law. Each sum is bounded by its number of terms times $\norm{f_j}_\infty$.

Choose the sums successively, making the $L^1$ error at each step times the product of all preceding sum bounds and remaining input bounds less than $c/(4k)$. Telescoping and invariance of $m_0^{a_0}$ give total error below $c/4$ uniformly for any tuple of translations. Intersect the finitely many retained profile sets, calling their intersection $E$. They all contain $\beta$, so $B(E)>0$ by the choice of $\beta$. All retained lines belong to the list $L_E(u)$ of lines whose profiles contain $E$ modulo null sets.

The set of graph laws on which the projected $X$ product integral has modulus greater than $c/2$ is an open neighborhood of $\lambda$, by continuity of bounded measurable tensor tests on the joining space. Its $\sigma_1^\circ$ mass is positive. The space of probability measures on the compact metrizable joining space is itself compact metrizable. Thus there is an ordinary subsequence along which the distributions of the graph laws converge to their ultrafilter limit $\sigma_1^\circ$. The open-set inequality for weak convergence gives a positive lower limit, along this subsequence, for the probability that the sampled layout has graph law in this neighborhood. On each such layout the same integral is obtained by translating all $f_j\circ x$ on one copy of $(Y,m_0^{a_0})$, by equivariance and its $X$ marginal. The uniform error estimate leaves modulus greater than $c/4$ on these layouts. Hence
\[
 \limsup_N\ \EE_{t\sim\rho_N}
 \left|\int_Y\prod_{j\in I} F_j(T^{g_j(t)} y)\,dm_0^{a_0}(y)\right|>0.   \tag{U}
\]
This estimate uses one fixed set of input functions and a single positive-measure $E$. It permits passing to a typical ergodic component by the reverse Fatou inequality for bounded functions, before choosing any component-dependent rotation coordinates.

\section{Transport of the exact lines}\label{names}
\subsection{Counting compatible labels}
We adapt the counting argument of \cite[Section~5]{R}. Here the transition kernels depend on a global label. In (12) we will need two independent global labels, with one shared by the columns being compared.

Use the positive-measure intersection $E$ chosen in \secref{lines}. All statements below may be imposed simultaneously for the countably many possible positive-measure finite intersections. Call the members of $L_E(u)$ labels and write $B_E=B|_E/B(E)$.

\Needspace{5\baselineskip}
\begin{lemma}[Matching labels]\label{label-match}
For $\nu$-almost every $u$, $L_E(u)$ is a group. For $B_E$-almost every $b$ and $\pi_b$-almost every $p$, matching gives isomorphisms
$\Phi_{st}(p):L_E(p[s])\to L_E(p[t])$.
On almost every parameter square with both globals in $E$, any label at a chosen cell extends uniquely to a labeling by matched tuples on all rows and columns.
\end{lemma}
\begin{proof}
At typical $u$ each label occurs for almost every $b\in E$ under the conditional tuple kernel at $u$. The same holds for products and conjugates since each actual exact list is a group. These products and conjugates at fixed $u$ do not depend on $b$. They belong to $D(u)$ by positive occurrence, and their profiles contain $E$ modulo null sets by \lref{occurrence-sets}. This proves closure, including the identity. Partners have identical profiles, so matching restricts to a bijection with inverse $\Phi_{ts}(p)$. Uniqueness of partners under multiplication makes this a homomorphism. The enumerations give measurable maps.

Write $\tau_g(u)l$ for the line transported by composition with $T^{-g}$. By equivariant disintegration, $g$ carries $\pi_b(dp\mid p[a]=u)$ to $\pi_b(dp\mid p[a]=gu)$ since $g$ fixes $b$. Exactness and matching are preserved under this transport. In particular, positive occurrence transports $D(u)$ onto $D(gu)$, and
\[
 r_a(b,gu,\tau_g(u)l)=r_a(b,u,l)
\]
for $\nu$-almost every $u$, all $l\in D(u)$ and $B$-almost every $b$, simultaneously for all $a$ and $g$ by countability. Thus profiles are preserved. This argument uses only positivity of the enumeration weights.

The two globals $\beta,\gamma$ are independent with law $B$ by (11). Restricting both to $E$ preserves the conull square properties by absolute continuity. Extend the initial label along its row and then down each column. Under the state law at fixed full parameter the products of representatives on all columns and on the initial row are constant. Dividing the product of the column products by the initial row product shows that the product of the remaining $k-1$ row products is constant. The remaining rows are independent. Thus each of their unimodular products has expectation of modulus one and is itself constant. This proves compatibility on every row, and uniqueness follows from each step of the extension. The argument holds simultaneously for the countable labels.
\end{proof}

Give $Z_E=\{(u,l):l\in L_E(u)\}$ the measure $\xi$ defined by
\[
                    \int G\,d\xi=\int\sum_{l\in L_E(u)}G(u,l)\,\nu(du)
                    \qquad(G\ge0).
\]
It is sigma-finite since each enumeration index gives a set of measure at most one. For distinct $s,t$ let
\[
 M^b_{st}G(u,l)=\int G(p[t],\Phi_{st}(p)l)\,\pi_b(dp\mid p[s]=u).
\]
Counting the source labels and changing variables by the bijection in \lref{label-match} gives preservation of $\xi$ and, with an additional test on the source, adjoint $M^b_{ts}$. Jensen's inequality gives a contraction on the separable space $L^2(\xi)$. Write $V_gG(z)=G(gz)$ for the unitary composition operator of $g\in\Gamma$ on labels. Equivariance gives $V_gM^b_{st}=M^b_{st}V_g$.

\subsection{A common Hilbert space}
\Needspace{5\baselineskip}
\begin{lemma}[Common subspace]\label{common-subspace}
There are a closed $\Gamma$-invariant subspace $H\subseteq L^2(\xi)$ and a $B_E$-conull set of globals such that the operators $M^b_{st}$ for all $b$ in this set and all $s\ne t$ act on $H$ as a pairwise commuting family of unitaries. They annihilate $H^\perp$.
\end{lemma}
\begin{proof}
Fix distinct rows $a,d$ and distinct columns $s,t$. For $B_E\otimes B_E$-almost every pair of globals $(\beta,\gamma)$ put
\[
 A=M^\gamma_{st},\qquad B'=M^\beta_{ad},\qquad
 \kappa^\beta_a(u,dq)=\pi_\beta(dq\mid q[a]=u).
\]
Write $p=p_a$. Since $p$ determines $\gamma$ and is independent of $\beta$, (11) gives the law of $(p,q_s,q_t)$ at these globals as
\[
 \pi_\gamma(dp)\,\kappa^\beta_a(p[s],dq_s)\,
                  \kappa^\beta_a(p[t],dq_t).
\]
Both column kernels use the same $\beta$. The parameter of row $d$ also has law $\pi_\gamma$.

First disintegrate over the pair of globals. Take a common conull set for the finitely many cell choices and a countable generating class of tests. Integrate over the resulting conditional parameter square, counting its compatible labelings. By \lref{label-match}, starting at any one cell enumerates the same labelings, each exactly once. Write $z_{a,s}$ for the state consisting of the parameter and label at $(a,s)$, and similarly at the other cells. Every cell has marginal $\xi$. Starting at $(a,s)$, the joint measure of $(p,l,q_s,q_t)$, with $l$ the starting label, is
\[
 \pi_\gamma(dp)\Big(\sum_{h\in L_E(p[s])}\delta_h(dl)\Big)
 \kappa^\beta_a(p[s],dq_s)\,\kappa^\beta_a(p[t],dq_t).
\]
Indeed, first restrict to a single enumeration index. Its existence depends only on $p[s]$, and completion is possible and unique on a common conull set of squares. The two conditional kernels are therefore unchanged. Sum over indices for nonnegative tests and then use absolute integrability.

For $f,G\in L^2(\xi)$ integrate $\overline{f(z_{d,s})}G(z_{d,t})$ on the counted square. The two cell marginals give absolute integrability by Cauchy--Schwarz. Counting from $(d,s)$ gives $\langle f,AG\rangle$. Counting from $(a,s)$, the two source labels in row $a$ are $l$ and $\Phi_{st}(p)l$. Transport down the two columns and integration at fixed $(p,l)$ give $\overline{B'f(z_{a,s})}\,B'G(z_{a,t})$. Integrating on row $a$ gives
\[
 \langle f,AG\rangle=\langle B'f,AB'G\rangle,\qquad A=(B')^*AB'. \tag{12}
\]
A countable dense set of tests makes (12) simultaneous for all choices of ordered pairs.

Mix the laws of the operators uniformly over ordered distinct pairs and use $B_E$ for the global. The resulting law on the contraction ball is adjoint-invariant. Use the strong-star topology, testing operators and adjoints on a countable dense list. This topology is second countable, the operators are measurable by their matrix entries, and multiplication is jointly continuous on the ball. Equation (12) holds for two independent draws, so its closed solution set contains the product of the two supports. In particular, for each $A$ in the support we may take $B'=A$ and $B'=A^*$, even when the global distribution has no atoms.

Thus $A=A^*AA=AAA^*$. Put $H_A=\overline{\operatorname{ran} A}$. The first identity makes $A^*A$ the identity on $H_A$, whence $H_A\subseteq H_{A^*}$. Taking adjoints in the second identity gives the reverse inclusion and shows $AA^*$ fixes this same space. Consequently $A$ is unitary on $H_A$ and vanishes on $H_A^\perp=\ker A$. From (12), $H_A\subseteq H_{(B')^*}=H_{B'}$ for every supported $B'$. Reversing their roles gives equality. Call the common space $H$. Multiplying (12) by $B'$ on the left on $H$ yields commutation. All $V_g$ commute with the support by continuity and preserve $H$ in both directions.
\end{proof}

\subsection{Isolated names from transition densities}
Average one fixed ordered pair of kernels over $B_E$, calling the resulting kernel $P$. For a nonnegative $G$ on $Z_E$ put $G^\sharp(v)=\sum_{l'\in L_E(v)}G(v,l')$. Then for $\xi$-almost every $z=(u,l)$,
\[
 \begin{aligned}
 B(E)\,PG(u,l)
 &\le \int\!\!\int G^\sharp(p[t])\,\pi_b(dp\mid p[s]=u)\,B(db)\\
 &=\int G^\sharp(v)\,\nu(dv)=\int G\,d\xi.
 \end{aligned}
\]
Indeed the source label occurs for almost every $b\in E$ at $u$. After bounding the target value by the sum over its whole list, one may enlarge the integral from $E$ to all globals. The equality then uses the integrated proper pair law $\nu^2$ and independence of $b$ from $p[s]$.

Restrict both coordinates to the first $m$ enumeration indices, a set of finite $\xi$-measure. On this product the rectangle inequality extends first to finite disjoint unions of rectangles and then to all measurable sets by the monotone class theorem. Letting $m$ increase gives
\[
   \xi(dz)P(z,dz')\le B(E)^{-1}\xi(dz)\xi(dz').
\]
Choose a measurable density $0\le p(z,z')\le B(E)^{-1}$. A countable determining algebra including the whole target identifies $p(z,\cdot)\,d\xi$ with $P(z,\cdot)$ for almost every $z$. Call the vector
\[
                   w(z)=p(z,\cdot)\in L^2(\xi)
\]
the name of the label. Its norm is at most $B(E)^{-1/2}$ because each row integrates to one. Fubini and separability give measurability, and $PG(z)=\langle w(z),G\rangle$ with conjugate-linear first entry. By \lref{common-subspace}, $P$ kills $H^\perp$ and has image in $H$. Testing a countable dense subset of $H^\perp$ therefore gives $w(z)\in H$ almost surely.

\Needspace{5\baselineskip}
\begin{lemma}[Transport and isolation]\label{name-transport}
For a fixed ordered pair $s,t$ and $B_E$-almost every $b$, the isomorphism $\Phi_{st}(p)$ sends names by the unitary $D_b=(M^b_{st})^*|_H$ simultaneously for all labels at $\pi_b$-almost every $p$. The action of $g\in\Gamma$ sends names by $S_g=V_g^*|_H$. These unitaries commute. Within almost every fiber the distinct names are isolated, each with finite multiplicity.
\end{lemma}
\begin{proof}
Take $M=M^b_{st}$ for a typical $b$ giving a kernel whose operator belongs to the support. For $F\in H$, invariance of $\xi$ and the isometry on $H$ give
\[
 \int |F(z')-MF(z)|^2\,\xi(dz)M(z,dz')
      =\|F\|_2^2-\|MF\|_2^2=0 .
\]
Take $F=PG$ for $G$ in a countable dense set. The supported operators commute with $P$, so for almost every transition
\[
 \langle w(z'),G\rangle=MPG(z)=PMG(z)
             =\langle M^*w(z),G\rangle .
\]
Thus $w(z')=M^*w(z)$. The transition measure counts all source labels over the tuple law, so this equality holds simultaneously for every label at almost every parameter tuple. The corresponding identity with $V_g$ proves $w(gz)=S_gw(z)$. The commutation follows from \lref{common-subspace} and equivariance.

Choose $h\in L^2(\xi)$ strictly positive, for instance $2^{-j}$ on each list's $j$th member. Each typical name has positive coordinate $\langle w,h\rangle=Ph$. Since $Ph\in L^2(\xi)$, for almost every $u$ these coordinates are square summable over its list. Fix a name with coordinate $c>0$. Only finitely many labels have coordinate above $c/2$, and continuity of this coordinate places all sufficiently close names among them. This proves both isolation and finite multiplicity.
\end{proof}

\section{Rotation coordinates and the lattice relation}\label{transport}
In place of the one-dimensional argument in \cite[Section~6]{R}, we need permutations associated to returns in each of several time coordinates. The exact relation extracted below from (U) initially depends on the sampled layout and the local parameter. To prove \tref{obstruction} we must find \emph{one} group, with fixed blocks and an action of a fixed lattice, that works on a set of layouts of positive upper probability. We first identify groups over a common rotation coordinate, then use isolation of the names to compare nearby coordinates. The marked input will force infinitely many distinct blocks even when we restrict to returns in its own coordinate.

\Needspace{19\baselineskip}
\tagline{Order of choices}Each row retains the data fixed above it. In (7) the same data must work for all $N$ in a subsequence.
\begin{center}
\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}p{.24\linewidth}p{.25\linewidth}p{.47\linewidth}@{}}
\hline
\textbf{Fixed data}&\textbf{Still variable}&\textbf{Reason the choice is possible}\\
\hline
\raggedright $E$, marked input $f$, one term per slot &
\raggedright Layout $n$ and state $u$ &
The expansion in (U) is finite. The relative square over $D$ tests this same $f$.\\[3pt]
\raggedright Source component $\nu_*$ &
\raggedright Layouts and states on this component &
Reverse Fatou gives $\limsup p_N>\kappa$ on a positive set. Impose the conull pair and relative square conditions there.\\[3pt]
\raggedright Target component and representative groups &
\raggedright Cosets and global labels for the comparisons &
Disintegrate the implication for $b\in E$ before fixing the pair. Two source draws can use one target. Fubini fixes the representative seeds.\\[3pt]
\raggedright Finite pieces, sections and small translations &
\raggedright Choice of piece in each slot &
Discard less than $\kappa/(8k)$ per slot. Use the finite list of centers and only $\delta\in V\cap\alpha(\Gamma)$, so all words and translates form a countable family.\\[3pt]
\raggedright Moduli, frequencies and one tuple of pieces and shifts &
\raggedright Rotation coordinate $z$ with Haar law &
The loss, including translated overlaps, is at most $\kappa/4$ for each layout. A finite choice retains a positive upper limit.\\[3pt]
\raggedright One $z$, the blocks and the action $\Phi$ &
\raggedright Time coordinates and witnesses in (V) &
Apply reverse Fatou again. Impose the countable layout and return conditions at $z$, then extend the strip permutations.\\
\hline
\end{tabular}
\end{center}
\subsection{From actual times to a rotation component}
Write $n$ for a layout and $g_j=n_j h_j$ for its displacement, taking $g_j=0$ at an anchor. Each $F_j$ has only finitely many terms, and all the corresponding lines lie in $L_E$.
In the marked expansion a nonzero coefficient of $l$ over $u$ requires
\[
             \int f(x(y))\overline{\chi_l^u(y)}\,d\eta_u(y)\ne0,
             \qquad \EE(f\mid D)=0 .
\]
Here $f=f_i$ is the marked input used in forming that expansion. A block at $u$ consists of all labels in $L_E(u)$ of one name $w(u,l)$. We use the commuting name transports $D_b$ for almost every $b\in E$ and $S_g$ for $g\in\Gamma$. Our convention is that $S_g$ transports labels from $u$ to $gu$, so pullback of functions uses $S_{-g}$. For the transport $\tau_g(u):L_E(u)\to L_E(gu)$ of \lref{label-match} this means
\[
 w(gu,\tau_g(u)l)=S_g w(u,l),\qquad \tau_{-g}(gu)=\tau_g(u)^{-1}.
\]
These identities hold on a single invariant conull set, since $\Gamma$ and the lists of labels are countable. We use additive notation for multiplication of lines modulo phase.

Expand the product in (U). By the triangle inequality and finiteness of the expansion we may retain one tuple of terms for which the upper limit of the average absolute integral is positive. Write these terms as $c_j(u)\chi_{l_j(u)}^u(y)$, with measurable labels on $\{c_j\ne0\}$. Let $\mathcal A(n,u)$ be the event
\[
 \prod_{j\in I}c_j(g_ju)\ne0,\qquad
 \sum_{j\in I}\tau_{-g_j}(g_ju)l_j(g_ju)=0\quad\text{in } L_E(u).
\]
The second condition can be tested by integrating the product of the pulled-back representatives against $\eta_u$. The modulus of this integral is one in the identity line and zero otherwise, since every nonidentity label is centered. Thus the event is measurable, and the absolute value of the chosen integral at $n$ is at most $\prod_j\|c_j\|_\infty$ times its $\nu$-probability. Consequently
\[
                \limsup_N\ \EE_{n\sim\rho_N}
                             \nu\{u:\mathcal A(n,u)\}>0 .
\]

Disintegrate $\nu=\int\nu_\omega\,d\lambda(\omega)$ into ergodic components of the \emph{whole} $\Gamma$-action. Here $\lambda$ denotes the component law. For
\[
 p_N(\omega)=\EE_{n\sim\rho_N}\nu_\omega\{u:\mathcal A(n,u)\}
\]
we have $0\le p_N\le1$, so $\int\limsup_N p_N\,d\lambda\ge\limsup_N\int p_N\,d\lambda>0$. For some $\kappa>0$ the set of components with $\limsup_N p_N>\kappa$ therefore has positive measure. We may impose any conull conditions obtained by disintegrating the original identities, in particular the pair and relative square conditions below. Fix such a component, of law $\nu_*$. Every displacement preserves $\nu_*$. Only the whole $\Gamma$-action is assumed ergodic on this component.
The relative square in \lref{rot:infinite} is formed on $X$ over $D$.
The marked function $f$ was fixed before choosing the component, so
the conull assertion for this square can be imposed at this stage.

Write $K$ for the Kronecker group of this component, $z=z(u)$ for the rotation coordinate, $\alpha:\Gamma\to K$ for the dense rotation homomorphism and $\nu_z$ for the conditional laws, so $\nu_*=\int_K\nu_z\,dz$. The compact groups used here are metrizable by separability of the underlying $L^2$ spaces. We use Haar probability on each compact group, and write $|Z|$ for the Haar measure of a set $Z$. Uniqueness of disintegration gives $g_*\nu_z=\nu_{z+\alpha(g)}$ for almost every $z$, simultaneously for $g\in\Gamma$.

\subsection{Comparing the groups on rotation fibers}
Use a fixed pair of distinct slots for the transitions defining $D_b$. Before restricting to $E$, the two cell parameters $u,v$ have law $\nu^2$, and $b$ is independent of each separately. The independence of $u$ and $v$ is used under the original law. Restriction to $E$ can destroy it. For almost every triple with $b\in E$, an isomorphism from $L_E(u)$ to $L_E(v)$ carries all names by $D_b$. Say that a unitary $D'$ \emph{implements} an isomorphism if some group isomorphism $\varphi$ satisfies $w(v,\varphi(l))=D'w(u,l)$ for every $l$. This condition prescribes the map on blocks and allows permutations of labels within a block.

Existence of such an isomorphism is a measurable test on the two enumerated groups and the prescribed unitary. Indeed form a tree of partial bijections respecting the names and preserving and reflecting all integer relations on the matched elements. Extend alternately to include the first unused source and target, repeating a completed finite bijection. Each step has finitely many choices by finite multiplicity of names at both ends. For a matching of $m$ elements, preservation and reflection of relations
mean equality of the kernels of two maps from $\Z^m$. Testing each
integer vector uses only the measurable group operations and equality
in the two enumerations. Arbitrarily deep nodes are equivalent to a branch by finite branching, giving a countable Borel test.

Consider the joint law before restriction to $E$. Fix a measurable
$E^\circ\subset E$ of full $B_E$-measure on which the $D_b$ are
commuting unitaries that commute with every $S_g$. The implication
\[
 b\in E\quad\Longrightarrow\quad b\in E^\circ\ \text{and }D_b
 \text{ implements an isomorphism from } L_E(u)\text{ to }L_E(v)
\]
holds almost surely for the triple $(u,v,b)$. Disintegrate this one
measurable assertion over the component indices. It has conditional
probability one for $\lambda\otimes\lambda$-almost every pair of
indices, even if the conditional law of $b$ is singular with respect to $B$. Given the component indices $(\omega,\omega')$ the two states have law $\nu_\omega\otimes\nu_{\omega'}$, since the unconditional pair has law $\nu^2$. If $p(\omega,\omega')$ is the conditional probability of $b\in E$, independence of $b$ from $u$ gives
\[
 \int p(\omega,\omega')\,d\lambda(\omega')=B(E)>0
 \qquad\text{for almost every }\omega.
\]
We chose our source index in this conull set. By Fubini we may choose a target component for which $p(\omega,\omega')>0$ and all the almost sure pair identities hold. Denote its conditional laws over its rotation by $\nu'_{z'}$.

The conditional distribution of $b$ given $(u,v)$ is invariant under their simultaneous action because $\Gamma$ fixes $b$. This kernel identity can first be imposed before selecting the two components, using countably many tests and all $g\in\Gamma$. Let $K'$ and $\alpha'$ be the target rotation data and put
\[
 H_0=\overline{\{(\alpha(g),\alpha'(g)):g\in\Gamma\}},
 \qquad Q=(K\times K')/H_0 .
\]
Every invariant of the product is measurable in the coset in $Q$. Indeed a tensor with one continuous-spectrum factor has atomless spectral measure by convolution on the dual of $\Gamma$. Such tensors span the orthogonal complement of the two rotation factors taken together. A character on $K\times K'$ is invariant exactly when it annihilates $H_0$. Fourier expansion on the rotations proves the assertion.

Apply this description to a determining family of tests of $b$. With $m_c$ the Haar translate on the coset $c$, the joint law at the chosen components has the form
\[
 dc\, B_c(db)\, m_c(dz,dz')\,\nu_z(du)\,\nu'_{z'}(dv).
\]
Here $dc$ is Haar measure on $Q$ and $B_c$ is a probability kernel. Each $m_c$ has Haar marginals because $H_0$ projects onto both factors. Call $(c,b)$ good if $b\in E^\circ$ and $D_b$ implements an
isomorphism for almost every pair under the last three factors of the
display. Disintegrating the preceding probability-one assertion over
$(c,b)$ shows that the good pairs have measure $p(\omega,\omega')>0$
under $dc\,B_c(db)$.

Fix a good pair. Given $(z,z')$ draw two independent states of law $\nu_z$ and one independent target of law $\nu'_{z'}$. Almost surely both source groups admit isomorphisms to the same target implemented by $D_b$. Composing one isomorphism with the inverse of the other gives an isomorphism preserving names. Integrating out $z'$ and the target, we obtain this conclusion for $\nu_z\otimes\nu_z$-almost every pair for Haar-almost every $z$. Interchanging source and target gives the analogous assertion over $K'$.

\subsection{Translations acting nearly trivially on selected names}
Represent the kernels $\nu_z$ by a measurable sampler $u(z,t)$ with a uniform seed $t\in[0,1]$. The preceding Borel test and Fubini give one seed $t_0$ such that $L_z=L_E(u(z,t_0))$ is isomorphic by preservation of names to $L_E(u)$ for $\nu_z$-almost every $u$, for almost every $z$. Choose the seed so the isolation and finite multiplicity properties also hold. Do likewise for $L'_{z'}$ on the target side. Write $\mathcal B_z$ for the set of distinct names in $L_z$. We need only the existence of the isomorphisms, so no measurable choice of them is required.

For each $g\in\Gamma$, $S_g$ implements an isomorphism from $L_z$ to $L_{z+\alpha(g)}$ almost everywhere. Indeed compose the identifications with actual states on both sides of $\tau_g(u)$ and use $g_*\nu_z=\nu_{z+\alpha(g)}$. For each good $(c,b)$ the same composition argument gives an isomorphism from $L_z$ to $L'_{z'}$ implemented by $D_b$ for $m_c$-almost every $(z,z')$, since the marginals of $m_c$ are Haar.

\Needspace{5\baselineskip}
\begin{lemma}[Small displacements]\label{rot:small}
For each strong identity neighborhood $\mathcal V$ in the unitary group of $H$, there is an open neighborhood $V$ of zero in $K$ and, for each $\delta\in V\cap\alpha(\Gamma)$, a unitary $R_\delta\in\mathcal V$ implementing an isomorphism from $L_z$ to $L_{z+\delta}$ for almost every $z$. These unitaries may be taken to commute with one another and all $S_g$, with $R_0=1$.
\end{lemma}
\begin{proof}
The unitary group of a separable Hilbert space in the strong topology is a second countable topological group. Cover it by countably many open sets $O$ with $O^{-1}O\subset\mathcal V$. For one $O$ the good pairs with $D_b\in O$ have positive joint mass. Let $C\subset Q$ be the set of cosets where this event has positive $B_c$-probability. The map $h\mapsto(h,0)+H_0$ from $K$ to $Q$ is surjective because $H_0$ projects onto $K'$. It sends Haar probability to Haar probability, so the preimage $A$ of $C$ has positive measure.

For $h_1',h_2'\in A$ choose corresponding good $b_1,b_2$ with $D_{b_1},D_{b_2}\in O$. For Haar-almost every $(z,z')$ in $H_0$, the two isomorphisms from $L_{z+h_a'}$ to $L'_{z'}$ are implemented by $D_{b_a}$, $a=1,2$. Hence the unitary
\[
            R_{h_2'-h_1'}=D_{b_2}^{-1}D_{b_1}
\]
implements the asserted isomorphism after translating the source coordinate. Translation continuity of $1_A$ in $L^1$ gives $|A\cap(A-\delta)|>0$ on some neighborhood $V$ of zero. Fix one representation of each required $\delta$ as $h_2'-h_1'$ and take $R_0=1$. Commutation follows from the choice of good pairs. There are only countably many required displacements, so one can intersect all the associated conull sets and their $\alpha(\Gamma)$-translates.
\end{proof}

\subsection{Finitely many choices of initial names}
On the coefficient support for each slot, $w(u,l_j(u))$ belongs to the countable list $\mathcal B_z$. Cover this support up to a null set by countably many measurable pieces, each with the following data.
\begin{itemize}
\item A measurable set $Z\subset K$, a section $b(z)\in\mathcal B_z$ on $Z$, a vector $b_*$ and $\eta>0$. On the piece the actual name is $b(z)$.
\item On $Z$, $\|b(z)-b_*\|<\eta/20$ and every other distinct name at $z$ is at distance at least $\eta$ from $b(z)$.
\item For the marked slot there is $c>0$ with
\[
 A(z,b(z))\ge c,\qquad
 A(z,b)=\int\max_{l:w(u,l)=b}
       \left|\int f(x(y))\overline{\chi_l^u(y)}\,d\eta_u(y)\right|d\nu_z(u).
\]
\end{itemize}
Take the maximum to be zero on an empty fiber. All the conditions are measurable by enumeration of the countable lists. Use the isolation at each name, rational thresholds and a countable dense list of centers in $H$. For the marked slot, on a prescribed section the event of a nonzero actual coefficient has zero conditional mass wherever $A(z,b(z))=0$. Thus positive rational thresholds $c$ suffice. Disjointify each resulting cover in the $u$ variable and keep finitely many pieces per slot, missing less than $\kappa/(8k)$ of the coefficient support in $\nu_*$-measure. The rotation sets $Z$ may overlap.

Use \lref{rot:small} with $\mathcal V$ imposing $\|(R-1)b_*\|<\eta/20$ for the finitely many centers. The same bound holds for $R^{-1}$. Thus if $\delta\in V\cap\alpha(\Gamma)$ and both $z,z+\delta$ lie in a single $Z$, then
\[
                      R_\delta b(z)=b(z+\delta)
\]
almost everywhere on the overlap. The distance between the two names at $z+\delta$ is at most
\[
 \|b(z)-b_*\|+\|(R_\delta-1)b_*\|+\|b_*-b(z+\delta)\|<3\eta/20.
\]
Isolation implies equality.

For $g\in\Gamma$ with $\alpha(g)\in V$ set
\[
                          W_g=S_g R_{\alpha(g)}^{-1}.
\]
This implements an automorphism of $L_z$ almost everywhere, by first shifting back by $\alpha(g)$ and then applying $S_g$. Call such a $g$ eligible. The $W_g$ commute, but the choices of $R_\delta$ need not be additive.

\Needspace{5\baselineskip}
\begin{lemma}[Local additivity on selected orbits]\label{rot:add}
For almost every $z$, consider any selected name $b(z+\alpha(h))$ defined at a translate, $h\in\Gamma$. On the orbit of $S_{-h}b(z+\alpha(h))$ under the group generated by the eligible $W$'s, one has $W_gW_{g'}=W_{g+g'}$ whenever $g,g',g+g'$ are eligible.
\end{lemma}
\begin{proof}
Cancel the $S$ factors in $W_gW_{g'}W_{g+g'}^{-1}$ to obtain a product $R$ of three small factors $R_\delta^{\pm1}$. Telescoping and unitarity give $\|(R-1)b_*\|<3\eta/20$ for each selected center. Thus $\|(R-1)b(z)\|<5\eta/20$ wherever the section is defined. Since $R$ permutes names at that coordinate, it fixes $b(z)$. Apply this conclusion at $z+\alpha(h)$, then commute $R$ past $S_{-h}$ and the eligible $W$'s. All the elements, words and translates used here belong to countable families.
\end{proof}

\subsection{The marked orbit on returns}
\Needspace{5\baselineskip}
\begin{lemma}[Infinitely many marked returns]\label{rot:infinite}
For each selected marked piece, for almost every $z\in Z$, every neighborhood $V'\subset V$ of zero and every integer $q\ge1$, the set
\[
        \{W_{rh_i}^{-1} b(z):\ r\in q\Z,\ \alpha(rh_i)\in V'\}
\]
is infinite.
\end{lemma}
\begin{proof}
It suffices to use a countable neighborhood basis and the positive integers $q$. For a parameter $u$ and label $l$ write
\[
 a_r(u,l)=\left|\int f(U_i^r x(y))\overline{\chi_l^u(y)}\,d\eta_u(y)\right|.
\]
For almost every $u$ and every label $l$ in its list we have
\[
 \lim_{N\to\infty}\frac1N\sum_{r=0}^{N-1}a_r(u,l)=0.
\]
Indeed, $U_i$ is ergodic on $X$ and relatively weakly mixing over $D$,
so $U_i\times U_i$ is ergodic on the relative square.
The integral of $f\otimes\bar f$ there is
$\|\EE(f\mid D)\|_2^2=0$. By Birkhoff's theorem,
\[
 H_N(x,x')=\frac1N\sum_{r=0}^{N-1}f(U_i^r x)\overline{f(U_i^r x')}
 \longrightarrow0
 \qquad\mu_d^{\otimes2}\text{-almost everywhere}
\]
for almost every $d\in D$. Under $\nu$, the parameter $d=d(u)$
determined by $u$ has the original factor distribution, since the
$X$-marginal is $\mu$. The conull condition just obtained thus holds
on the chosen component. For such $u$ we have
\[
 \sup_{l\in L_E(u)}\frac1N\sum_{r=0}^{N-1}a_r(u,l)^2
 \le \int |H_N|\,d\mu_{d(u)}^{\otimes2}\longrightarrow0.
\]
To see the bound, integrate $H_N(x(y),x(y'))$ against
$\overline{\chi_l^u(y)}\chi_l^u(y')$ under $\eta_u^{\otimes2}$
and use unimodularity. The limit follows by bounded convergence.
Cauchy--Schwarz now gives the assertion.

Suppose for fixed $q,V'$ the set of names in the lemma is finite on a positive Haar subset $Z'\subset Z$. Finiteness is measurable by countability of the return times. For $z(u)\in Z'$ let $J(u)$ be the set of all labels with one of these names, and put $J(u)=\varnothing$ elsewhere. This is a measurable family of finite sets by finite multiplicity, without any uniform bound on cardinality.

For $r\in q\Z$ with $\delta_r=\alpha(rh_i)\in V'$ and $z,z+\delta_r\in Z'$, the pulled-back block has name
\[
 S_{-rh_i}b(z+\alpha(rh_i))=W_{rh_i}^{-1}b(z).
\]
Consequently
\[
 I_r:=\int_{Z'\cap(Z'-\delta_r)} A(z+\delta_r,b(z+\delta_r))\,dz
 \ \le\ \int \max_{l\in J(u)} a_r(u,l)\,d\nu_*(u).
\]
Indeed $T^{rh_i}$ carries the conditional law over $z$ to that over $z+\delta_r$ and carries $\eta_u$ to $\eta_{(rh_i)u}$. Pulling a representative back changes its phase only relative to the corresponding representative at $u$. Its absolute coefficient is then $a_r(u,l)$ for a label in $J(u)$. Take $I_r=0$ at all other times. At each typical $u$ the Ces\`aro mean of the maximum tends to zero by finiteness of $J(u)$. Since the maximum is bounded by $\|f\|_\infty$, the Ces\`aro mean of $I_r$ also tends to zero.

On the other hand, for all multiples of $q$ with $\delta_r$ sufficiently near zero we have $I_r\ge c|Z'|/2$ by translation continuity and the lower bound on $A$. These multiples have positive lower density. Indeed the orbit of $\alpha(qh_i)$ is dense in its compact subgroup closure, so finitely many translates of any relative identity neighborhood by orbit points cover that subgroup. This gives bounded gaps between returns, a contradiction.
\end{proof}

\subsection{Choosing one rotation coordinate}
For each moving slot $j$ choose $q_j\ge1$, $\theta_j\in\R^{a_j}$ with $1,\theta_{j,1},\ldots,\theta_{j,a_j}$ rationally independent, and $0<\varepsilon_j<1/4$ such that
\[
 r=q_j m,\qquad
 \|m\theta_j-t\|_\infty<\varepsilon_j,\quad t\in\Z^{a_j}
 \quad\Longrightarrow\quad \alpha(r h_j)\in V .
\]
Take a projection $\pi$ given by finitely many characters of $K$ such that the preimage of a neighborhood of zero lies in $V$. The closed subgroup generated by $\pi(\alpha(h_j))$ is a torus times a finite group. Choose $q_j$ killing the component group. The image of multiplication by $q_j$ is the identity component, so $q_j\pi(\alpha(h_j))$ generates a dense cyclic subgroup there. Its torus coordinates lift to a vector $\theta_j$ with the claimed rational independence. In those coordinates a sufficiently small open cube of radius $\varepsilon_j$ gives the displayed implication. Conversely, for $r\in q_j\Z$, any sufficiently small $\alpha(rh_j)$ projects inside this cube, so the strip contains all such returns. If $a_j=0$ the inequality on the empty vector is vacuous.

By translation continuity choose a neighborhood $V_0\subset V$ of zero such that
\[
 \sum_{\text{selected pieces}} |Z\mathbin{\triangle}(Z-\delta)|<\kappa/(8k)
 \qquad(\delta\in V_0).
\]
Shrink $V_0$ so the preceding converse holds in every slot. For each residue class modulo $q_j$ the closure of its rotation points $\alpha(n_jh_j)$ is compact. Cover it by finitely many translates of $V_0$ centered at points $\alpha(d_jh_j)$ of that same residue class. Fix an assignment of each integer $n_j$ to the first covering set containing its rotation point. Thus its shift $d_j$ belongs to a fixed finite set, $n_j-d_j\in q_j\Z$, and $\delta_j=\alpha((n_j-d_j)h_j)\in V_0$. The strip condition holds with $m_j=(n_j-d_j)/q_j$. At an anchor use $d_j=0$ and the conventions $d_jh_j=0$ and $\delta_j=0$.

For each layout restrict $\mathcal A(n,u)$ to $g_ju$ lying in a selected piece in every slot. Invariance of $\nu_*$ bounds the loss by $\kappa/8$. Require also that $z+\alpha(d_jh_j)$ belong to the same piece's rotation set $Z$ as $z+\alpha(g_j)$. In slot $j$ the loss is bounded by the sum of the symmetric differences above for $\delta_j$, since $z+\alpha(d_jh_j)$ is Haar. The total loss is at most $\kappa/4$, uniformly in $n$.

There are only finitely many tuples of pieces and shifts. At least one such tuple leaves an event $\mathcal A'(n,u)$ with positive upper limit of its averaged probability. Set $\mathcal A'(n,u)$ empty when the assigned shifts differ from the chosen ones. With $p_N(z)=\EE_{n\sim\rho_N}\nu_z\{u:\mathcal A'(n,u)\}$ we have
\[
 \int_K\limsup_N p_N(z)\,dz\ \ge\ \limsup_N\int_K p_N(z)\,dz>0.
\]
Choose $z$ with positive conditional upper limit in the common
conull set for the representative groups, the fixed sections, the
countably many chosen displacements and words, and
\lref{rot:infinite}, including all $\alpha(\Gamma)$-translates
of these conditions. This includes the almost sure assertions under $\nu_z$ for every layout at once since the layouts form a countable set.

Write $b_j$ for the chosen sections. Set $b_j^0=S_{-d_jh_j}b_j(z+\alpha(d_jh_j))$, using $b_j(z)$ at the anchor. These names are defined since the retained event has positive conditional probability for at least one layout. On this event the name of the pulled-back label in each moving slot is
\[
              S_{-g_j}b_j(z+\alpha(g_j))
                  =W_{(n_j-d_j)h_j}^{-1} b_j^0 .
\]
Indeed $R_{\delta_j}$ sends the section at $z+\alpha(d_jh_j)$ to the same section at $z+\alpha(g_j)$, and commutes with $S_{-g_j}$. By \lref{rot:infinite} at the translated point $z+\alpha(d_ih_i)$, infinitely many distinct marked names arise when the return times range over multiples of $q_i$ sufficiently close to zero in the rotation. Applying $S_{-d_i h_i}$ preserves this distinction.

\subsection{Extending the return permutations to lattices}
At the fixed $z$, let $P$ be the group of permutations of
$\mathcal B_z$ generated by all $W_{q_j m h_j}^{-1}$ with $j$
moving and $(m,t)$ in its strip. Set
$\mathcal B^*=\bigcup_{j\in I}P b_j^0$, including the anchor when present. Every such permutation is induced by an automorphism of $L_z$. Restrict to the subgroup generated by all blocks in $\mathcal B^*$. Each block is a finite nonempty set of labels, and the blocks are disjoint.

For slot $j$ write $\Lambda_j=\Z^{1+a_j}$. On the strip
\[
            (m,t)\in\Lambda_j,\qquad
            \|m\theta_j-t\|_\infty<\varepsilon_j
\]
send $(m,t)$ to $W_{q_j m h_j}^{-1}$ acting on $\mathcal B^*$. By \lref{rot:add} this is additive whenever both arguments and their sum are in the strip. All the images for all slots belong to a single abelian permutation group.

If $a_j=0$ the map is already global. Otherwise $(m,t)\mapsto m\theta_j-t$ identifies $\Lambda_j$ with a dense subgroup of $\R^{a_j}$ by rational independence. The following elementary extension argument applies to that subgroup.

\Needspace{5\baselineskip}
\begin{lemma}[Extension from an open cube]\label{rot:cube}
Let $G$ be a dense subgroup of $\R^a$, let $C=(-\varepsilon,\varepsilon)^a$ and let $P$ be an abelian group. A map $F:G\cap C\to P$ satisfying $F(x+y)=F(x)+F(y)$ whenever $x,y,x+y\in G\cap C$ extends uniquely to a homomorphism $G\to P$.
\end{lemma}
\begin{proof}
By subdivision and density join zero to any point of $G$ by a path with vertices in $G$ and steps of sup norm below $\varepsilon/10$. Add the local values of the steps. To check path independence, note that $F(0)=0$ and $F(-x)=-F(x)$. On any closed path based at zero, contract the vertices linearly to zero in finitely many layers with radial steps below $\varepsilon/10$. Approximate the intermediate vertices within $\varepsilon/100$ by subgroup points, keeping the initial loop, the base point and the final constant loop exact. All edges and diagonals of the resulting grid have length below $\varepsilon$. Local additivity gives zero total around each oriented triangle, hence around the initial loop by cancellation. Concatenation with a translated path gives additivity. For an endpoint in $C$ use a subdivided segment approximated with all partial sums inside $C$ to recover the original value. Every extension must give the same path sums.
\end{proof}

Applying \lref{rot:cube} in the positive dimensions, the extensions combine to an action $\Phi$ of $\Lambda=\bigoplus_{j\ {\rm moving}}\Lambda_j$ on $\mathcal B^*$. Each basis permutation is a finite word in the allowed permutations, so it lifts to a genuine automorphism of the indicated label subgroup. No commutation on individual labels has been used. The image on $\mathcal B^*$ is exactly the restriction of $P$,
since it contains the strip generators and every extended value is
a word in them. Hence there are at most $k$ orbits. The $\Lambda_i$-orbit of the marked $b_i^0$ is infinite by the marked return argument.

\subsection{The resulting finite-block condition}
Denote by $B_b$ the block in the representative group $L_z$ with name $b$. For each layout with positive conditional probability of the retained event, the label relation in an actual fiber over $z$ transfers to this group by a name-preserving isomorphism. Such layouts therefore satisfy, for every moving slot,
\[
 \begin{gathered}
   n_j=d_j+q_jm_j,\qquad v_j=(m_j,t_j)\in\Lambda_j,\qquad
   \|m_j\theta_j-t_j\|_\infty<\varepsilon_j,\\[2pt]
   \sum_{j\in I} l_j=0,\qquad
   l_j\in B_{\Phi(v_j)b_j^0}.
 \end{gathered}                                                     \tag{V}
\]
In the last line put $v_j=0$ for an anchor. We use the natural inclusions $\Lambda_j\subset\Lambda$. The symbols $l_j$ here denote labels in the fixed group.

Let $\mathcal R_*$ be the set of layouts satisfying (V) for some labels in the displayed blocks. The representative group, block permutations, shifts and frequencies are all fixed. The transfer of the label relation above gives $\nu_z\{u:\mathcal A'(n,u)\}\le 1_{\mathcal R_*}(n)$ for each layout. Hence
\[
 \limsup_N \rho_N(\mathcal R_*)\ \ge\ \limsup_N p_N(z)>0.
\]
Only the witnesses $l_j$ and the time coordinates in (V) need vary with $n$. The two uses of returns are distinct. Infinitude of the marked orbit uses all sufficiently small returns in the marked summand, even those never sampled. Positive upper probability follows from the mass of $\mathcal A'$ at the single chosen $z$ with its fixed pieces and shifts.

\tagline{Conclusion of the proof of \tref{obstruction}}
Take $L$ to be the subgroup generated by the blocks $B_b$ for $b\in\mathcal B^*$. Use $B_{b_j^0}$ as the initial block in each moving slot in \tref{separation}. For $F_0$ take the anchor's entire initial block if present, and $\{0\}$ otherwise. Since $\varepsilon_j<1/4$, $t_j$ in (V) is the rounded vector in (6). Discarding the strip inequalities can only enlarge the event. Thus (V) implies the event in (7), with the required infinite orbit. Pulling back from the retained slots and undoing the truncation preserves positive upper probability.\hfill$\square$

\section{Weighted averages and nonergodic systems}\label{applications}
\subsection{From component spectra to the whole system}\label{componentsection}
We now allow nonergodic maps on a standard probability space. Write $\mu=\int\mu_t\,d\omega(t)$ for the ergodic decomposition of the \emph{joint} action. We impose the following condition on the original system.
\begin{quote}\small
\noindent\textbf{Component hypothesis.} For $\omega$-almost every $t$ and every $j$, the $U_j$-invariant field on $(X,\mu_t)$ is generated modulo null sets by a finite partition.
\end{quote}
The sizes may vary with $t$ and $j$. The condition holds when the maps are individually ergodic and when they have the same invariant field, in particular for a single map repeated in all slots.

Write $\inv_j=\inv(U_j)$ and let $P_j$ be the orthogonal projection onto the closed span of the eigenfunctions of $U_j$ on $(X,\mu)$. Here the eigenvalues are \emph{constants} on the whole space. This span is the $L^2$ space of a factor. Indeed, the bounded eigenfunctions span a unital algebra stable under conjugation, and truncating an eigenfunction in modulus preserves its eigenvalue. In particular $P_j$ is contractive on $L^\infty$. Denote the corresponding projection on $(X,\mu_t)$ by $P_{j,t}$.

\Needspace{11\baselineskip}
\begin{proposition}[Global pure point projections]\label{components}
Under the component hypothesis and \ac, for every bounded tuple,
\[
 \sup_{|\lambda|\le\rho_N}
 \big\|A_\lambda(f_1,\ldots,f_s)-A_\lambda(P_1 f_1,\ldots,P_s f_s)\big\|_2
 \longrightarrow0 .
\]
For $|\lambda_N|\le C\rho_N$ the convergence equivalence in \tref{weighted} holds with the frequencies restricted to tuples realized by bounded eigenfunctions with nonzero product in $L^2(\mu)$. Under (1) one has
\[
              A_N(f_1,\ldots,f_s)\longrightarrow
                \prod_j\EE(f_j\mid\inv_j)\quad\text{in }L^2.           \tag{13}
\]
\end{proposition}

\begin{proof}
We first prove the estimate with the component projections. A second argument is needed because the eigenvalues of a fixed input on the components may vary continuously with $t$.

\emph{Return maps on a component.}
Fix a component satisfying the hypothesis. The join of the finitely many individual invariant fields is finite and is preserved by every map, by commutation. Discard null atoms. All the resulting permutations of atoms can be read on one invariant conull set by removing the translates of the exceptional sets under the countable action.

Fix a positive atom $C$ of this join. Let $q_j$ be the length of its cycle under $U_j$. The union of the cycle is an atom of the individual invariant field, since each invariant event is a union of cycles modulo null sets. If a subset of $C$ is invariant under $U_j^{q_j}$, its translates around the cycle form an invariant subset of that union. Hence $U_j^{q_j}$ is ergodic on $C$ with normalized measure. These return maps commute.

\emph{Conditioning the times.}
Put $Q=\operatorname{diag}(q_1,\ldots,q_s)$. Pass from any subsequence to one on which the masses $p_{N,a}=\rho_N(a+Q\Z^s)$ converge for all residue representatives $0\le a_j<q_j$. If $p_{N,a}\to0$, the contribution of this class has norm at most $p_{N,a}\prod_j\|f_j\|_\infty$. Otherwise the divided laws and weights
\[
       \rho_{N,a}(m)=\frac{\rho_N(a+Qm)}{p_{N,a}},
       \qquad \lambda_{N,a}(m)=\frac{\lambda(a+Qm)}{p_{N,a}}
\]
satisfy $|\lambda_{N,a}|\le\rho_{N,a}$ for all sufficiently large $N$.

To check \ac\ for $\rho_{N,a}$, take a homomorphism $\psi$ on the divided lattice. Choose roots in each circle to obtain $\widetilde\psi$ with $\widetilde\psi(Qm)=\psi(m)$. Write $H$ and $K$ for their respective image closures. The group $K$ is a finite union of cosets of $H$. Along a subsequence on which $\psi_*\rho_{N,a}$ converges, take a further limit of $\widetilde\psi_*\rho_N$. The translate of the first limit by $\widetilde\psi(a)$ is dominated by a fixed multiple of the second, since $p_{N,a}$ is bounded below. The latter is absolutely continuous with respect to Haar probability on $K$. Translating back and using $m_K|_H=m_H/[K:H]$ proves the claim.

Suppose $P_{i,t}f_i=0$. Each eigenfunction of the return map $U_i^{q_i}$ on $C$ extends by zero to an eigenfunction of that power on the component. Its first $q_i$ translates span a finite-dimensional $U_i$-invariant space. It follows that $(U_i^{a_i}f_i)|_C$ is orthogonal to every return-map eigenfunction. Apply \tref{weighted} on $C$ to the return maps, the inputs $(U_j^{a_j}f_j)|_C$ and the divided weights. This gives vanishing uniformly over the weights on every class of positive limiting mass. Reassembling the residue classes and atoms and using the subsequence criterion gives vanishing on the component. Telescoping in the inputs proves the local estimate with the $P_{j,t}$.

\emph{Passing to global projections.}
Only common invariance of the component laws and the local estimate are needed from now on. By telescoping, it suffices to prove uniform vanishing when $P_i f_i=0$ for one $i$. If it failed, we could choose a subsequence and scalar weights $|\lambda_N|\le\rho_N$ for which the norms are bounded below by a positive constant. We work along that subsequence.

Consider the relatively independent product over the joint invariant field,
\[
     \nu=\int\mu_t^{\otimes s}\,d\omega(t),\qquad
     F(x_1,\ldots,x_s)=\prod_j f_j(x_j).
\]
Let $V_j$ act by $U_j$ on coordinate $j$ alone. These commuting maps preserve $\nu$. The joint spectral measure $\sigma$ of $F$ for the $V_j$ is atomless. Indeed, for every $\alpha\in\T$,
\[
 \left\|\frac1H\sum_{r=1}^H e(-r\alpha)V_i^r F\right\|_{L^2(\nu)}
 \le \prod_{j\ne i}\|f_j\|_\infty
       \left\|\frac1H\sum_{r=1}^H e(-r\alpha)U_i^r f_i\right\|_{L^2(\mu)}
 \longrightarrow0 .
\]
The inequality uses the $i$th marginal of $\nu$, and the limit follows from the mean ergodic theorem and $P_i f_i=0$. Thus even the $i$th marginal of $\sigma$ has no atoms. By \lref{diffuse},
\[
 G_N=\sum_n\lambda_N(n)V_1^{n_1}\cdots V_s^{n_s}F,\qquad
 \|G_N\|_{L^2(\nu)}^2=\int|\widehat\lambda_N|^2\,d\sigma\longrightarrow0 .
\]
Pass to a further subsequence on which these squared norms are summable. By Tonelli, $\|G_N\|_{L^2(\mu_t^{\otimes s})}\to0$ for almost every $t$ along this single subsequence.

Fix such a component. Let $E_{j,t,\theta}$ denote projection onto the $e(\theta)$ eigenspace of $U_j$ there. Projecting $G_N$ onto the tensor product of any chosen eigenspaces gives
\[
 |\widehat\lambda_N(\theta_1,\ldots,\theta_s)|
       \prod_j\|E_{j,t,\theta_j}f_j\|_{L^2(\mu_t)}
 \le \|G_N\|_{L^2(\mu_t^{\otimes s})}.
\]
Thus every tuple of local spectral atoms of the inputs gives cancellation on the same subsequence. This extracts scalar information from the product space without restricting an $L^2$ limit to the diagonal.

Return to $(X,\mu_t)$. Approximate each $P_{j,t}f_j$ by finite sums of its own eigenprojections. Every summand is bounded by $\|f_j\|_\infty$ by twisted ergodic averaging. For each fixed finite expansion every term tends to zero in $L^2(\mu_t)$ by the preceding scalar estimate. The approximations can be made successively. Replacing one input costs at most its $L^2$ error times the product of the current sup norms of the other inputs, since $\|\lambda_N\|_1\le1$. Choose the next tolerance after fixing the preceding sums. No uniform sup bound on the partial sums is required.

The local estimate now gives vanishing for the original tuple. Its squared norms on the components are measurable and bounded by $\prod_j\|f_j\|_\infty^2$. Integrating contradicts the lower bound on the global norms. This proves uniformity and requires no measurable choice of component eigenfunctions, partitions or periods.

Finally, take bounded eigenfunctions $g_j$ of frequencies $\theta_j$ and write $g=\prod_j g_j$. Then $A_{\lambda_N}(g_1,\ldots,g_s)=\widehat\lambda_N(\theta)g$. If $g\ne0$ in $L^2$, testing against $g$ gives necessity of the corresponding Fourier test. Zero products give no condition. The uniform estimate and successive finite approximation give sufficiency as in \tref{weighted}. Under (1) only the zero frequency in every slot contributes. This gives (13).
\end{proof}

\tagline{Why a separate component proof is needed}
The component hypothesis need not pass to the diagonal Cartesian square. Give $\{0,1\}\times\T$ the product of the fair two-point law and Haar probability. For irrational $\alpha$ put
\[
 U_1(b,x)=(b,x+\alpha),\qquad U_2(b,x)=(b,x+(2+b)\alpha).
\]
Both maps are ergodic on each of the two joint components. On the block of the square with labels $(0,1)$, of measure $1/4$, the two diagonal maps translate $\T^2$ by $(\alpha,\alpha)$ and $(2\alpha,3\alpha)$. These vectors generate $(\alpha,0)$ and $(0,\alpha)$, so the block is one joint ergodic component. Yet the first map fixes $x-y$, which has Haar distribution. Its invariant field cannot be generated by a finite partition there. In the original system both spectra are pure point, so the weighted replacement holds identically. The example separates the hypotheses.

\subsection{Sharp weighted control and the individual spectra}

The following implication is also useful when the unweighted convergence is known by other methods. Compare the use of the Cartesian square in the proof of \cite[Proposition~2.18]{FK} for polynomial multicorrelations. Here the hypothesis is stated directly on the square and the sampling laws are arbitrary.
\Needspace{7\baselineskip}
\begin{proposition}[Weighted cancellation]\label{sharp}
Fix commuting maps and probability laws $\rho_N$. If (13) holds for all bounded inputs on the Cartesian square with maps $U_j\times U_j$, then (3) holds on the original system with the individual $P_j$. Whenever this version of (3) holds, a single input of zero $U^2(U_j)$ seminorm suffices for uniform weighted vanishing.

Suppose also that (1) holds. Write $E_{j,t}$ for the orthogonal projection onto eigenvalue $e(t)$ of $U_j$, allowing a zero eigenspace. For a fixed bounded tuple, under the individual version of (3),
\[
 \lim_N\sup_{|\lambda|\le\rho_N}\|A_\lambda(f_1,\ldots,f_s)\|_2=0
 \quad\Longleftrightarrow\quad
 \prod_j E_{j,t_j}f_j=0\ \text{a.e. for every } t\in\T^s.             \tag{14}
\]
\end{proposition}
\begin{proof}
Set $x_n=\prod_j U_j^{n_j}f_j$. For any unit vector $h\in L^2$ and $|\lambda|\le\rho_N$,
\[
 \left|\left\langle\sum_n\lambda(n)x_n,h\right\rangle\right|^2
 \le\sum_n\rho_N(n)|\langle x_n,h\rangle|^2
 \le\left\|\sum_n\rho_N(n)x_n\otimes\bar x_n\right\|_2 .
\]
The second inequality tests against $h\otimes\bar h$. Under the square hypothesis the tensor average converges to the product of the individual invariant projections of $f_j\otimes\bar f_j$. For one slot, writing $U=U_j$ and $f=f_j$, the squared norm of that projection is
\[
 \lim_{H\to\infty}\frac1H\sum_{r=1}^H\left|\int U^r f\,\bar f\,d\mu\right|^2
   =\sum_{t\in\T}\|E_{j,t} f\|_2^4
   \ \le\ \|f\|_{U^2(U)}^4 .                                          \tag{15}
\]
The equality follows by averaging the two spectral variables, which retains the diagonal. The inequality replaces each absolute integral by the $L^2$ norm of the corresponding conditional expectation on $\inv(U)$ and uses the Host--Kra recursion. Thus $P_j f_j=0$ annihilates the tensor limit. Take the supremum over $h$ and telescope to prove (3). Independently, (15) implies $P_j f_j=0$ whenever the indicated seminorm vanishes.

To prove (14), approximate each $P_j f_j$ by finite sums of its own eigenprojections. Each summand is bounded by $\|f_j\|_\infty$ by twisted ergodic averaging. Successive approximation in $L^2$ suffices as in \tref{weighted}. If all the products vanish, every finite expansion vanishes. Conversely take $\lambda(n)=e(-t\cdot n)\rho_N(n)$. By (1), (3) and the same approximation, including each prescribed eigenprojection in the finite sums, the output tends to exactly $\prod_j E_{j,t_j}f_j$. This proves necessity.
\end{proof}

\tagline{Two distinctions}
Order one fails for arbitrary weights. Take a nonconstant character $f$ of an irrational rotation, with eigenvalue $e(t)$, and put constants in the other slots. The weight $e(-t n_j)$ restores $f$ at every time. In a nonergodic system $P_j f_j=0$ can hold even when the order-two seminorm is positive. On $\T^2$ with Haar measure let $U(x,y)=(x,y+x)$ and $f=e(y)$. The iterates are pairwise orthogonal, yet $U^r f\,\bar f=e(rx)$ is invariant for every $r$, giving $\|f\|_{U^2(U)}=1$.

Whenever the individual version of (3) holds, $P_j f_j=0$ still gives uniform vanishing after bounded changes to integer times. Partition by the finitely many correction tuples. Apply the estimate for each fixed tuple of translated inputs, inserting the class indicator in the weight and summing the finitely many bounds. Weights at repeated time tuples can be averaged over their occurrences.

\subsection{Compact perturbations and independent products}\label{perturb}
The component hypothesis in \pref{components} need not hold when an individual invariant field is infinite. The next construction allows this possibility.

\Needspace{7\baselineskip}
\begin{proposition}[Products with compact perturbations]\label{compactprod}
Assume (1). On each member of a finite or countable independent product, suppose every map is either the identity or has the form $U_j=S_j R_j$, where $S_j$ and $R_j$ are invertible probability-preserving maps, the $S_j$ in that member commute and are individually ergodic, $R_j$ commutes with $S_j$, and $R_j$ has pure point spectrum. Suppose the resulting componentwise maps $U_j$ commute. Then (13) holds on the product.
\end{proposition}
\begin{proof}
Work first on one member, pulling the identity inputs outside the average. For the remaining indices, (1) holds on projecting the law. Write $E^S_{j,t}$ for the projection onto the $e(t)$ eigenspace of $S_j$. By \tref{weighted} for the $S_j$, followed by finite eigenfunction approximation and (1), we have
\[
 \sum_n \rho_N(n)e(\xi\cdot n)\prod_j S_j^{n_j} f_j
 \ \longrightarrow\ \prod_j E^S_{j,-\xi_j}f_j .
\]
For $R_j f_j=e(\xi_j) f_j$, the projection on the right equals $\EE(f_j\mid\inv(U_j))$ by commutation and the mean ergodic theorem. Bounded eigenfunctions of $R_j$ span densely by truncation in modulus.

On the product, reduce to bounded cylinder tensors, and then on each active coordinate to bounded $R_j$-eigenfunctions. Split such an input into its $S_j$ pure point part and its orthogonal complement. Both pieces retain the $R_j$ eigenvalue, since $R_j$ commutes with the spectral projections of $S_j$.

If some active piece has continuous $S_j$ spectrum, fix the points in the other product members. Their contribution is a bounded scalar weight depending on $n$. Pull the fixed identity inputs in the chosen member outside the average and absorb its perturbation phases into the weight. On projection to the active time coordinates the resulting complex measure is dominated by a constant times the projected law. Estimate (3) for the underlying ergodic maps therefore gives decay in the chosen member uniformly in the other points. Here the pure point projections of the underlying ergodic maps agree, and the marked piece projects to zero. Integrate the squared norm. On the $R_j$-eigenspace of eigenvalue $e(\xi_j)$, the map $U_j$ acts as $e(\xi_j)S_j$. The marked spectral measure is therefore translated and remains atomless. Its convolution with the spectral measures from the other members has no atoms either, so the target in (13) vanishes.

In the remaining terms approximate the pure point pieces by their individual $S_j$ eigenprojections. These are simultaneous eigenfunctions of $S_j$ and $R_j$. Each full tensor is now an eigenfunction for its own $U_j$ and (1) retains exactly its invariant contribution, including cancellation of phases between members. All approximations are successive in $L^2$ with the other inputs bounded. This proves the result by density.
\end{proof}

\subsection{Distal inputs without individual ergodicity}
The proof uses only (1) and the structure of compact extensions. It is independent of \tref{obstruction}. We lift equality of two joinings along the individual distal towers, keeping the invariant coordinates of different maps coupled. Compare the quasi-disjointness argument of \cite{M}.

\Needspace{7\baselineskip}
\begin{proposition}[Distal inputs]\label{distalcase}

Let $U_1,\ldots,U_s$ be commuting invertible maps preserving a standard probability space. Write $\mathcal I_j$ for the invariant field of $U_j$, and $D_j$ for its maximal measure-distal factor over $\mathcal I_j$. Under (1) we have
\[
 \EE_{n\sim\rho_N}\prod_{j=1}^s f_j(U_j^{n_j}x)
     \longrightarrow \prod_{j=1}^s \EE(f_j\mid\mathcal I_j)(x)
           \quad\text{in }L^2(\mu)
\]
whenever each bounded $f_j$ belongs to its own $D_j$. The maps may repeat, and the factors need not coincide. In particular this proves the asserted limit when each individual action is measure-distal.\end{proposition}

\begin{proof}\emph{The canonical towers.}
For each $U_j$ start at $\mathcal I_j$, take the maximal relatively compact extension inside $X$ at each successor stage, and take increasing joins at limits. These are the usual distal towers. The successor is generated by the invariant finite-rank modules over the preceding factor. All stages are preserved by every commuting map, by induction and maximality. The towers stabilize at countable stages by separability, since strict successor increases supply mutually orthogonal nonzero vectors. Write $K_j$ for the first compact step, allowing equality with the starting field.

We specify the use of invariant modules in view of the correction to the compactness criterion in \cite[corrigendum, Section~1 and Theorem~2.5(ii)$'$]{J}. At a compact successor $W$ over $B$, take countably many invariant finitely generated $L^\infty(B)$-modules whose union spans densely after taking linear combinations. For each list of generators take their span in $L^2(m_b)$ on the fiber over $b$, with conditional law $m_b$. Orthonormalize in this finite-dimensional span, using measurable Gram--Schmidt and padding by zeros on lower-rank pieces. The coefficients can be unbounded in $b$. We need no orthonormal basis inside the original algebraic module.

Invariance in both time directions transports these spans unitarily between fibers. The squared Euclidean norm of each basis list evaluated at a point is invariant under $U_j$, so it is measurable on $\mathcal I_j\subset B$. Conditioning on $B$ identifies this squared norm with the fiber rank. The lists are therefore bounded and, together with $B$, generate $W$.

For $B=\mathcal I_j$ the unitary matrices act within each fiber. Diagonalize measurably on each rank piece by ordering the eigenvalues and applying Gram--Schmidt to their spectral projections. It follows that $K_j$ is generated by bounded functions satisfying $U_j h=\lambda h$ for an invariant circle-valued $\lambda$. Conversely, such functions generate rank-one modules. Their products and conjugates have the same form, so their linear span is dense on $K_j$.

\emph{The target joining.}
First consider only the integrated product. Use the action of the given maps on the full space in every coordinate. Let $a_j(x)$ denote the invariant coordinate for $U_j$ and $\mu^j_a$ its conditional probability. The target joining on $X^s$ is
\[
                 \Lambda_0=\int_X\bigotimes_{j=1}^s
                                     \mu^j_{a_j(x)}\,d\mu(x).
\]
It is invariant under each diagonal $U_i$, since every invariant field is preserved and its conditional probabilities transform equivariantly. Each averaged graph law has the same invariances by commutation. Fix any subsequential limit $\Lambda$ in the joining topology. It retains these invariances since transformed bounded tensor tests are still bounded tensor tests.

We prove equality of the projections of $\Lambda$ and $\Lambda_0$ to any product of tower stages, one selected independently for each slot. Use induction on the tuple of ordinal heights, reducing one coordinate at a time. This is well founded since a strictly decreasing sequence for the coordinatewise order would have some coordinate decreasing infinitely often. When all heights are at most one, test on products of the bounded generators above. At a common starting point $x$ the phase is $\prod_j\lambda_j(x)^{n_j}$. By (1) its average tends to the indicator that all $\lambda_j(x)=1$. For a generator $h$ its invariant projection equals $1_{\{\lambda=1\}}h$, by the ordinary ergodic averages. Dominated convergence and tensor approximation give the base case. In this argument simultaneous equality of the eigenfunction equations for all integer powers uses only countably many null sets. At a limit height use approximation by earlier stages on the corresponding marginal.

\emph{The successor step.}
Suppose in slot $i$ the selected stage $W$ is a successor of $B$ with $B$ containing $K_i$. Denote the product of the other selected stages by $V$. By induction the laws on $B\times V$ agree. Continue to denote the projected laws on $W\times V$ by $\Lambda,\Lambda_0$. Only equivariance under $U_i$ is needed in this step.

Use the basis lists above for $W$ over $B$. Scale each to the unit ball by a constant depending on the number of generators. Together with the base these lists separate points on a conull standard model of $W$. The sum of their Euclidean distances with weights $2^{-l}$ for lists $l\ge1$ defines a separable metric $d$ on almost every fiber. It is preserved under the maps of fibers induced by $U_i$.

Use $\delta=1/m$ for positive integers $m$ so that all conull conditions can be imposed simultaneously. The quantity $m_b\{w':d(w,w')<\delta\}$ is positive for almost every $w$ by separability, and invariant by equivariance of the conditional laws. It is therefore a function $c_\delta(a_i(w))$ of the individual invariant coordinate. It is constant almost everywhere within each typical $B$ fiber, since $\mathcal I_i\subset B$. The probability kernel
\[
        P_\delta(w,dw')=
         \frac{1_{\{d(w,w')<\delta\}}}{c_\delta(a_i(w))}\,m_b(dw')
\]
preserves each typical fiber probability by symmetry, preserves the base point, and commutes with $U_i$. A uniform lower bound on $c_\delta$ is unnecessary.

Under $\Lambda_0$, conditional on $a=a_i(w)$ the variables $w,v$ have product law $m_a^W\otimes m_a^V$. Indeed, once $a$ is fixed the draw in slot $i$ is independent of the starting point and of all other draws. As $b=b(w)$ determines $a$, refining this conditioning gives
\[
 \Lambda_0(dw,dv)=m_b(dw)\,\Lambda_0^{B,V}(db,dv).
\]
Apply $P_\delta$ at $W$ alone to $\Lambda$, yielding $\Lambda_\delta$. It is diagonally $U_i$-invariant, with the same projection on $B\times V$ as $\Lambda_0$. Given $(b,v)$ the new law is a mixture of the kernels $P_\delta(w,\cdot)$ in this fiber, each absolutely continuous relative to $m_b$. Thus $\Lambda_\delta\ll\Lambda_0$.

\emph{Invariant densities.}
Both $m_a^W$ and $m_a^V$ are $U_i$-invariant for almost every $a$ by uniqueness of disintegration, since $a$ is fixed. We claim that every diagonally invariant function on $W\times V$ is measurable on $K_i\times V$ modulo $\Lambda_0$.

It suffices to check a bounded invariant function $G$, by truncation. For almost every $a$, take the Hilbert--Schmidt operator
\[
 A_a:L^2(m_a^V)\to L^2(m_a^W),\qquad
             (A_a h)(w)=\int G(w,v)h(v)\,dm_a^V(v).
\]
Invariance makes it an intertwiner, so $A_a A_a^*$ is positive compact and commutes with the action on $L^2(m_a^W)$. Its spectral subspace above $1/r$ has rank at most $r\norm G_\infty^2$ by the trace bound. These subspaces form a measurable field of invariant subspaces of bounded rank over $\mathcal I_i$. To construct measurable bases, restrict the indicators of a countable generating algebra to the conditional spaces and apply Gram--Schmidt, omitting zero vectors. The operators have measurable matrix entries in these bases. The spectral projections are strong limits of continuous functional calculus, using bounded continuous approximations to $1_{(1/r,\infty)}$ on the common spectral interval. As above, choose a measurable orthonormal list in each range, padded by zeros. On each rank stratum the action changes this basis by a measurable unitary matrix over $\mathcal I_i$. Its entries have modulus at most one. The sum of the squared moduli of the basis functions is invariant, hence equals its conditional mean, the rank, almost everywhere. The lists therefore generate invariant finite-rank $L^\infty(\mathcal I_i)$-modules with bounded generators, so all their sections are measurable on $K_i$. As $r\to\infty$ the projections increase to the projection onto $\overline{\operatorname{im}A_a}$. Applying them in the $w$ coordinate to $G$ therefore recovers $G$ in $L^2(\Lambda_0)$ by Hilbert--Schmidt convergence and dominated convergence. Each projected kernel is measurable on $K_i\times V$, by expansion in its measurable finite basis, with coefficient functions of $(a,v)$. This proves the claim without a uniform choice of component eigenfunctions.

The density $d\Lambda_\delta/d\Lambda_0$ is invariant, hence measurable on $K_i\times V\subset B\times V$. The measures already agree there, so it equals one. Finally $\Lambda_\delta$ tends back to $\Lambda$ on bounded base tests times continuous functions of finitely many basis lists and bounded $V$ tests. The lists change by uniformly vanishing distances on the support of the kernel. These tests determine the law, proving equality and the induction step.

\emph{Norm convergence.}
The integrated conclusion applies also to the $2s$ slots obtained from two independent layouts, repeating the original transformations and conjugating the second list of inputs. The doubled law satisfies (1) by factorization. This gives convergence of the squared norm to the squared norm of the proposed limit. For the cross term, adjoin an identity map acting on an extra slot, with an independent time uniform on $\{1,\ldots,N\}$. The enlarged law again satisfies (1), and every bounded test belongs to the invariant field of that identity map. Taking the conjugate of the proposed limit as the test gives the desired cross term, proving norm convergence.
\end{proof}

\section{Recurrence and a boundary case}\label{recur}
\subsection{Simultaneous recurrence at prescribed times}
For bounded inputs put
\[
 C(n)=\int f_0\prod_j U_j^{n_j}f_j\,d\mu,\qquad
 C_K(n)=\int f_0\prod_j U_j^{n_j}P_j f_j\,d\mu .
\]

Assume \ac\ and take either the systems of \pref{components} or the affine maps of \pref{affinecase}. The profinite completion embeds in a countable product of circles, so \ac\ implies the affine sampling hypothesis. In both cases (3) with individual projections gives
\[
                     \sum_n\rho_N(n)|C(n)-C_K(n)|\longrightarrow0.    \tag{16}
\]
Indeed choose the scalar weight at each $n$ to cancel the phase of the difference and pair the resulting average with $f_0$. Successive approximation of the projected inputs in $L^1$ by finite eigenfunction sums approximates $C_K$ uniformly in $n$ by trigonometric polynomials.

Write $\bar d(E)=\limsup_{M\to\infty}|E\cap[1,M]|/M$ for $E\subseteq\Z$. The next criterion uses Bohr neighborhoods of zero. For related recurrence bounds see \cite[Corollaries~1.3 and 1.7]{F}.

\Needspace{7\baselineskip}
\begin{proposition}[Restricted recurrence]\label{recurrence}
Under \ac, for arbitrary $B_N\subseteq\Z^s$, the following are equivalent.
\begin{enumerate}
\item For every finite $F\subseteq\T^s$ and $\delta>0$,
\[
 \liminf_N \rho_N\{n\in B_N:\|\theta\cdot n\|_{\T}<\delta\ \text{for all }\theta\in F\}>0 ,
\]
where the norm denotes distance to the nearest integer.
\item Take a finite list of systems and a measurable set $A$ in each. Each system may consist either of commuting invertible probability-preserving maps as in \pref{components} or of affine maps as in \pref{affinecase}, where only the linear parts must commute. For every $\varepsilon>0$, a positive lower $\rho_N$-mass of $n\in B_N$ satisfies simultaneously
\[
           \mu(A\cap U_1^{-n_1}A\cap\cdots\cap U_s^{-n_s}A)
                     >\mu(A)^{s+1}-\varepsilon
\]
in each system.
\item For every finite list of sets $E\subseteq\Z$ and $\varepsilon>0$, a positive lower $\rho_N$-mass of $n\in B_N$ satisfies simultaneously
\[
             \bar d\big(E\cap(E-n_1)\cap\cdots\cap(E-n_s)\big)
                         >\bar d(E)^{s+1}-\varepsilon
\]
for every set in the collection.
\end{enumerate}
\end{proposition}
\begin{proof}
Take all inputs equal to $1_A$ and put $p_j=P_j1_A$, $a=\mu(A)>0$. Under the normalized restriction to $A$, each $p_j$ is positive almost everywhere. Jensen's inequality gives
\[
 \log\frac{C_K(0)}a
       \ge\frac1a\sum_j\int_A\log p_j\,d\mu
       =\frac1a\sum_j\int p_j\log p_j\,d\mu\ge s\log a .
\]
For the equality first replace $\log p_j$ by $\log\max(p_j,\eta)$ for $0<\eta<1$ and then let $\eta\downarrow0$, using $0\log0=0$. Thus $C_K(0)\ge a^{s+1}$ even when the factors differ. Null sets impose no condition. Uniform trigonometric approximation gives a common finite set of frequencies and tolerance ensuring $|C_K(n)-C_K(0)|<\varepsilon/2$. By (16) the union of exceptional sets with $|C-C_K|\ge\varepsilon/2$ has vanishing mass. This proves the second condition from the first.

For each $E$ take a weak limit of the empirical laws of the translates of $1_E$ on $\{0,1\}^{\Z}$ along prefixes realizing $\bar d(E)$. This law is shift invariant and gives the event of a one at the origin measure $\bar d(E)$. For every tuple $n$, the corresponding intersection of cylinders has measure at most the upper density in the third condition. Apply the second condition with the same shift in every slot in each system.

For the converse, if $F$ is empty take $E=\Z$ and $\varepsilon=1/2$. Otherwise let $\alpha\in\T^{s|F|}$ list all coordinates of the members of $F$, and work in the closure of its cyclic subgroup. Choose an open identity neighborhood $O$ so every coordinate on $O-O$ has distance below $\delta/(2s)$ from zero. The set $E=\{m\in\Z:m\alpha\in O\}$ has positive lower density by equidistribution and the open-set bound. Apply the third condition with $\varepsilon<\bar d(E)^{s+1}$. A nonempty intersection forces $n_j\alpha\in O-O$ for every $j$. Summing the appropriate coordinates proves the first condition.
\end{proof}

Under (1) with $B_N=\Z^s$, the first condition follows by Haar equidistribution on each finite-dimensional rotation. For each family in Corollary~\ref{three}, the set of indices giving the required bound for every member of a fixed finite list therefore has positive lower density. One may require $0,n_1,\ldots,n_s$ to be distinct. Each coincidence has limiting upper probability at most $1/Q$ by testing modulo $Q$, for every $Q\ge1$.

\tagline{Why the list is finite}
The order of quantifiers matters. Given any pattern with a nonzero shift $h$, set
\[
 E_h=\{m\in\Z:m\bmod 2|h|<|h|\}.
\]
This set has density $1/2$ and $E_h\cap(E_h-h)=\varnothing$. Thus for $\varepsilon<2^{-(s+1)}$ no such pattern satisfies the bound for every subset of $\Z$ simultaneously.

\subsection{The weak product and difference tests}\label{weaktests}
For equal times $k_r$, the weak product and difference tests ask that the Ces\`aro averages of $(U\times V)^{k_r}$ and $(UV^{-1})^{k_r}$, respectively, converge weakly to the projections onto constants. Weak joint ergodicity asks for weak $L^2$ convergence of the averages of $(U^{k_r}f)(V^{k_r}g)$ to $\int f\,d\mu\int g\,d\mu$ for all bounded $f,g$.

The following example refutes the implication from the two weak tests to weak joint ergodicity in \cite[Definition~8.1 and Question~8.3]{P} and \cite[Problem~20]{K}. We follow the wording of these questions since the cross-references to Questions~8.3 and~8.4 in \cite[Problems~19 and 20]{K} are interchanged. The example combines Ledrappier's three-dot system \cite{Le} with the logarithmic blocks of \cite[Proposition~8.5]{P}. For the role of the triangles $\{(0,0),(2^j,0),(0,2^j)\}$ and their translates in threefold mixing see Arenas-Carmona, Berend and Bergelson \cite[Theorem~1.1]{ABB}. The logarithmic blocks give these exceptional configurations positive upper weight. The argument is independent of Theorems~\ref{global}--\ref{obstruction}.

\Needspace{5\baselineskip}
\begin{example}[Failure of weak joint ergodicity]\label{weak-example}
Take the compact dual of the discrete additive group $R=\mathbf F_2[u,u^{-1},(1+u)^{-1}]$ with Haar probability. The substitution $v=1+u$ identifies $R$ with $\mathbf F_2[u^{\pm1},v^{\pm1}]/(1+u+v)$. Define commuting automorphisms $U,V$ on characters by $U\chi_a=\chi_{ua}$ and $V\chi_a=\chi_{(1+u)a}$. Each of $u,1+u,u/(1+u)$ has infinite multiplicative order in the rational function field. Thus $U,V,UV^{-1}$ are mixing, since every nonconstant character moves eventually off any given frequency. The inverse difference is mixing as well. With $k_r=\lfloor\log_2 r\rfloor$, the averages of $(U\times V)^{k_r}$ and $(UV^{-1})^{k_r}$ converge weakly to the constant projections by mixing. Indeed $U\times V$ is mixing by testing on simple tensors, and $k_r\to\infty$, so each of the scalar correlations converges even before taking its Ces\`aro average.

For the real character $f=\chi_1$ the integral of $f(U^k f)(V^k f)$ is zero or one. At $k=2^j$ the Frobenius identity in characteristic two gives
\[
                         1+u^k+(1+u)^k=0 .
\]

Conversely, write $k=2^j m$ with $m$ odd. If $m>1$, the coefficient of $u^{2^j}$ in $(1+u)^k=(1+u^{2^j})^m$ is one and cannot cancel against $1+u^k$. Thus for $k\ge1$ the correlation is one exactly at powers of two. It is zero at $k=0$.

Let $N_k=2^{k+1}-1$. The $2^k$ integers in $[2^k,2^{k+1})$ all have $k_r=k$. For $k=2^j$ character orthogonality therefore gives
\[
 \frac1{N_k}\sum_{r=1}^{N_k}\int f\,(U^{k_r}f)(V^{k_r}f)\,d\mu
 \ \ge\ \frac{2^k}{2^{k+1}-1}>\frac12.
\]
At these endpoints the average tends to $1/2$, since the earlier contributing blocks together have size at most $j2^{2^{j-1}}$ for $j\ge1$. At the ends of the blocks with $k=2^{j+1}-1$ the same average is at most
\[
 \frac{(j+1)2^{2^j}}{2^{2^{j+1}}-1}\longrightarrow0.
\]
Thus even this scalar test fails to converge. The equal time functions $t\mapsto\log t/\log 2$ are logarithmico-exponential functions of polynomial growth, hence belong to the Hardy class in \cite[Section~1.3]{P}. Since both time coordinates agree, every profinite limit is supported on the Haar-null diagonal. In particular \ac\ fails.

In this example the product averages fail to converge in norm to the projection onto constants. Set $W=U\times V$ and $B_N=N^{-1}\sum_{r\le N} W^{k_r}$. For $k\ge1$ and any centered unit vector $g$ in the product space,
\[
 W^k g=2^{-k}\big(N_k B_{N_k}g-N_{k-1}B_{N_{k-1}}g\big).
\]
If $B_Ng$ tended to zero in norm, the right-hand side would tend to zero, whereas $\|W^kg\|_2=1$. Thus the example does not settle the strong product question in \cite[Question~8.4]{P} and \cite[Problem~19]{K}.
\end{example}
\tagline{Further question}For a fixed system, which relations in \tref{obstruction} can actually arise from its graph laws? A description of those relations could replace \ac\ by a condition adapted to the system.

\section{Exponential sums for the three families}\label{numerical}

We give direct proofs of the cancellation used in Corollary~\ref{three} and of the shifted version needed in Section~\ref{mixed}. The argument for the first family allows distinct exponents and distinct shifts at the same time. In the oscillating cases we approximate a period and use differencing.

\subsection{Taking integer parts}
Let $A(n)\in\R^s$ satisfy
\[
 \frac1N\sum_{n=1}^N e(\xi\cdot A(n))\longrightarrow0
 \qquad (0\ne\xi\in\R^s).
\]
Then $\lfloor A(n)\rfloor$ satisfies (1) for its empirical laws. Indeed, the fractional parts of $A(n)$ are equidistributed on the unit cube by the integer-frequency tests. For $0\ne t\in[0,1)^s$ write
\[
 e(t\cdot\lfloor A(n)\rfloor)
   = e(t\cdot A(n))G_t(\{A(n)\}),\qquad G_t(y)=e(-t\cdot y).
\]
Choose a trigonometric polynomial $Q$ with $\int_{[0,1)^s}|G_t-Q|<\varepsilon$. The error function on the torus is Riemann integrable, so the mean absolute error tends to this integral. Each term after replacement has frequency $t+m$ with $m\in\Z^s$, necessarily nonzero. Taking the upper limit and letting $\varepsilon$ tend to zero proves the assertion.

This establishes the conclusion of \cite[Lemma~6.2]{F} using only the first character in its proof. The more general factorization in equation (60) there can fail at rational frequencies. For $s=1$ and $t=1/2$, take $F(x)=\cos(4\pi x)$ and $G(y)=\cos(2\pi y)$. Then $F(tA(n))G(A(n))=\cos^2(2\pi A(n))$ has mean $1/2$ although both integrals vanish. Restricting the first factor to $e(x)$ avoids this resonance.

\subsection{Family I and fixed shifts}\label{growthproof}
Put $F_a(x)=\exp((\log x)^{1+a})$ for $0<a<1/2$. We show that
\[
 \frac1N\sum_{n=1}^N e(P(n))\longrightarrow0,\qquad
 P(x)=\sum_{a,h}c_{a,h}F_a(x+h),
\]
for any finite list of distinct pairs $(a,h)$ with $h\in\Z$ and real coefficients not all zero. Omit any initial terms with $n+h<1$. Family~I has $h=0$ throughout. The case of one exponent and distinct shifts is also covered by \cite[Theorem~1.4]{FMK}.

Let $b$ be the largest exponent with a nonzero coefficient. The Vandermonde determinant gives a least $q\ge0$ with $M_q=\sum_h c_{b,h}h^q\ne0$. Fix $1<u<v<1+b$ and put $L=(\log N)^b$, $k=\lceil8L\rceil$ and $H=\max_h|h|$. For $N\le x\le2N$ and $uL\le r\le vL$, Taylor expansion gives
\[
 \sum_h c_{b,h}F_b^{(r)}(x+h)
 =\frac{M_q}{q!}F_b^{(r+q)}(x)
 +O\left(\sup_{|y-x|\le H}|F_b^{(r+q+1)}(y)|\right).
\]
Here and below the bounds are uniform in $x$ and the indicated derivative orders. By \cite[Lemmas~14--15]{BP}, with $m=r+q$, we have for all large $N$, $j\ge1$ and $N/2\le y\le4N$
\[
 \frac{F_b^{(m)}(x)}{m!}\ge\frac{F_b(N)}{2(2N)^m},
 \qquad
 \frac{|F_a^{(j)}(y)|}{j!}\le 2(4/N)^j F_a(6N).
\]
Indeed $m\le(1+b)L$ eventually, and the upper bound follows on three dyadic intervals, including their endpoints by continuity. Since $F_b(6N)/F_b(N)=\exp(O(L))=N^{o(1)}$, the error divided by the leading term is $O(N^{-1+o(1)})$. For $a<b$ we have $F_a(6N)=N^{o(L)}$, so after division by $r!$ each such term contributes at most $N^{-r+o(L)}$. Thus
\[
 \frac{|P^{(r)}(x)|}{r!}=N^{L-r+o(L)},\qquad
 \frac{|P^{(k)}(x)|}{k!}\le N^{L-k+o(L)}.
\]
Fix $0<\Theta<1-1/u$. As $v<2$, the first quantity lies between $N^{-r/2}$ and $N^{-\Theta r}$ for large $N$. The second is at most $N^{-3k/4}$. At least $(v-u)k/16$ integers $r$ in $\{1,\ldots,k-1\}$ lie in the indicated interval. Hence Karatsuba's estimate \cite[Lemma~10]{BP} gives
\[
 \left|\sum_{N<n\le2N}e(P(n))\right|\ll N^{1-c/k^2}=o(N)
\]
for a constant $c>0$, since $k^2=o(\log N)$. Dyadic summation proves the claim.

\subsection{Families II and III}
Every nonzero real linear combination before taking floors has the form $P(n)B(n)$, where $P$ is a real polynomial of degree $d\ge1$ and $B$ is a nonconstant real trigonometric polynomial of period $2\pi$. Indeed, the coefficient matrix of $1,p_1,\ldots,p_s$ in Family II has the same rank over $\Q$ and $\R$. In Family III the sines have distinct frequencies. For the general theory of such oscillating sequences see \cite{BBK}. We give a direct proof that
\[
                 \sum_{N<n\le2N}e(P(n)B(n))=o(N).
\]

Dirichlet approximation gives integers $1\le p\le N^{1/10}$ and $q$ with $\eta=2\pi p-q$ satisfying
\[
        N^{-7/10}\ll |\eta|\ll N^{-1/10}.
\]
The lower bound follows from $|\pi-q/(2p)|\gg p^{-8}$ by \cite{ZZ}. Since $q\ll N^{1/10}$ we get $q/(N|\eta|)=o(1)$. Put
\[
 r=20d,\qquad \gamma=\frac{2d}{2r+1},\qquad
 H=\big\lfloor N^{-\gamma}/|\eta|\big\rfloor,\qquad
 M=N^d(H|\eta|)^r .
\]
Then $H\gg N^{1/10-\gamma}$, $qH=o(N)$ and $M\sim N^{\gamma/2}$, so $M\to\infty$ and $M/H\to0$. Shifting the sum by $qh$ and averaging over $1\le h\le H$ costs $O(qH)$ at the endpoints. At a fixed $n$ the shifted phase is
\[
                      F_n(h)=P(n+qh)B(n-\eta h).
\]
For $0\le h\le H$, Leibniz's rule gives $F_n^{(r+1)}(h)\ll N^d|\eta|^{r+1}$, since each derivative falling on $P$ costs $O(q/N)$. Thus its degree-$r$ Taylor polynomial at zero has uniform error $O(MH|\eta|)=o(1)$. Its leading coefficient $a_n$ satisfies
\[
 r!a_n=P(n)(-\eta)^r B^{(r)}(n)+o(N^d|\eta|^r).
\]
Outside the set $|B^{(r)}(n)|<\epsilon$ we have $|a_n|\asymp_\epsilon M/H^r$. The upper density of this exceptional set tends to zero with $\epsilon$, by equidistribution modulo $2\pi$ and finiteness of the zeros of $B^{(r)}$ in a period.

To see cancellation uniformly on the remaining indices, apply $r-1$ steps of Weyl differencing to the polynomial average over $h$. By repeated Cauchy--Schwarz its absolute value raised to $2^{r-1}$ is bounded by a constant depending on $r$ times the average over $|u_1|,\ldots,|u_{r-1}|<H$ of
\[
        \min\left(1,\frac{1}{H\|r!a_n u_1\cdots u_{r-1}\|_{\R/\Z}}\right),
\]
with value one for zero denominator. Indeed, the final sum is geometric on the intersection of the shifted intervals. For fixed $0<\delta<1$, the proportion with some $|u_i|<\delta H$ is $O_r(\delta+H^{-1})$. Otherwise the absolute slope is $\asymp_{\epsilon,\delta} M/H=o(1)$, giving a bound $O_{\epsilon,\delta}(1/M)$. Let $N\to\infty$, then $\delta\to0$ and finally $\epsilon\to0$. This proves the dyadic estimate, and summation over dyadic intervals gives cancellation up to $N$.

\section{A mixed average with a zero-entropy transformation}\label{mixed}

Only the second map has a condition on its sampling times. We combine the resulting limit for products along fixed blocks with an entropy estimate for a binary partition of the first map.

\Needspace{12\baselineskip}
\begin{proposition}[Mixed averages]\label{entropy}
Let $a\colon\mathbb N\to\mathbb N$ be such that for each $m\ge1$ the empirical~laws~of
\[
             \big(a(n),a(n+1),\ldots,a(n+m-1)\big)
\]
satisfy (1). Let $T,S$ preserve the same probability measure $\mu$, with $h_\mu(T)=0$. The maps need not be invertible, ergodic or commuting. For all bounded $f,g$,
\[
  \frac1N\sum_{n=1}^N (T^nf)(S^{a(n)}g)
   \longrightarrow \EE(f\mid\inv(T))\,\EE(g\mid\inv(S))
                  \quad\text{in }L^2(\mu).
\]
Consequently, for every measurable $A$,
\[
 \lim_{N\to\infty}\frac1N\sum_{n=1}^N
    \mu(A\cap T^{-n}A\cap S^{-a(n)}A)\ \ge\ \mu(A)^3 .
\]
\end{proposition}

For $0<c<1/2$, the sequence $a(n)=\fl{n^{(\log n)^c}}$ satisfies the block hypothesis by Ferr\'e Moragues and Koutsogiannis \cite[Proposition~4.1]{FMK}. Indeed, take the distinct shifts $0,\ldots,m-1$. Every nonzero frequency vector in $[0,1)^m$ has a nonintegral entry. Section~\ref{numerical} gives another proof of this cancellation. We obtain both assertions of \cite[Conjecture~1.7]{FMK}, taking $S=T$ in the recurrence as printed. This leaves the almost sure question in \cite[Conjecture~1.6]{FMK} open.

For related Hardy field averages Frantzikinakis \cite[Section~5.3]{FH} uses a subsequence and disjointness argument. We give a direct finite-block estimate. For automorphisms with $T$ of singular spectrum, Farhangi \cite[Theorem~1.8(i)--(ii)]{Fa} proves these conclusions under a difference condition. That condition follows here by taking opposite frequencies in positions $0,h$ in a block of length $h+1$ for each $h\ge1$ and applying the character criterion on the closure of a cyclic subgroup of $\T$.

\begin{proof}
We first take $f=1_B$ and a real second input $h$ with $|h|\le1$ and
$\EE(h\mid\inv(S))=0$. Put $z_n=(T^n1_B)(S^{a(n)}h)$. We will use the entropy of the partition $\{B,B^c\}$ along the orbit of $T$. Its first $m$ observations together have entropy $o(m)$.

\emph{A scalar test for the second map.}
For fixed $m$ and $r_0,\ldots,r_{m-1}\in\R$, we claim that
\[
 \frac1N\sum_{n=1}^N\int\prod_{j=0}^{m-1}
       \big(1+r_j S^{a(n+j)}h\big)\,d\mu\longrightarrow1.             \tag{17}
\]
Indeed, the stationary process $(h(S^k x))_{k\ge0}$ has a stationary extension to $[-1,1]^\Z$. Translate each finite set of indices to nonnegative times and use its joint law there. Stationarity makes this prescription consistent and independent of the translation. For the invertible shift on this standard space, the zeroth coordinate has invariant conditional mean zero. Its ordinary forward averages have the same $L^2$ norms as those of $h$, which tend to zero by the mean ergodic theorem. Apply (13) to the shift repeated in all $m$ slots and to the affine functions $y\mapsto 1+r_j y_0$. Each invariant mean is one. Integrating and using equality of the forward laws proves (17).

\emph{The cost of a binary word.}
For a block starting at $n$, write $W_j=T^{n+j}1_B$ and $Y_j=S^{a(n+j)}h$ for $0\le j<m$. For $b\in\{0,1\}^m$, put $q_b=\mu\{W=b\}$. These numbers are independent of $n$ by $T$-invariance. Set
\[
 H_m=-\sum_{q_b>0}q_b\log q_b,\qquad
 P_b^\pm=\prod_{j=0}^{m-1}(1\pm t b_jY_j),\quad 0<t\le\tfrac12 .
\]
For $|u|\le t$ we have $\log(1+u)\ge u/(1+u)\ge u-2t^2$. On $\{W=b\}$ with $q_b>0$, choose the sign of $\sum_j b_jY_j$. Summing this inequality and using $\log v\le v$ for $v>0$ gives
\[
 t\left|\sum_{j=0}^{m-1}z_{n+j}\right|
 \le -\log q_b+2mt^2+\log(q_bP_b^\pm)
 \le -\log q_b+2mt^2+q_b(P_b^++P_b^-).
\]
Integrate on each word event and sum. The products are positive, so we may integrate each of them over the whole space. Thus
\[
 t\left\|\sum_{j=0}^{m-1}z_{n+j}\right\|_1
 \le H_m+2mt^2+\sum_b q_b\int(P_b^++P_b^-)\,d\mu .
\]
By (17) with $r_j=\pm tb_j$, the last term averages to two as $N\to\infty$. Shifting $\sum_{n=1}^N z_n$ by $j$ changes it in $L^1$ by at most $2j$. Averaging the block sums and dividing by $m$ therefore gives
\[
 t\limsup_{N\to\infty}\left\|\frac1N\sum_{n=1}^N z_n\right\|_1
 \le \frac{H_m+2}{m}+2t^2 .
\]
Zero entropy for the partition $\{B,B^c\}$ gives $H_m/m\to0$. Let $m\to\infty$ with $t$ fixed. Dividing by $t$ bounds the upper limit by $2t$, and we may let $t\downarrow0$.

\emph{The limit and recurrence.}
For bounded real $g$ subtract $\EE(g\mid\inv(S))$ and rescale the difference to apply the estimate just proved. The subtracted part is invariant under $S$, so the mean ergodic theorem for $T$ gives the asserted limit for $f=1_B$ in $L^1$. Linearity and uniform approximation by simple functions give the result for bounded complex $f,g$. Uniform boundedness of the error upgrades convergence to $L^2$.

Taking $f=g=1_A$ and integrating over $A$ gives the limit $\int_A pq\,d\mu$, where $p=\EE(1_A\mid\inv(T))$ and $q=\EE(1_A\mid\inv(S))$. Put $a_0=\mu(A)>0$, the null case being immediate. For $u\ge0$ write $C(u)=a_0^3/\max(u,a_0/3)$. Then
\[
                  3a_0^2\le pq+C(p)+C(q).
\]
If either argument is at most $a_0/3$, its own term $C$ suffices. Otherwise the product of the three terms is $a_0^6$ and the arithmetic--geometric mean inequality applies. Since $\int_A C(p)\,d\mu=\int pC(p)\,d\mu\le a_0^3$ and the same holds for $q$, integration gives $\int_A pq\,d\mu\ge a_0^3$.
\end{proof}

\appendix
\section{The fixed-square lemma}\label{squareapp}
We prove \lref{squarelemma} at one value of the full square parameter, following the operator argument of \cite[Section~4, Proposition~4.8]{R}. Only the three properties listed below and the proper product marginals enter this proof. The argument has two parts. First, a rectangle of conditional expectations yields four unitary operators on the intersections of the active spaces. After fixed unitary identifications, the four families commute, and
an invariant compact operator supplies a common eigenbasis. Second, matrix coefficients show that these lines span the intersection, and that undoing the grouping preserves exactness. All notation in this appendix is local.

Work at one fixed probability law of a $k\times k$ square of random elements in standard Borel spaces, $k\ge3$. Assume every proper subtuple of each row or column has product law. For each ordered partition of the rows into three nonempty sets $P,A,B$ and of columns into three nonempty sets $r,s,t$, bundle the cells in each block as one variable. Assume the following for these nine variables.
\begin{enumerate}
\item The variables in each row or column are pairwise independent.
\item Given the entire row $P$, any two columns are conditionally independent. Each conditional column law uses only its own entry in that row.
\item Given the entire row $P$ and both columns $r,s$, the law of the entry $(A,t)$ is its conditional law given the other entries in row $A$ alone.
\end{enumerate}

Take complex $L^2$ spaces of the individual cells. At each cell let $V$ be the closed span of the conditional expectations of bounded functions of the other cells in its row onto that cell. Define $W$ by columns. A one-dimensional subspace is exact for a row or column if some unimodular generator, multiplied by one unimodular function on each other cell of that tuple, is almost surely constant.

Then the projections onto $V,W$ commute and $D=V\cap W$ is spanned by lines exact for both tuples. In a row, the conditional Markov operator from one cell to a second given the remaining row entries intertwines their $W$ projections. Consequently the factors of any exact row tuple either all belong to the corresponding column-active spaces or all fail to belong. The analogous column assertions hold.

\subsection*{1. Rectangles}

Use the same notation $V,W,D$ for grouped cells. Write the square as
\[
\begin{pmatrix}
 z & c & d\\
 x & u & v\\
 y & w & l
\end{pmatrix}.
\]
By property 2, the conditional law of $(x,y)$ given $(z,c,d)$ is its law given $z$. Thus the pairs $(x,y)$ and $(c,d)$ are independent given $z$. By property 1 each of the four individual marginals remains fixed upon conditioning on $z$. For instance, given $z$, the law of $(x,y,c)$ is the product of the conditional pair law of $(x,y)$ with the fixed law of $c$. Integrating out $z$ and using independence of $x,y$ gives the product law of the triple. The same argument applies to every choice of three variables among $x,y,c,d$. We do not assume that all four are independent.

Write $H_u=L^2(\operatorname{Law}(u))$ and similarly for other cells. Define
\[
 F(x):H_v\to H_u,\quad G(y):H_l\to H_w,\quad
 K(c):H_w\to H_u,\quad N(d):H_l\to H_v
\]
by conditional expectation in the indicated row or column with the argument fixed. For example, $(F(x)f)(u)=\mathbb E[f(v)\mid x,u]$. Pairwise independence gives contractions on fixed spaces, with adjoints the reverse operators. Kernels give measurable matrix coefficients. Separability gives measurability on each vector and lets us impose all operator identities on common full-measure sets by countable tests.

We claim
\[
 FN=KG,\qquad F^*K=NG^* . \tag{A.1}
\]
Let $\mathcal H=\sigma(z,c,d,x,y)$. Given $\mathcal H$, property 2 leaves $(u,w)$ with its law given $c$ and $(v,l)$ with its law given $d$. For bounded $f\in H_u$ and $g\in H_l$, property 3, first with $A$ the third row and then with $A$ the second row, gives
\[
 \EE[g(l)\mid\mathcal H,u,w]=(G(y)g)(w),\qquad
 \EE[f(u)\mid\mathcal H,v,l]=(F(x)^*f)(v).
\]
In the second equality the two last columns have been interchanged. Thus the same conditional expectation has two expressions,
\[
 \langle f,K(c)G(y)g\rangle
 =\EE[\overline{f(u)}g(l)\mid\mathcal H]
 =\langle F(x)^*f,N(d)g\rangle ,
\]
where the inner product is linear in the second variable. This proves the first identity by density. Interchanging the last two columns in that identity gives the second. Both identities use conditioning on a row. We have made no assumption that the joint law is symmetric under transposition.

The smallest closed subspace containing the ranges of $F(x)$ for almost every $x$ is $V_u$. Indeed, row product tests conditioned onto $u$ are $\int b(x)F(x)f\,d\Law(x)$. Varying bounded $b$ and a countable dense family of $f$ identifies the orthogonal complement of their span with that of the essential ranges. This holds for every edge and its reverse. Each edge thus annihilates the orthogonal complement of its own source active space.

By (A.1), $K(c)G(y)$ takes values in $V_u$. Since $c,y$ are independent, Fubini and the span property give $K(c)V_w\subset V_u$. The adjoint of the second identity gives $K(c)^*V_u\subset V_w$. For example, $K(c)^*F(x)=G(y)N(d)^*$ puts the range of
$K(c)^*F(x)$ in $V_w$ for almost every $(c,x)$. This is a statement
about a product marginal. For almost every $c$ it therefore holds for
almost every $x$, which is what allows us to take the range span. Hence $K$ intertwines row projections. Equally, the first and second identities give $F(x)W_v\subset W_u$ and $F(x)^*W_u\subset W_v$, so $F$ intertwines column projections. This applies to all edges by permuting the rows and columns separately.

The row projection at $u$ therefore preserves the essential range span of $K$, namely $W_u$. Being self-adjoint it commutes with the column projection. For an edge in its own direction, intertwining is automatic from the range and kernel properties above. For instance, if $R_i$ denotes the projection onto $V_i$, then $R_u F=F=F R_v$. Consequently all edges intertwine the projections $P$ onto $D$ obtained by multiplying the row and column projections. After restricting to $D$, each edge and its adjoint still have full essential range span at their targets, by projecting the original spans. These spaces are closed under conjugation.

\subsection*{2. Unitary reduction}

Now use $F,G,K,N$ for their restrictions to $D$. Multiplication of (A.1) and its adjoints yields
\[
 KK^*F=FNN^*,\quad K^*KG=GN^*N,\quad
 F^*FN=NG^*G,\quad FF^*K=KGG^* .
\]
Each equation depends on three independent arguments. In the first, sample $c,c'$ independently of one another and of $(x,d)$. Subtraction gives
\[
   \big(K(c)K(c)^*-K(c')K(c')^*\big)F(x)=0
\]
for almost every $(c,c',x)$. For almost every pair $(c,c')$ the operator in parentheses therefore vanishes on the essential range span of $F$, which is $D_u$. Hence $KK^*$ is almost surely constant. Taking adjoints and varying $d$ gives the same conclusion for $NN^*$. Repeating this argument on both sides of the remaining equations makes each of the eight operators $F^*F,FF^*,\ldots,N^*N,NN^*$ constant. For instance, a vector killed by the constant $F^*F$ is killed by almost every $F(x)$ and so is orthogonal to the essential range span of $F(x)^*$ in $D_v$. It must vanish. The same argument gives injectivity of all eight operators.

Thus the polar parts $U(x),V_0(y),C(c),E(d)$ are unitaries. They are strongly measurable by regularization, for instance $F(F^*F+\epsilon I)^{-1/2}\to U$. Put $S=|F|$, $T=|G|$. From $S^2N=NT^2$ we get $SN=NT$ by polynomial approximation. The first equation of (A.1) now gives $(UN-KV_0)T=0$. Since $T$ has dense range, $UN=KV_0$. The two polar decompositions of this operator are $(UE)|N|$ and $(CV_0)(V_0^*|K|V_0)$. Uniqueness gives
\[
 UE=CV_0 . \tag{A.2}
\]
The cancellation uses only dense range, even when the positive factors have unbounded inverses.

\subsection*{3. A simultaneous diagonal basis}

Equip the unitary spaces with the strong operator topology. These spaces are separable metrizable with continuous composition and inversion. Choose a value of $z$ at which the four conditional marginals equal their unconditional laws and the conditional pairs $(U,V_0)$ and $(C,E)$ are independent with (A.2) holding almost surely. The identity is closed, so it holds on the product of the conditional pair supports. Choose a pair $(U_*,V_*)$ in the first support and a pair $(C_*,E_*)$ in the second. From $D_l$ to $D_v,D_w,D_u$ use respectively the identifications
\[
 E_*,\qquad V_*,\qquad U_* E_* = C_* V_* .
\]
In these fixed coordinates the four reference unitaries become $I$.

Fixing one reference pair at a time shows that at this value of $z$ each pair support is diagonal. Thus $U,V_0$ have one common marginal $\rho$, and $C,E$ another $\tau$, since the individual marginals were fixed. Both supports contain $I$. In fact the two conditional supports here are the full diagonals on these supports. Equation (A.2) implies that $\operatorname{supp}\rho$ commutes elementwise with $\operatorname{supp}\tau$.

Return to the whole square law, keeping these coordinates. Almost surely $E$ commutes with $V_0$, so right multiplication of (A.2) by $E^* V_0^*$ gives $UV_0^*=CE^*$. Given $z$ the two sides are independent and equal, so they equal a measurable $H(z)$ almost surely. This follows for instance by conditioning countably many separating bounded matrix coefficients, each of which has conditional variance zero. By the unconditional product laws of $(x,y)$ and $(c,d)$,
\[
 \operatorname{supp}H =
 \overline{(\operatorname{supp}\rho)(\operatorname{supp}\rho)^*}
 =
 \overline{(\operatorname{supp}\tau)(\operatorname{supp}\tau)^*}.
\]
The two closed sets on the right commute elementwise by continuity and the commutation of the two marginal supports. Their common set contains both individual supports because both contain $I$. Hence all five unitaries take values in a single commuting family.

Since $U=H(z)V_0$ and both conditional marginals equal $\rho$, left multiplication by $H(z)$ preserves $\rho$ for almost every $z$. On $D_l$ choose a positive injective compact operator $Q$, for instance a diagonal operator with entries $2^{-n}$ in any orthonormal basis. Form the operator norm integral
\[
                Q_0=\int V Q V^*\,d\rho(V).
\]
The integrand is norm continuous in the unitary by finite-rank approximation, so the average is compact. It is positive and injective by its quadratic form. Invariance makes it commute with almost every $H(z)$, thus with the entire support by continuity. Its positive eigenspaces are finite dimensional and span the space, so diagonalizing the commuting unitaries on each gives one orthonormal basis.

Denote diagonal entries by a subscript $n$. Each
\[
 H_n(z)=U_n(x)\overline{V_{0,n}(y)}
       =C_n(c)\overline{E_n(d)}
\]
is unimodular and exact for both the first column and the first row. For example, its partners in the first column are $\overline{U_n(x)}$ and $V_{0,n}(y)$.

\subsection*{4. Completeness directly from matrix coefficients}

In any three-cell row or column $(i,j,k')$ put $M_i(g,h)=\mathbb E[g(j)h(k')\mid i]$. Pairwise independence implies $\|M_i(g,h)\|_2\le\|g\|_2\|h\|_2$. Integrating the conditional edge from $k'$ to $i$ with weight $g(j)$ and using intertwining gives
\[
 P_i M_i(g,h)=M_i(g,P_{k'}h)=M_i(P_jg,h)=M_i(P_jg,P_{k'}h).
\]
Indeed, if $L_{i\leftarrow k'}(v)$ is the edge conditional on
$j=v$, independence of $i$ and $j$ gives the Bochner integral
\[
 M_i(g,h)=\int g(v)L_{i\leftarrow k'}(v)h\,d\Law(j)(v).
\]
Intertwining moves $P_i$ to $h$. Interchanging $j$ and $k'$ moves
it to $g$ instead. Combining the two identities and using $P_i^2=P_i$
gives the last equality. The bilinear norm bound extends the identities
from bounded tests to $L^2$. Thus contractions with inputs in $D$ span the entire target $D_i$ after closure, by projecting the unrestricted active span.

Apply this in the second row. For $g\in D_u$ and $h\in D_v$ the contraction onto $x$ is $\langle\bar g,U(x)Sh\rangle$, with conjugation of $g$ performed before the fixed unitary identifications. In the resulting common basis its expansion is
\[
           \sum_n\overline{a_n} b_n U_n(x),
\]
where $a_n,b_n$ are the coordinates of the transported $\bar g,Sh$, respectively. The series converges uniformly on the full-measure set of diagonal unitaries, since $\sum_n|a_n b_n|\le \|g\|_2\|Sh\|_2$. The contraction result puts all of $D_x$ in the closed span of these $U_n(x)$. Similarly $D_y$ lies in the closed linear span of $V_{0,m}(y)$. Applying the preceding contraction result to the first column and using the norm bound, $D_z$ is contained in the closed span of
\[
 \mathbb E[U_n(x)V_{0,m}(y)\mid z]
 =H_n(z)\mathbb E[V_{0,n}(y)V_{0,m}(y)] .
\]
Here $y$ is independent of $z$. Each contraction in this display belongs to the span of the $H_n$.
Continuity of $M_z$ in each argument and the two closed-span inclusions
therefore give $D_z\subseteq\overline{\mathrm{span}}\{H_n\}$.
Conversely each $H_n$ lies in $D_z$ by exactness. This argument needs neither a density theorem for characters nor multiplicative closure of $D_z$. Each grouped cell can play the role of $z$.

\subsection*{5. Removing the grouping}

Two exact tuples in any length $m\ge3$ with proper product marginals have identical lines at every slot or orthogonal lines at every slot. Indeed the absolute means $a_i$ of their coordinatewise quotients satisfy $a_i=\prod_{j\ne i}a_j$. A zero forces all zero. Otherwise all $a_i^2=\prod_j a_j$, forcing all $a_i=1$.

Isolate one row and one column as singleton groups. Split each complement into two nonempty groups. At the isolated cell $V,W$ are unaffected by these choices. Fix the row partition and vary the column partition. All sets of simultaneous exact lines spanning $D$ are subsets of the same orthogonal family of exact lines for the fixed grouped column. They must coincide, since any omitted line would be orthogonal to the entire span. Fixing the column partition and varying the row partition gives the same conclusion for the other axis.

For each such line, fix a unimodular generator $\chi$ at the isolated cell once for all splits. For each split $A\sqcup B$ of the remaining row entries, absorb the constant phase into one partner, giving $\bar\chi=g_A(Y_A)h_B(Y_B)$ almost surely. The right sides for any two splits thus agree in the product $L^2$ space of the remaining entries, since their joint marginal is product. Each singleton split shows that it lies in one unimodular line of that factor tensored with all the other spaces. The respective tensor projections commute, and their product has one-dimensional range generated by the product of those unimodular functions. Hence the line is exact in the full row. The same holds in the column. The reverse inclusion follows because a line exact in both full tuples is active in each.

Finally, isolate the row and make the desired two columns singleton groups. The intertwining in step 1 is exactly the full-column projection identity for that conditional row operator. On an exact tuple the operator takes one partner to the conjugate of the other multiplied by a unimodular scalar depending on the remaining entries. Conjugation preserves active spaces, and the reverse operator gives the converse. For a column, the same conclusion follows from the vertical edges intertwining the row projections, as proved in step 1.

All choices in steps 2--4 are pointwise. Nothing requires a measurable reference unitary or diagonal basis across the square parameters. The finitely many groupings, kernel identities and countable tests can be fixed simultaneously beforehand. The proper product laws used in step~5 follow from \lref{groupedsquare}. In particular the product law on the complement of a cell justifies the tensor projections in step~5.

\section{Lifting block permutations after finite index}\label{splitapp}
We prove the lifting step used in \tref{separation}. In this appendix $\Gamma=\Z^d$ denotes the lattice.
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:split}
Let $L$ be an abelian group generated by a countable family of disjoint nonempty finite sets called blocks. Suppose $\Z^d$ acts on the collection of blocks with finitely many orbits, and each standard generator acts there by a permutation induced by some automorphism of $L$. For some positive integer $D$, there are commuting automorphisms inducing the permutations of $D e_1,\ldots,D e_d$.
\end{lemma}

\begin{proof}
Record a word in the given lifts and their inverses together with its exponent in $\Z^d$. Take the closure of the zero-exponent permutations in the product of the symmetric groups of the blocks. Its elements act by automorphisms of $L$, since every finite integer relation among the generators of $L$ is preserved by passage to a pointwise limit, as are the inverse relations. This compact kernel $K$ is normalized by the chosen lifts. Adjoining it to the recorded pairs gives an extension $E$ of $\Z^d$ by $K$. The exponent is recorded even when the action on blocks has a kernel.

We prove more generally that such an extension splits on a finite-index sublattice, provided the kernel acts faithfully on the union of blocks, preserves each block, and the lifts carry blocks to the indicated blocks by permutations. The topology on the kernel is the one from the product of finite groups. Induct on the maximum order $m$ of the images of $K$ in individual symmetric groups. This is finite by the orbit assumption, and the case $m=1$ is immediate.

For each orbit with image of order $m>1$ choose a representative and a nontrivial simple quotient of its kernel image. Intersect the kernels in $K$ of all conjugates in $E$ of these quotient maps. Call the intersection $K'$. Conjugating by $K$ does not alter any kernel, so this is a closed normal subgroup obtained from finitely many lattice orbits of maps up to target automorphism. The maximum order for $K'$ is strictly smaller. It remains to split $E/K'$ over a finite-index sublattice, then take the preimage of that section in $E$ and apply induction. Indeed, if $s:\Gamma_0\to E/K'$ is a section over a finite-index sublattice, the inverse image of $s(\Gamma_0)$ in $E$ is an extension of $\Gamma_0$ with kernel $K'$. On each former orbit of blocks the restricted lattice has at most $[\Gamma:\Gamma_0]$ orbits. The induction hypothesis therefore supplies a section on a further finite-index sublattice, which contains $D\Z^d$ for some $D$.

The group $K/K'$ is a closed subdirect product of the selected finite simple quotients. It is a product of compact elementary abelian groups $A_p$, one per occurring prime, and unrestricted products of nonabelian simple groups, taking one coordinate for each distinct nonabelian kernel. To check this, the abelian image splits by primes on every finite projection by the Chinese remainder theorem. Adjoin the nonabelian coordinates one at a time. In projecting to the old image times a new simple group, the image of the kernel of the old projection is a normal subgroup of the new factor. If trivial, the new factor is a quotient of the old image. The commuting normal images of the old direct factors force this quotient to factor through one isomorphic simple factor, duplicating its kernel. Otherwise the projection is full. Compactness passes these assertions to all coordinates.

\tagline{The induced lattice actions}
Conjugation preserves the indicated types. For each $A_p$ its continuous dual over $\mathbf F_p$ is a finitely generated module over the Laurent ring in $d$ variables over $\mathbf F_p$. Indeed continuous linear forms extend to the full product by factoring through finitely many coordinates and extending in finite-dimensional vector spaces. The coordinate forms lie in the spans of the lattice translates of finitely many representatives. For the nonabelian factors the lattice permutes the coordinate indices with finitely many orbits. A chosen lift induces isomorphisms on the corresponding simple groups. Changing the lift composes these with inner automorphisms at the targets, so only the outer classes are intrinsic.

It suffices to split separately modulo the complementary direct factors. Given sections on a common sublattice, choose lifts of its generators in $E/K'$ and multiply each lift by the product of the corrections from all factors. The images of each resulting commutator are trivial in every factor. The factors require only finitely many sublattice restrictions.

\tagline{Nonabelian factors}
On an orbit of isomorphic simple groups $S$, index the coordinates by $\Gamma/H$. A lift of $g$ carries the group at $j$ to that at $g+j$ with an automorphism of $S$. Its class in $\operatorname{Out}(S)$ is independent of the lift. These classes compose along paths, since the ambiguity in multiplication of lifts is inner. At one base coordinate they give a homomorphism $H\to\operatorname{Out}(S)$. A sublattice $D\Gamma$ can be chosen so that $D\Gamma\cap H$ is in its kernel. Indeed in Smith coordinates $H$ is generated by $a_i e_i$ on some axes. Take $D$ divisible by the $a_i$ times the order of the finite outer group. At every other coordinate the stabilizer homomorphism is conjugate to this one by transport. Use a common $D$ for all orbits.

Now work on each restricted orbit. Identify its coordinates with the base group using paths from a chosen base coordinate, choosing any representatives of the path classes in $\Aut(S)$. The outer classes of all transports become trivial because every loop has trivial class. Multiply each chosen generator lift by a kernel element which cancels the inner twists at all target coordinates. This is possible in the unrestricted product. Conjugation by the corrected lifts now acts by pure permutations. Their commutators are thus in the center of the kernel, which is trivial.

\tagline{Elementary abelian factors}
Write $A=A_p$ additively. For chosen lifts $g_i$ write $\alpha_i$ for conjugation on $A$, $x_i=\alpha_i-1$, and $c_{ij}$ for the element of $A$ in $g_i g_j=c_{ij} g_j g_i$. The $\alpha_i$ commute. Reversing $g_i g_j g_k$ in two orders gives
\[
              x_i c_{jk}-x_j c_{ik}+x_k c_{ij}=0\qquad(i<j<k).
\]
For $M=p^r$, the actions of the powers $g_i^M$ have differences $x_i^M$, and the new commutators are
\[
      c^{(M)}_{ij}=x_i^{M-1}x_j^{M-1}c_{ij}.
\]
Indeed commuting the two powers past each other gives the product of the two geometric sums, and $1+t+\cdots+t^{M-1}=(t-1)^{M-1}$ in characteristic $p$. Multiplying $g_i^M$ on the left by $b_i\in A$ adds $x_i^M b_j-x_j^M b_i$ to $c^{(M)}_{ij}$. We show that for large $M$ these corrections can cancel all commutators at once.

Let $N$ be the continuous linear dual of $A$, a finite module in the sense of finite generation over $R=\mathbf F_p[t_1^{\pm1},\ldots,t_d^{\pm1}]$, with $t_i$ acting by precomposition with $\alpha_i$. Write $x_i=t_i-1$ also for the dual operation. Put $\mathfrak m=(x_1,\ldots,x_d)$. On copies of $N$ indexed by increasing tuples use the Koszul boundary
\[
 \partial_q(x)(z e_{i_1}\wedge\cdots\wedge e_{i_q})
 =\sum_{a=1}^q(-1)^{a-1}x_{i_a}z\,
     e_{i_1}\wedge\cdots\wedge\widehat e_{i_a}\wedge\cdots\wedge e_{i_q}.
\]
A continuous linear form annihilating all corrections is a vector $z$ with $\partial_2(x^M)z=0$. Define $z'_{ij}=x_i^{M-1}x_j^{M-1}z_{ij}$. The $i$th component of $\partial_2(x)z'$ equals $x_i^{M-1}$ times the corresponding component of $\partial_2(x^M)z$. Hence, with $F=N^{\binom d2}$ and $Z=\ker\partial_2(x)$,
\[
         z'\in Z\cap\mathfrak m^{2M-2}F\subseteq\mathfrak m Z
                        \subseteq\im\partial_3(x)
\]
for all sufficiently large $M$. For the first inclusion on the right use the following form of Artin--Rees \cite[Tag 00IN]{Stacks}. The graded module $\bigoplus_{n\ge0}(Z\cap\mathfrak m^n F)v^n$ is a submodule of the finitely generated module $\bigoplus_{n\ge0}\mathfrak m^n F v^n$ over the Noetherian ring $R[\mathfrak m v]$ by the Hilbert basis theorem. Homogeneous generators have bounded degrees, giving the inclusion above those degrees. In particular, if $c_0$ bounds those degrees, choose a single $M=p^r$ with $2M-2>c_0$ for the entire module $Z\subset F$. This choice works for every $z$ annihilating the corrections, even though that annihilator space depends on $M$. For the last inclusion use $x_i w=\partial_3(x)(e_i\wedge w)$ on cycles.

The cocycle equation says that $c$ annihilates $\im\partial_3(x)$. Thus $\langle c^{(M)},z\rangle=\langle c,z'\rangle=0$ for every annihilator of the corrections. Their image is compact and therefore closed. Any point outside it is separated by a finite-coordinate projection and a linear form there. Hence $-c^{(M)}$ lies in the image of the correction map. The resulting corrected lifts commute and define a section on $M\Gamma$ in this factor. Combining the sections as above and then applying the induction to $K'$ completes the lifting argument.
\end{proof}

\Needspace{22\baselineskip}
\section{Lean formalization}\label{leanapp}
The project uses \lid{Dynamics} for the global criterion and \lid{Mixed} for \pref{entropy}.

\subsection{Statements and conventions}
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}ll@{}}
\hline
\textbf{Statement}&\textbf{Declaration in \lid{Dynamics}}\\
\hline
Theorem~\ref{global}&\lid{JointRotation.theorem_A}\\
Theorem~\ref{weighted}&\lid{JointRotation.theorem_B}\\
Theorem~\ref{separation}&\lid{Joint.Separation.theorem_C}\\
Theorem~\ref{obstruction}&\lid{JointRotation.theorem_D}\\
Kuca, Problem~1&\lid{JointRotation.Sequences.kuca_problem_1}\\
Frantzikinakis, Problem~1&\lid{JointRotation.Sequences.frantzikinakis_problem_1}\\
Proposition~\ref{negative} and Example~\ref{weak-example}&\lid{ThreeDot.counterexample}\\
\hline
\end{tabular}
\end{center}

\noindent For Corollary~\ref{sequences} on arbitrary probability spaces with point maps, use the following declarations in \lid{Dynamics.JointRotation.Sequences}.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\hline
\textbf{Formulation}&\textbf{Declaration}\\
\hline
Phase sum equivalent to Fourier cancellation & \lid{allPhases_iff}\\
Commuting systems equivalent to cancellation & \lid{kuca_problem_one}\\
Repeated map equivalent to cancellation & \lid{single_iff}\\
Passage to $L^\infty$ classes and finite $L^2$ sums & \lid{all_classes}\\
\hline
\end{tabular}
\end{center}
\tagline{Comparing the statements}
In \tref{obstruction} both proofs minimize the number of slots in a failed test before taking a limit. The formal proof uses the pair and full Kronecker tests to construct the transport of the profiles, the retained moving slots and the relation in (7). The lattice data are fixed before the upper limit. All columns in (11) share one global label. Measurable codes record the states and conditional laws needed in the matching test. For \tref{separation} it suffices to lift basis elements separately. Lean uses all finite-index subgroups, equivalently the cofinal family $Q\Lambda$.

\tagline{Different proof routes}
In \lid{AdvanceExactRelative} and \lid{AdvanceExactSquare} the argument uses relative unitaries from a reference rectangle. Appendix~\ref{squareapp} uses polar decomposition. Section~\ref{transport} compares groups on rotation fibers. The formal proof uses invariant conditional laws and differences of returns to positive-measure sets, as in \lid{SixthLatticeGeneral} and \lid{SixthLatticeGeometry}.

\tagline{Systems and sampling}
Theorems~\ref{global}, \ref{weighted} and~\ref{obstruction} use commuting measurable permutations with measurable inverses on arbitrary probability spaces. A sampling law is a probability mass function on the full lattice. Given the inputs and tolerance, the uniform estimate has one threshold for all dominated weights. The convergence equivalence fixes a sequence of complex weights. A time-zero slot represents the optional anchor.

For the sequence questions the formalization uses $L^\infty$ classes and finite sums in $L^2$. Row $n$ in a zero-based sum uses $a_j(n+1)$. The proof accounts for the shift that normalizes the empirical laws. The eigenfunction formulation \lid{kuca_problem_1} uses standard Borel systems. Both numerical criteria in the second table apply on arbitrary probability spaces. Compact metric rotations suffice for necessity. In the namespace of the second table, \lid{equidistribution_iff} identifies the numerical criterion with the nonergodic eigenfunction test in Section~\ref{intro}.

\tagline{Null sets}
In the same namespace, \lid{kuca_mod_null} and \lid{frantzikinakis_ae} permit measurable forward and inverse representatives with inverse identities and commutation almost everywhere. Intersecting the preimages of a conull set under all finite words gives a common invariant conull set for all slots and signed powers. The maps can be made the identity off that set. Exact invariant fields may change, so the proof also checks equality of their conditional expectations almost everywhere. These statements assume given point representatives.

\subsection{Scope of the applications}
\tagline{Additional results}
Lean verifies \pref{affinecase}, the five tests and signed differences for individually ergodic maps in \pref{fixedtests}, and the graph equivalence with or without an anchor. For Example~\ref{weak-example} it constructs the compact dual system, checks both ordered weak differences and the weak product test, and proves the two scalar limits, failure of weak joint convergence, failure of strong product convergence and failure of \ac. Membership of the logarithm in the Hardy class is external.

\tagline{Components and squares}
For empirical laws satisfying (1) on standard Borel systems, \lid{finite_components} gives (13) under the component hypothesis on the original space. The weighted result \lid{finite_square} uses that hypothesis on the Cartesian square with the diagonal action. The example after \pref{components} separates the two assumptions. For arbitrary laws, \lid{square_weighted_law} gives weighted replacement assuming (13) on the square. The relative product argument of Section~\ref{componentsection} and the full generality of \pref{components} remain outside Lean.

For Corollary~\ref{three}, \lid{FamilyRotationTests} expresses cancellation on rotations. The declaration \lid{Dynamics.Kuca.RealCancellation.floor} handles integer parts. The analytic estimates in Section~\ref{numerical} are external. Given cancellation, Lean proves all conclusions for individually ergodic maps and for a repeated map, even nonergodic. In general \lid{three_families_joint} gives the ordinary limit and \lid{three_families_square} the weighted conclusions under the respective hypotheses above.

\tagline{Mixed averages}
The declaration \lid{Mixed.mixed_averages} proves \pref{entropy} on arbitrary probability spaces. It uses consecutive shifts, zero entropy in the finite-partition sense, complex $L^\infty$ classes and convergence in $L^2$. It constructs a stationary extension, proves (17) and bounds the cost of a binary word. The declaration \lid{Mixed.condExp_aeInvariants} compares exact and modulo-null invariant fields.

\Needspace{5\baselineskip}
For $a(n)=\fl{n^{(\log n)^c}}$, $0<c<1/2$, the two formal deductions of \cite[Conjecture~1.7]{FMK} each require one numerical input. The declaration \lid{Mixed.conjecture_1_7} takes the nonnegative-shift case of \cite[Proposition~4.1]{FMK}. The alternative \lid{Mixed.conjecture_1_7_of_real} takes the corresponding real cancellation from \cite[Theorem~1.4]{FMK} and includes the passage to integer parts. Both estimates are external. The printed recurrence uses $T$ twice. The declaration \lid{Mixed.fmk_two_maps} allows different maps.

\tagline{Other applications}
The full statements of (14) and (15), the perturbation and distal applications and the full recurrence equivalence remain outside Lean. For \pref{recurrence}, Lean proves \textup{(i)}$\Rightarrow$\textup{(ii)} for finite lists of individually ergodic systems. Formal verification concerns the stated conclusions and does not certify every argument or citation in the text.

\subsection{Reproduction and source identification}
The planned repository for the Lean formalization is
\begin{center}
\small\url{https://github.com/thomasrcoverdale-debug/Global-Joint-Ergodicity}
\end{center}
\noindent The source archive for this paper is \lid{Joint-ergodicity-Lean-v9.zip} (release \lid{v9}). Its SHA-256 digest is
\begin{center}
\footnotesize\ttfamily c81c0e1942b5fe2e9b6dce667c4749a3ca5be6d1e51a0e8727c2bd5601034f50
\end{center}
\noindent From the unpacked project directory containing \lid{lakefile.toml}, use Lean and Mathlib 4.19.0, Python 3 and GNU coreutils. Keep the supplied dependency manifest. For a clean build run
{\small
\begin{verbatim}
sha256sum -c SHA256SUMS
lake exe cache get
lake env python3 verify.py --jobs 2 --output my-check
\end{verbatim}
}
Use a new output directory. The file \lid{Reader.lean} checks the expanded statement of the conjecture and the two-map recurrence. The recorded logs are in \lid{evidence}.

The recorded run checked the source and object hashes of 711 files from the earlier build, reused those objects and compiled all 24 new files with warnings treated as errors. The combined audit covered 733 proof modules and 6,345 theorem entries, including private and generated declarations. The only axiom dependencies were \lid{propext}, \lid{Classical.choice} and \lid{Quot.sound}. Lean's kernel replay accepted 8,939 distinct project constants over the external imports. It excluded 3,134 unsafe or partial non-theorem entries and skipped no theorem. Replay uses the same kernel and trusts the external imports.

To identify all 738 Lean files independently of the archive format, run in Bash
{\small
\begin{verbatim}
export LC_ALL=C
sha256sum *.lean Dynamics/*.lean Mixed/*.lean | sha256sum
\end{verbatim}
}
\noindent The SHA-256 digest of this list is
\begin{center}
\footnotesize\ttfamily 43e59dd04748034e73674ea1a67c8cd1639295c519e415b92969f711fed21e22
\end{center}

\end{document}